\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Signed hypergeometric truncations, invariant planes and modular supercongruences},
  pdfauthor={Santiago Pineda Montoya},pdfkeywords={Signed hypergeometric truncations, supercongruences, modular forms, Cartier operators}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Zp}{\mathbb Z_p}

\theoremstyle{definition}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\begin{document}

\title[Signed hypergeometric truncations and modular factors]{Signed hypergeometric truncations, invariant planes and modular supercongruences}
\author{Santiago Pineda Montoya}
\address{Independent Researcher, Medell\'in, Colombia}
\date{December 27, 2026}
\begin{abstract}
For an odd prime $p$ and $n\ge2$ we study the truncations of
$\sum_{j\ge0}((1/2)_j/j!)^n u^j$ at $u=\pm1$. If the length-$p$
sum is a unit, the transfer from length $mp^{r-1}$ to length $mp^r$
has precision $p^{2r}$ for all $m,r\ge1$. A polarization gives
$p^{3r}$ for $(n,u)=(3,-1),(4,1)$ and $p^{5r}$ for $(6,1)$.
We treat Conjectures 1.2, 1.3 and 1.5 of Beukers and Delaygue
and correct both modular comparisons in Conjecture 1.4.
At four and six parameters we identify the modular recurrence
without assuming ordinarity. Its first level includes Mortenson's
congruence modulo $p^5$. At seven parameters and the negative
sign we study a quartic factor by tensor induction over
$\mathbb Q(\sqrt2)$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section{Introduction}\label{sec:signedintro19}
Let $p$ be an odd prime. The ratio of two adjacent truncations
can converge to a unit even when the corresponding Frobenius
lift cannot be evaluated on the entire residue disc. To separate
these issues we work directly with the coefficients. For $n\ge2$
and $N\ge1$ write
\[
 w_j=\binom{2j}{j}4^{-j},\qquad
 \mathcal T_N(u)=\sum_{j=0}^{N-1}w_j^n u^j,\qquad u\in\{1,-1\}.
\]
The dependence on $n$ is suppressed. Thus $\mathcal T_N$ is the truncation
denoted by $F_N$ in Beukers and Delaygue \cite{BD}. We refer to the
numbering in their published article.

\begin{introtheorem}[Signed truncations]\label{th:signs}
Suppose $n\ge2$, $p$ is odd and $p\nmid \mathcal T_p(u)$. The ratios
$\mathcal T_{p^r}(u)/\mathcal T_{p^{r-1}}(u)$ are units with a limit $f_p(u)$. For all
$m,r\ge1$ one has
\begin{equation}\label{eq:bdmain}
 \mathcal T_{mp^r}(u)\equiv f_p(u)\mathcal T_{mp^{r-1}}(u)\pmod {p^{2r}}.
\end{equation}
At the first level the following stronger bounds hold.
\[
 \mathcal T_p(u)\equiv f_p(u)\pmod{p^b},\qquad
 \begin{array}{c|c|c}
 n&u&b\\\hline
 3&\pm1&3\\
 4,5&1&3\\
 6&1&5 .
 \end{array}
\]
For $p\ge5$ in the first two rows and $p\ge7$ in the third, the
modulus in \eqref{eq:bdmain} can be raised to $p^{2r+b-2}$ for every
$m,r$. This stronger conclusion continues to hold with $n$ replaced
by any integer $n'\ge b$ congruent to the indicated $n$ modulo
$(p-1)p^{b-2}$. For $p\ge5$, $u=1$ and $n\ge3$ in one of the
classes $3,4,5$ modulo $p(p-1)$, the modulus improves further to
$p^{3r}$ for all $m,r$.
\end{introtheorem}

Taking $m=1$ proves Conjectures~1.2, 1.3 and 1.5 of \cite{BD},
including the proposed fifth power at $n=6$. Their Theorem~1.1
establishes the quadratic first-level congruence at the sign
$(-1)^{n(p-1)/2}$. The comparison with Fourier coefficients in
\cite[Conjecture~1.4]{BD} requires attention to the choice of twist.
Section~\ref{sec:signcheck} gives explicit tests of both formulas
as printed. Section~\ref{sec:modulartrace} proves the corrected comparisons.

The argument uses a transfer operator on functions of a digit
variable $x$. At each admissible sign it preserves the symmetry
$x\mapsto-1/2-x$. The linear term of an affine approximation to such
a symmetric function vanishes, so the induced operation modulo
constants gains two powers of $p$. A residue computation improves
the initial approximation by up to three powers. In particular this
argument requires no hypothesis on the second Hasse--Witt
determinant. For instance $n=6$, $p=11$, $u=1$ gives a unit first
determinant and a zero second determinant, as computed in
Section~8\,\cite{P02}.

\subsection{A polarization and two modular factors}

Let $a(j),b(j)$ be the coefficients of the normalized newforms of
level eight and trivial character in weights four and six respectively,
defined explicitly in Section~\ref{sec:modplus}. Put
$T_r=\mathcal T_{mp^r}(u)$, with fixed $m\ge1$.

\begin{introtheorem}[Full exponents and modular factors]\label{th:full}
Let $p$ be any odd prime.
\begin{enumerate}
\item For $(n,u)=(3,-1),(4,1),(6,1)$ and $p\nmid\mathcal T_p(u)$,
\[
 T_r\equiv f_p(u)T_{r-1}\pmod{p^{er}}\quad(r\ge1),\qquad
 e=3,3,5\quad\text{respectively}.
\]
For three parameters at the negative sign and
$p\mid\mathcal T_p(-1)$, one has instead
$T_{r+2}\equiv p^2T_r\bmod p^{3r+5}$ for $r\ge0$.
\item For $n=4,6$ and $u=1$, set $t=a(p),b(p)$ respectively.
Without a unit assumption,
\[
 \mathcal T_p(1)\equiv t\pmod{p^{n-1}},\qquad
 T_{r+2}-tT_{r+1}+p^{n-1}T_r\equiv0\pmod{p^{nr+\kappa}}
 \quad(r\ge0),
\]
where $\kappa$ is given in \eqref{eq:threeheight}.
When $t$ is a unit, $f_p(1)$ is the unit root of
$Z^2-tZ+p^{n-1}$.
\end{enumerate}
\end{introtheorem}

The first-level assertion for six parameters is Mortenson's
conjecture \cite[(4)]{Long}. Osburn, Straub and Zudilin
\cite[Theorem~1.1]{OSZ} proved it modulo $p^3$. We use that result
to distinguish the traces of two invariant planes after determining
their product polynomials independently. The height exponents are established before identifying these
modular factors. Corollary~\ref{cor:weighted46} also gives
the exponent $4r$ for the sums weighted by $4j+1$, with full
and half lengths, under its stated hypotheses.
Proposition~\ref{prop:possplit} gives the degree pattern of
\cite[\S4]{BD} for all even $n\ge4$ after removing the exceptional
line, and makes precise the extra condition for slope one.
Proposition~\ref{prop:swabc} proves the three weighted recursions
in \cite[\S7, (A.3)--(C.3)]{Swisher}, with $p\ge5$ in (C.3),
and extends the two length conventions to arbitrary multipliers
subject to integrality of the bounds. At the negative sign
Proposition~\ref{prop:modtraces} identifies
the unit roots in dimensions three and five. Section~\ref{sec:twseven}
introduces the residual quartic in dimension seven.
Propositions~\ref{prop:quarticsquare}, \ref{prop:qgroup}
and~\ref{prop:qasai} describe its discriminant, orthogonal group
and Galois representation. This last statement concerns a tensor
induction over an algebraic closure of the coefficient field.
Propositions~\ref{prop:qescapes}, \ref{prop:qgeometric}
and~\ref{prop:qpotential} give uniformity over fields of bounded
degree, labelled weights and potential automorphy.
Propositions~\ref{prop:r13tetra} and~\ref{prop:r13autom}
determine the tetrahedral projective reduction at seven and
prove Hilbert modularity over $\mathbb Q(\sqrt2)$ itself.
The minimal level is undetermined.
Proposition~\ref{prop:qgeneric} gives an exact density using
reduction at auxiliary primes, and Corollary~\ref{cor:quarticcompatible}
treats each coefficient prime separately.

At prime level the weight-four case recovers
Kilbourn~\cite[Theorem~1]{Kilbourn19}. Shvets~\cite{ShvetsM19}
reports the same weight-six congruence modulo $p^5$. We distinguish
this comparison from the assertions on successive heights and
arbitrary multipliers. The formal truncation problem for general
factorial ratios is treated in~\cite{PM}. There the main
congruence compares two period quotients in a formal series
ring. Its ordinary specialization for symmetric pencils also
uses a canonical lift. A formal congruence at zero cannot
simply be evaluated at a unit. Even when the specialized
identity is available, one must identify the image of the
parameter and check the denominator before dividing.
Here the arguments at the two signs start with finite sums.
Theorem~\ref{th:signs} requires a unit for the first truncation,
whereas the second assertion of Theorem~\ref{th:full} avoids
this division through a recurrence involving three heights.

\subsection*{Proof strategy and dependencies}
Sections~\ref{sec:signs} and~\ref{sec:residues} propagate a
first estimate and compute its initial precision. To pass to
the full exponents, Section~\ref{sec:pair} retains both boundary
terms. Sections~\ref{sec:modulartrace} and~\ref{sec:modplus}
then identify the traces of the resulting operators.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[n/.style={draw=black!60,align=center,font=\small,inner sep=3pt,text width=4.06cm,minimum height=1.25cm},e/.style={n,draw=citeblue,dashed},m/.style={n,fill=black!7},arr/.style={-{Stealth[length=1.7mm]},thin}]
\node[e] (v0) at (0.0,0.0) {Signed sums \cite{BD}};
\node[n] (v1) at (4.97,0.0) {Endpoint and symmetry, \S\ref{sec:signs}};
\draw[arr] (v0) -- (v1);
\node[m] (v2) at (9.94,0.0) {Uniform transfer, Theorem~\ref{th:signs}};
\draw[arr] (v1) -- (v2);
\node[e] (v3) at (0.0,-1.77) {Finite-field traces \cite{FOP,OSZ}};
\node[n] (v4) at (4.97,-1.77) {Invariant planes and trace selection};
\draw[arr] (v3) -- (v4);
\node[m] (v5) at (9.94,-1.77) {Modular recurrences, Theorem~\ref{th:full}};
\draw[arr] (v4) -- (v5);
\end{tikzpicture}
\caption{The transfer argument propagates precision. Identification of the modular factors uses the separate trace calculation.}
\end{figure}

\subsection{Digit operators at the two signs}\label{sec:signedsetup19}
Write $h=(p-1)/2$, $\varepsilon=(-1)^{nh}$ and
$\mathcal B_0=\Zp\langle x\rangle$. Here a series lies in
$\mathcal B_0$ when its coefficients are integral and converge to zero
$p$-adically. We use the reflection and the Morita quotient
\[
 Jx=-\tfrac12-x,\qquad (JH)(x)=H(Jx),\qquad
 L(y)=\frac{\Gamma_p(1)\Gamma_p(y+1/2)}
            {\Gamma_p(1/2)\Gamma_p(y+1)}.
\]
Our convention is $\Gamma_p(k)=(-1)^k\prod_{1\le i<k,\,p\nmid i}i$
on positive integers, extended continuously as in \cite{Morita}.
The interpolation estimate in Lemma~3.1\,\cite{P02} says that
$L(px+d)$ is a restricted series for every integer $d$ and is
affine modulo $p^2$, with slope in $p\Zp$. We spell out how the
digit operators from Section~3\,\cite{P02} act in this ring.
\begin{align*}
 (U_u H)(x)&=\sum_{d=0}^h u^d L(px+d)^nH(px+d),\\
 (B_u H)(x)&=\sum_{d=-h}^{-1}u^d L(px+d)^nH(px+d),\\
 (T_u H)(x)&=(U_uH)(x)+p^nx^n(B_uH)(x),\\
 S_u&=\tfrac12(T_u+\varepsilon u^h J T_uJ).
\end{align*}
Here $T_u$ and $U_u$ with a sign as index act on functions.
In recurrences $T_r$ and $U_r$ with a height as index are scalars.
In particular $JT_1J$ uses the operator at the positive sign.
Since $1/u=u$, the two operators $T_{1/u}$ and $T_u$ coincide. Since $J^2=1$ and $(\varepsilon u^h)^2=1$,
multiplication on the left by $J$ gives
$JS_u=\varepsilon u^h S_uJ$. The expansion
$H(px+d)\equiv H(d)+pxH'(d)\bmod p^2$ and $n\ge2$
show that $S_uH$ is affine modulo $p^2$. The carry
formula~(3)\,\cite{P02} specializes to
\[
 \varepsilon u^h(JT_uJH)(x)
 = (U_uH)(x)+p^nu(x+1/2)^n(B_uH)(x+1).
\]
The shift by one in the final argument accounts for the boundary
term in the next section. None of these identities requires a
specialization of the excellent Frobenius lift.

\section{A transfer argument for signed truncations}\label{sec:signs}

This section and the next prove Theorem~\ref{th:signs}. They use
only the one-variable gamma estimates and the digit and reflection
formulas in Section~3\,\cite{P02}. In particular, the point at
which a truncation is evaluated need not admit evaluation of the
generic excellent lift. This distinction matters when the second
Hasse--Witt determinant $H_2$ vanishes.

\subsection{The endpoint of a full block}
For a sign $u$ write $S=S_u$, and take the coefficient ring to be
$\Zp$ in the definitions of $S,U_u,B_u,T_u$ in
Section~3\,\cite{P02}. The symbol $B_u$ with subscript $u$ in
the operator formula denotes the negative-digit operator. We use
$\mathcal D_M$ for the functional on $\mathcal B_0=\Zp\langle x\rangle$
defined by
\[
 \mathcal D_M(H)=\sum_{j=0}^{M-1}w_j^n u^j H(j).
\]
In particular $\mathcal D_M(1)=\mathcal T_M(u)$. All these maps preserve
divisibility by every power of $p$.

\begin{lemma}[Endpoint formula]\label{lem:endpoint}
For all positive integers $M$ and $H\in\mathcal B_0$,
\begin{equation}\label{eq:endpoint}
 \mathcal D_{pM}(H)-\mathcal D_M(SH)
 =\tfrac12 p^n u^M(M w_M)^n(B_u H)(M).
\end{equation}
Consequently the difference is in $p^{n(1+v_p(M))+j}\Zp$
if $H\in p^j\mathcal B_0$.
\end{lemma}
\begin{proof}
Write the indices of the full block as $pk+d$, $0\le k<M$,
$0\le d<p$. For $0\le d\le h$ the exact factorization in the proof
of Lemma~3.2\,\cite{P02} gives $w_{pk+d}=w_kL(pk+d)$.
The remaining indices have the form $p(k+1)+d'$ with
$-h\le d'<0$. For these the factorization reads
\[
 w_{p(k+1)+d'}=p(k+1)w_{k+1}L(p(k+1)+d')
              =p(k+1/2)w_k L(p(k+1)+d').
\]
As $u^p=u$, summation gives the exact identity
\[
 \mathcal D_{pM}(H)=
 \mathcal D_M\big(U_u H+p^n u(x+1/2)^n(B_uH)(x+1)\big).
\]
By (3)\,\cite{P02} this is the moment of the reflected summand
in $S$. The contribution of the negative digits before reflection,
in $\mathcal D_M(T_uH)$, sums over $1\le k<M$, the term $k=0$
being zero. The corresponding sum after reflection runs from $1$
to $M$. Their difference consists of the single term at $M$.
Averaging proves \eqref{eq:endpoint}. Finally $w_M$ is integral
since $p$ is odd, and the claim follows.
\end{proof}

\subsection{Contraction on symmetric functions}
Let $\mathcal B_0^+=\{H:JH=H\}$. The sign $\delta=\varepsilon u^h$
is forced by the unit assumption. Indeed $\mathcal D_p(1)\equiv
(S1)(0)\bmod p$, and $S1$ reduces to a constant. By
(2)\,\cite{P02}, $JS1=\delta S1$. A nonzero constant in odd
characteristic cannot be its own negative, hence $\delta=1$.
It follows that $S$ preserves $\mathcal B_0^+$. For $H$ in this
subspace we know $SH\equiv a_0+a_1x\bmod p^2$.
Reflection changes the slope to $-a_1$, hence $2a_1\equiv0$ and
\begin{equation}\label{eq:constant}
 SH\equiv(SH)(0)\pmod {p^2\mathcal B_0}.
\end{equation}

\begin{proposition}[An initial gain persists]\label{prop:gain}
Suppose $p\nmid \mathcal T_p(u)$, $2\le b\le n$ and
\begin{equation}\label{eq:initial}
 S1\equiv(S1)(0)\pmod {p^b\mathcal B_0}.
\end{equation}
There is a unit $\lambda$ such that, for all $r,m\ge1$,
\begin{equation}\label{eq:persist}
 \mathcal T_{mp^r}(u)-\lambda \mathcal T_{mp^{r-1}}(u)
 \in p^{2r+b-2}\Zp .
\end{equation}
This unit equals $f_p(u)$.
\end{proposition}
\begin{proof}
Put $v_j=S^j1$ and $a_j=v_j(0)$ for $j\ge0$. Each $v_j$ is constant
modulo $p^2$ by \eqref{eq:constant}, including $v_0=1$. Also
$v_j\equiv \mathcal T_p(u)^j\bmod p$ by induction, so $a_j$ is invertible.
Define
\[
 c_j=a_{j+1}/a_j,\qquad H_j=v_{j+1}-c_jv_j.
\]
We show $H_j\in p^{b+2j}\mathcal B_0$ by induction. The case $j=0$
is \eqref{eq:initial}. Put $k=b+2j$ and suppose $H_j=p^kD$.
The symmetry of $D$ gives $SD\equiv(SD)(0)\bmod p^2$.
Evaluation of $SH_j=v_{j+2}-c_jv_{j+1}$ yields
\[
 c_{j+1}-c_j=p^k(SD)(0)/a_{j+1},\qquad
 H_{j+1}=p^k\left(SD-(SD)(0)\frac{v_{j+1}}{a_{j+1}}\right).
\]
The bracket vanishes modulo $p^2$. Thus the induction holds and
$c_j$ converges to a unit $\lambda$ with
$\lambda-c_j\in p^{b+2j}\Zp$. In particular
\[
 S^j(S1-\lambda)=v_{j+1}-\lambda v_j\in p^{b+2j}\mathcal B_0 .
\]

Apply \eqref{eq:endpoint} first with $M=mp^{r-1}$ and $H=1$.
The difference on the left of \eqref{eq:persist} becomes
$\mathcal D_{mp^{r-1}}(S1-\lambda)$ up to an error in $p^{nr}\Zp$.
Successively descend to $\mathcal D_m(S^{r-1}(S1-\lambda))$.
For $0\le j\le r-2$ the error in descending from length
$mp^{r-1-j}$ has valuation at least
\[
 b+2j+n(r-1-j)\ge b+2r-2 .
\]
The terminal moment has this same lower bound, and
$nr\ge b+2r-2$ since $n\ge b\ge2$. This proves
\eqref{eq:persist}. With $m=1$ the congruence starting at
$\mathcal T_1=1$ proves that all $\mathcal T_{p^r}$ are units. Dividing by the
previous term and taking the limit identifies $\lambda$.
\end{proof}

With $b=2$, \eqref{eq:initial} follows from \eqref{eq:constant}.
This proves \eqref{eq:bdmain} without assuming a unit-root formula
from cohomology. The same proof permits arbitrary $m$, including
those for which the truncated sum in the second term is a nonunit.

\begin{corollary}[Stable symmetric tests]\label{cor:weighted}
Assume $p\nmid\mathcal T_p(u)$, as in Proposition~\ref{prop:gain}.
For any $H\in\mathcal B_0^+$ and all $m,r\ge1$, there is a scalar
$c(H)\in\Zp$, independent of $m,r$, with
\[
 \mathcal D_{mp^r}(H)\equiv c(H)\mathcal T_{mp^r}(u)\pmod{p^{2r}}.
\]
The resulting functional is linear, $c(1)=1$, and
$c(SH)=f_p(u)c(H)$.
\end{corollary}
\begin{proof}
Replace $v_{j+1}$ in the preceding induction by $S^jH$ and $c_j$
by $(S^jH)(0)/a_j$. Now the initial difference is integral, so the
same induction starts at $k=0$ and yields
$S^j(H-c(H))\in p^{2j}\mathcal B_0$ for the limit functional.
Indeed, write $d_j=(S^jH)(0)/a_j$. If
$S^jH-d_jv_j=p^{2j}D_j$, then
\[
 d_{j+1}-d_j=p^{2j}(SD_j)(0)/a_{j+1}.
\]
All denominators are units. The tail $c(H)-d_j$ is divisible
by $p^{2j}$, as required.
Applying \eqref{eq:endpoint} through $r$ steps gives the stated
congruence, since each error has valuation at least $2j+n(r-j)$.
The limit of the linear functionals is linear, with value one on
$1$. Finally
\[
 \frac{(S^{j+1}H)(0)}{a_j}
 =\frac{(S^{j+1}H)(0)}{a_{j+1}}\frac{a_{j+1}}{a_j}
 \longrightarrow c(H)f_p(u).
\]
\end{proof}

\section{Residue identities at the third and fifth powers}\label{sec:residues}

We now establish the stronger initial estimates in
Theorem~\ref{th:signs}. We keep the unit hypothesis. For
$b=3,5$ assume first $p\ge b+2$. In particular $p$ is larger
than all factorial denominators needed below.

\subsection{A truncated Taylor calculation for the gamma factors}
For an integer $a_0$, the quotient
$\Gamma_p(a_0+pX)/\Gamma_p(a_0)$ has logarithm of the form
\begin{equation}\label{eq:gammataylor}
 \log\frac{\Gamma_p(a_0+pX)}{\Gamma_p(a_0)}
 \equiv \sum_{i=1}^{b-1}g_i(a_0)(pX)^i
       \pmod {p^b\Zp\langle X\rangle},\qquad g_i(a_0)\in\Zp.
\end{equation}
Here the symbol $a_0$ denotes an integer centre. To prove the claim
at $a_0=1$, the ratio over one step $X\mapsto X+1$ is
$-\prod_{j=1}^{p-1}(pX+j)$. Its value at zero lies in $1+p\Zp$ by
Wilson's theorem. The coefficient of $X^i$ in the logarithm for
$i\ge1$ is
\[
 d_i=\frac{(-1)^{i+1}p^i}{i}\sum_{j=1}^{p-1}j^{-i}.
\]
For $1\le i\le b-1$ the sum reduces to zero since $i<p-1$.
Thus $v_p(d_i)\ge i+1$. Summing the logarithm by the polynomials
$T_i$ of Lemma~3.1\,\cite{P02} preserves this bound in this range,
since $i+1<p$, and raises the degree by at most one. For $i\ge b$
the lower bound after summation is
$i-v_p(i)-\lfloor\log_p(i+1)\rfloor\ge b$.
Indeed it is immediate for $i=b,b+1,b+2$ and follows from
$i-2\log_{b+2}(i+1)\ge b$ for $i\ge b+3$ by monotonicity.
The bound tends to infinity. The constant of the one-step logarithm
contributes a multiple of $pX$. This proves \eqref{eq:gammataylor}
as in Lemma~3.1\,\cite{P02}. The gamma functional equation allows
any integer translation of the centre by multiplying by factors
$1+pX/c$ or their inverses with $c$ a unit. Their logarithms
preserve the estimate.

In the following computations put $Y=pX$ and perform formal
expansions in $p,Y$ of total degree less than $b$, over $\Zp$.
Every omitted monomial lies in $p^b\Zp\langle X\rangle$ after
substitution. For instance \eqref{eq:gammataylor} at $X+c$
uses the same polynomial in $Y+pc$ for $c\in\Zp$. Exponentiation
is valid with the same precision since $i-v_p(i!)\ge b$ for
$i\ge b$ and $p\ge b+2$.

\subsection{Finite residues for the positive sign}
Define monic polynomials
\[
 R_0(t)=\prod_{j=0}^h(t-j),\qquad Q_0(t)=\prod_{i=1}^h(t+i),
 \qquad D_j(Y)=\frac{Y}{R_0(j+Y)}.
\]
The last expression has integral Taylor coefficients at zero since
every nonzero difference $j-k$ is a unit. For $0\le l\le n-m$ and
$m\le n$, put
\[
 Z_{m,l,j}(Y)=D_j(Y)^m Q_0(j+Y)^l Q_0(j+Y-p)^{n-m-l}.
\]
If $(n-m)h-m(h+1)\le-2$, then
\begin{equation}\label{eq:residue}
 \sum_{j=0}^h[Y^{m-1}] Z_{m,l,j}(Y)=0 .
\end{equation}
In fact these are the residues at $j$ of
$Q_0(t)^lQ_0(t-p)^{n-m-l}/R_0(t)^m$. Its expansion at infinity
has no term of order $t^{-1}$ by the degree inequality. Comparing
the coefficient of $t^{-1}$ in its partial fraction decomposition
gives \eqref{eq:residue}.

Write $G_j(Y),K_j^*(Y)$ for the polynomials on the right of
\eqref{eq:gammataylor} in the variable $Y$ at centres $j-h$ and
$j+1$ respectively. Put
\[
 D=G_j-K_j^*,\qquad
 a_j=\left(\frac{\Gamma_p(j-h)}{\Gamma_p(j+1)}\right)^n,
 \qquad W_j(Y)=a_j\exp(nD(Y)).
\]
Within this calculation $D$ depends on $j$. To see exactly how
these expressions enter \eqref{eq:residue}, the gamma functional
equation gives, for $y=j+Y$ and $Y\in p\Zp$,
\begin{align*}
 D_j(Y)&=(-1)^{h+1}\frac{\Gamma_p(y-h)}{\Gamma_p(y+1)},\\
 Q_0(y)&=(-1)^h\frac{\Gamma_p(y-h+p)}{\Gamma_p(y+1)},\\
 Q_0(y-p)&=(-1)^h\frac{\Gamma_p(y-h)}{\Gamma_p(y+1-p)}.
\end{align*}
In the first product the unique omitted nonunit is $Y$. In the
other two products every factor is a unit. Consequently, up to the
common sign $(-1)^{nh+m}$, the Taylor approximation to $Z_{m,l,j}$
is
\begin{equation}\label{eq:zml}
 W_j(Y)\exp\!\left(l\big(G_j(Y+p)-G_j(Y)\big)
 -(n-m-l)\big(K_j^*(Y-p)-K_j^*(Y)\big)\right).
\end{equation}
For example, a zero sum of coefficients of $Y^2$ in
\eqref{eq:residue} gives a zero sum of the corresponding coefficients
of \eqref{eq:zml} modulo $p^{b-2}$. This follows by comparing the
coefficients of $X^2$ after $Y=pX$ and dividing by $p^2$.

To compute $S1$, centre the reflection by putting $x=X-1/4$.
As $1/2=-h+p/2$, the nonnegative-digit term with index $j$ becomes
\[
 L(j+px)^n=
 \left(\frac{\Gamma_p(1)}{\Gamma_p(1/2)}\right)^n
 \left(\frac{\Gamma_p(j-h+Y+p/4)}
            {\Gamma_p(j+1+Y-p/4)}\right)^n .
\]
After removal of the common unit its approximation is therefore
\begin{equation}\label{eq:actual}
 W_j(Y)\exp\!\left(n\big(G_j(Y+p/4)-G_j(Y)\big)
 -n\big(K_j^*(Y-p/4)-K_j^*(Y)\big)\right).
\end{equation}
For $3\le n\le6$ and $b=3$, the degree inequality in
\eqref{eq:residue} holds for $m=3$. The coefficient of $Y^2$
modulo $p$ in both \eqref{eq:zml} and \eqref{eq:actual} is the
one in $W_j$. Summing gives zero. In the centred variable the
operator applied to $1$ is even by reflection. The negative digits
vanish modulo $p^3$ since $n\ge3$. Thus its sole possible nonconstant
term modulo $p^3$, that in $X^2$, vanishes. This proves
\eqref{eq:initial} with $b=3$ for the positive sign.

\subsection{A cubic gain at every step for the positive sign}
There is a stronger conclusion than the one obtained from
Proposition~\ref{prop:gain} when $u=1$ and $n=3,4,5$.
The extra power at the first step persists at every subsequent
step, as follows.

\begin{proposition}\label{prop:cubicgain}
Let $p\ge5$, $u=1$, $p\nmid\mathcal T_p(1)$ and
$n\ge3$ with $n\equiv n_0\bmod p(p-1)$ for some $n_0\in\{3,4,5\}$.
Then, for every $m,r\ge1$,
\[
 \mathcal T_{mp^r}(1)-f_p(1)\mathcal T_{mp^{r-1}}(1)
 \in p^{3r}\Zp .
\]
\end{proposition}
\begin{proof}
Let $\mathcal V\subset\mathcal B_0^+$ consist of the symmetric
restricted series whose reductions have degree at most two. We
claim
\[
 H\in\mathcal V\quad\Longrightarrow\quad
 SH-(SH)(0)\in p^3\mathcal V .
\]
First take $n=n_0$. By \eqref{eq:constant} we can replace $H$
modulo $p$ by a symmetric polynomial $P_2$ of degree at most two
when checking constancy of $SH$ modulo $p^3$. A symmetric lift
exists by writing the reduction in the centred variable $x+1/4$.
Indeed the difference $H-P_2$ divided by $p$ is symmetric and
its image is constant modulo $p^2$.

Repeat \eqref{eq:residue} with $m=3$, multiplying the rational
function by $P_2(t)$. Its degree at infinity is at most
$(n_0-6)h-3+2\le-2$, so the residue sum still vanishes.
The extra factor at the $j$th pole is $P_2(j+Y)$. In the actual
operator it is $P_2(j+Y-p/4)$, identical modulo $p$ coefficient
by coefficient. Hence the same comparison of quadratic coefficients
as for $S1$ gives constancy modulo $p^3$. For $n\equiv n_0\bmod
p(p-1)$, the coefficients in $Y$ through degree two of the weights
agree modulo $p$ with those for $n_0$. This follows by expanding
the $n$th power of a series with unit constant term through the
quadratic term, using $n\equiv n_0\bmod p$ and Fermat's theorem
on the constant. The carry terms vanish modulo $p^3$ in both cases.
This proves the required divisibility.

To track the quotient after division, use Lemma~3.1\,\cite{P02}
and its shifted expansion. The series $L(px+d)^n$ has degree at
most three modulo $p^4$ for $d\ge0$. More precisely the terms in
degrees $i=1,2,3$ are divisible by $p^i$.
Taylor expansion of $H(px+d)$ has the same properties, by the
binomial theorem for restricted series. For negative digits the
only possible contribution modulo $p^4$ is $p^3$ times a polynomial
of degree at most three, coming from $n=3$ in (3)\,\cite{P02}
or $T_u$. Thus $SH$ is of degree at most three modulo $p^4$.
Invariance under $J$ makes it even in the centred variable,
reducing the degree to at most two. This proves the claim.

In the notation of Proposition~\ref{prop:gain} the claim gives
$H_0\in p^3\mathcal V$ and $v_j-a_j\in p^3\mathcal V$ for
$j\ge1$, since $1\in\mathcal V$ and $S\mathcal V\subseteq\mathcal V$.
If $H_j=p^{3j+3}D$ with $D\in\mathcal V$, the bracket in the
induction for $H_{j+1}$ is the sum
\[
 SD-(SD)(0) -(SD)(0)\frac{v_{j+1}-a_{j+1}}{a_{j+1}}
 \in p^3\mathcal V.
\]
Consequently $S^j(S1-\lambda)$ is divisible by $p^{3j+3}$.
The initial endpoint error has valuation at least $nr\ge3r$,
and the later endpoint errors have valuations at least
$3j+3+n(r-1-j)\ge3r$. This proves the result, since taking $m=1$
identifies the limit as before.
\end{proof}

\subsection{The additional two powers for six parameters}
Let $n=6$ and $p\ge7$. Use $b=5$.
With $m=5,l=0$ the degree condition in \eqref{eq:residue} holds,
so the preceding comparison now gives
\begin{equation}\label{eq:fourthres}
 \sum_{j=0}^h[Y^4]W_j(Y)\equiv0\pmod p .
\end{equation}
This eliminates the fourth power of $X$ in the centred sum. For
the second power we need the coefficient of $Y^2$ modulo $p^3$.
In what follows a prime denotes differentiation in $Y$ and we
suppress the argument $Y$. Set $E=G_j+K_j^*$.
For $m=3$, put $l=3/2+t$. The exponent multiplying $W_j$ in
\eqref{eq:zml} equals, modulo $p^3$,
\[
 p\left(\tfrac32 E'+t D'\right)
   +p^2\left(\tfrac34 D''+\tfrac t2 E''\right).
\]
Indeed the first-order contributions are $lG_j'+(3-l)(K_j^*)'$
and the second-order contributions are
$(lG_j''-(3-l)(K_j^*)'')/2$. Thus the coefficient of $Y^2$ in
the sum over $j$ of
\begin{equation}\label{eq:tpoly}
 W_j\left[1+p(\tfrac32 E'+tD')+
 p^2\left(\tfrac34D''+\tfrac t2E''
       +\tfrac12(\tfrac32 E'+tD')^2\right)\right]
\end{equation}
has degree at most two in $t$. Its values vanish
modulo $p^3$ at $t=-3/2,-1/2,1/2,3/2$ by \eqref{eq:residue}.
Three of these values already suffice because their pairwise
differences are units. The quadratic coefficient, divided by $p^2/2$,
therefore yields
\begin{equation}\label{eq:squareder}
 \sum_j[Y^2]W_j(D')^2\equiv0\pmod p .
\end{equation}
As $W_j''=6W_jD''+36W_j(D')^2$, equations
\eqref{eq:fourthres} and \eqref{eq:squareder} give
\[
 6\sum_j[Y^2]W_jD''
 =12\sum_j[Y^4]W_j-36\sum_j[Y^2]W_j(D')^2
 \equiv0\pmod p .
\]
The calculation uses only terms through degree four in the original
exponentials.

Finally the exponent in \eqref{eq:actual} is
$\tfrac32p E'+\tfrac3{16}p^2D''$ modulo $p^3$. Its exponential
differs from the bracket in \eqref{eq:tpoly} at $t=0$ by
$-9p^2D''/16$ modulo $p^3$. After multiplication by $W_j$ the
sum of these differences in degree two vanishes modulo $p^3$
by the preceding identity. Hence the coefficient of $X^2$ in
the centred sum vanishes modulo $p^5$. Reflection kills the odd
degrees, and negative digits carry $p^6$. This proves
\eqref{eq:initial} with $b=5$.

\subsection{Three parameters at the negative sign}
For $n=3$ we need one additional identity. In characteristic zero
write
\[
 \sum_{j\ge0}\left(\frac{(1/2+y)_j}{(1+y)_j}\right)^3 Z^j
 = A_0(Z)+y A_1(Z)+y^2 A_2(Z)+O(y^3).
\]
We claim $A_0 A_2=A_1^2/2$. Multiplying the series by $Z^y$ and
applying $\theta^3-Z(\theta+1/2)^3$, where $\theta=Z\,d/dZ$,
leaves only $y^3 Z^y$ by the ratio of consecutive coefficients.
Thus the coefficients through degree two in $y$ are solutions.
To identify them take the solutions $g_0$ and $g_1=g_0\log Z+O(Z)$
of $\theta^2g=Z(\theta+1/4)^2g$ at the origin, with $g_0(0)=1$.
They can be constructed by the identical parameter calculation
with the pair $(1/4,2)$ replacing $(1/2,3)$. Write
$P=Z/(2(1-Z))$, $Q=Z/(16(1-Z))$, so $\theta^2g=P\theta g+Qg$.
For a product $v$ of two solutions the product rule gives
\[
 \theta^3v=3P\theta^2v+
  (\theta P-2P^2+4Q)\theta v+(2\theta Q-4PQ)v.
\]
The last two coefficients simplify to $3Z/(4(1-Z))$ and
$Z/(8(1-Z))$. Hence $g_0^2,g_0g_1,g_1^2/2$ solve the indicated
order-three equation, with constant terms in $Z$ equal to
$1,\log Z,(\log Z)^2/2$. These determine the solutions uniquely
since on the coefficient of $Z^j$, $j>0$, the operator
$(j+d/d\log Z)^3$ is invertible on polynomials in $\log Z$.
Comparison gives $A_0=g_0^2$, $A_1=g_0(g_1-g_0\log Z)$,
$A_2=(g_1-g_0\log Z)^2/2$, proving the identity.

For $j<p$ the denominators in the series are units at $y=0$.
For $h<j<p$ the numerator contains $(p/2+y)^3$, so the first
three coefficients vanish modulo $p$. Truncating each $A_i$ at
$j=h$ and reducing therefore preserves the identity modulo $Z^p$.
Since both products have degree at most $2h=p-1$, it holds
identically after reduction. Write $a_i$ for these truncated
coefficients evaluated at $Z=-1$, so $a_0$ is a unit.
By the shift identity after Lemma~3.1\,\cite{P02}, the
nonnegative-digit sum is
\[
 L(px)^3\left(a_0+px\,a_1+p^2x^2a_2\right)\pmod {p^3}.
\]
Here we use the integral truncated coefficients before reduction.
For $p\ge5$ the logarithm of $L(px)$ is linear modulo $p^3$.
Thus the quadratic coefficient in the logarithm of the displayed
expression divided by its constant term is
$p^2(a_2/a_0-a_1^2/(2a_0^2))\equiv0\bmod p^3$.
The negative digits are divisible by $p^3$. The normalized
logarithm is invariant under $J$, and an invariant affine
polynomial modulo $p^3$ is constant. This proves
\eqref{eq:initial} in the remaining case.

\subsection{Variation of the dimension and small primes}
Let $n'$ satisfy the congruence in Theorem~\ref{th:signs}.
The values $\mathcal T_p(u)$ in dimensions $n,n'$ agree modulo $p$
because $n'\equiv n\bmod p-1$. For a nonnegative digit $j$,
$L(px+j)$ is a unit in $\mathcal B_0$ with constant reduction.
Thus its $(p-1)$st power belongs to $1+p\mathcal B_0$.
Raising to $p^{b-2}$ and using the binomial theorem gives
$L(px+j)^{n'-n}\in1+p^{b-1}\mathcal B_0$, also for negative
differences by inversion. The two sums $S1$ therefore agree
modulo $p^{b-1}$. For the required additional digit, use
\eqref{eq:gammataylor} or the shifted expansion of
Lemma~3.1\,\cite{P02}. In either dimension the coefficient of
$x^i$, $1\le i<b$, is divisible by $p^i$ and depends, after
division by $p^i$, polynomially on the exponent times the
constant factor $w_j^n$, modulo $p^{b-i}$.
Indeed, expanding the exponential through degree $i$ uses only
factorials dividing $i!$. Thus for $i\ge2$ the two coefficients
agree modulo $p^b$ since both the exponents and the factors $w_j^n$
agree modulo $p^{b-2}$. All degrees at least $b$ and all negative
digits vanish modulo $p^b$. The difference is affine modulo $p^b$
and invariant under $J$, hence constant. This proves the asserted
extension by Proposition~\ref{prop:gain}.

For the few smaller primes we use \eqref{eq:bdmain} at $r=2$ for
$b=3$ and at $r=3$ for $b=5$. At $p=3$ the positive signs with
$n=3,5$ are excluded by $\mathcal T_3(1)\equiv1+(-1)^n$. The needed
residues modulo $p^b$ in the other cases are
\[
\begin{array}{c|c|r|r|r|r|r}
 p&n&u&p^b&\mathcal T_p&\mathcal T_{p^2}&\mathcal T_{p^3}\\\hline
 3&3&-1&27&11&13&8\\
 3&4& 1&27&23&16&17\\
 3&6& 1&243&20&157&224\\
 5&6& 1&3125&3051&2351&1026
\end{array}
\]
These entries can be calculated with integer arithmetic alone.
Starting at $C_0=1$, form $C_{j+1}=2(2j+1)C_j/(j+1)$ by exact
division and add $u^j(C_j4^{-j})^n$ modulo the indicated modulus
for $0\le j<p^3$. Only $4$ is inverted modulo a prime power.
In the first two rows $\mathcal T_{p^2}=\mathcal T_p^2$ modulo $p^b$, and in the last
two rows $\mathcal T_{p^3}=\mathcal T_p \mathcal T_{p^2}$ modulo $p^b$. Division by the unit
denominator proves all remaining first-level claims of
Theorem~\ref{th:signs}.

\subsection{Determinants without the unit hypothesis}\label{sec:wedge}

The quotient limit in Theorem~\ref{th:signs} requires a unit.
A formulation using two lengths still gives bounds at nonunit
primes. For $a_1,a_2\ge1$ and $k,r\ge1$ put
\[
 D_{r,k}=
 \mathcal T_{a_1p^{r+k}}(u)\mathcal T_{a_2p^r}(u)
 -\mathcal T_{a_2p^{r+k}}(u)\mathcal T_{a_1p^r}(u).
\]
Here the $a_i$ are length multipliers.

\begin{proposition}\label{prop:wedge}
Let $p$ be odd, $n\ge2$, $u=\pm1$ and $\delta=\varepsilon u^h$.
If $\delta=1$, then $D_{r,1}\in p^{2r+2}\Zp$. At $u=1$,
$n=6$, $p\ge7$ this improves to $p^{2r+5}$. At $u=1$, $n=3,4,5$,
$p\ge5$ and $\delta=1$, one has $D_{r,1}\in p^{3r+3}\Zp$.

If $\delta=-1$, then $D_{r,2}\in p^{2r+1}\Zp$.
For $p\ge5$ and $n\ge3$ we have more precisely
\[
 v_p(D_{r,2})\ge 3r+1+
 \begin{cases}0&r\text{ even},\\1&r\text{ odd}.\end{cases}
\]
\end{proposition}
\begin{proof}
For $H,K$ let $E_r(H,K)$ be the determinant of their moments
with row lengths $a_1p^r,a_2p^r$. By \eqref{eq:endpoint},
\[
 E_r(H,K)\equiv E_{r-1}(SH,SK)\pmod {p^{nr}}\qquad(r\ge1).
\]
For $\delta=1$ and symmetric inputs each output equals a constant
plus $p^2$ times a symmetric function. Expanding the determinant
kills the two constant columns together. Each surviving term thus
gains at least two powers per descent. Induction from $E_0$ yields
$v_p(E_r)\ge2r$. In the three positive-sign cubic cases, if the
inputs are in $\mathcal V$ of Proposition~\ref{prop:cubicgain},
the same proof gives $3r$ by its operator estimate. These estimates
use only the symmetry $\delta=1$.

Applying \eqref{eq:endpoint} to the first column of $D_{r,1}$
reduces it to $E_r(S1,1)$ modulo $p^{n(r+1)}$.
Subtract the constant $(S1)(0)$ from $S1$ and use the initial
gain proved above. For $n=6$ the residue interpolation uses only
$\delta=1$, giving $2r+5$. The other positive-sign bounds follow
in exactly the same way with their indicated gains.

For $\delta=-1$, the map $S$ exchanges the two parity spaces in
the variable $x+1/4$. On either space the output is affine modulo
$p^2$ with slope in $p\Zp$. An even output is therefore constant
modulo $p^2$, and an odd output is a multiple of $p(x+1/4)$
modulo $p^2$. In particular a determinant gains at least two powers
at each step. With $p\ge5$, $n\ge3$, an odd output is a multiple
of $p(x+1/4)$ modulo $p^3$, by the degree-two Taylor expansion.
A pair of odd outputs consequently gains four powers since the
two leading columns are proportional. For a pair of even inputs
the error in the determinant descent is in $p^{nr+1}$, since both
images are divisible by $p$. For a pair of odd inputs it is in
$p^{nr}$. Thus if $e_r,o_r$ are uniform lower bounds for pairs of
even and odd inputs, we may take $e_0=o_0=0$ and
\[
 e_r=\min(nr+1,4+o_{r-1}),\qquad
 o_r=\min(nr,2+e_{r-1}).
\]
Induction gives $e_r\ge3r+(r\bmod2)$ and
$o_r\ge3r-(r\bmod2)$. Finally $S1$ is odd and divisible by $p$,
so $S^21$ is even and divisible by $p$. Two descents in the first
column of $D_{r,2}$ give $E_r(S^21,1)$ up to errors of valuations
at least $n(r+2)$ and $n(r+1)+1$. Factoring out the extra $p$
proves both claims.
\end{proof}

\subsection{The signs in the modular comparison}\label{sec:signcheck}
In \cite[Conjecture~1.4, p.~948]{BD}, the first modular comparison
uses the coefficient $c_p$ of
$\eta(\tau)^2\eta(2\tau)\eta(4\tau)\eta(8\tau)^2$,
and the second uses
$d_p=(\frac{-8}{p})(\delta_p^2-2p^2)$ with $\delta_p$ specified
by a displayed Fourier expansion. Beukers and Delaygue~\cite[discussion
following Conjecture~1.4]{BD} credit W.~Zudilin and D.~Roberts with the
proposed identification of $d_p$. Both comparisons as printed fail
at the ordinary prime $11$. We give the calculation to specify the
normalization.

For $j=0,\ldots,5$ the residues of $w_j$ modulo $121$ are
$1,61,76,23,5,65$.
For $6\le j\le10$, the numerator of $\binom{2j}{j}$ contains a
factor of $11$ and the denominator is a unit. Substitution therefore
gives
\[
 \mathcal T_{11}(-1)\equiv
 \begin{cases}107& n=3,\\79& n=5\end{cases}\pmod {121}.
\]
Both residues are units. With $q=e^{2\pi i\tau}$, the eta product is
$q\prod_{m\ge1}(1-q^m)^2(1-q^{2m})(1-q^{4m})(1-q^{8m})^2$.
Retaining terms through degree ten in this product after removing
the initial $q$ gives $c_{11}=14$.
In the second comparison $\delta_{11}=10\sqrt{-2}$ and
$(\frac{-8}{11})=1$, hence $d_{11}=-200-242\equiv42\bmod121$.
Thus the two truncated sums equal $-c_{11}$ and $-d_{11}$
respectively modulo $121$. A twist by $(\frac{-1}{p})$ has the
required sign at this prime. The corrected twists and the modular normalization
are proved in Proposition~\ref{prop:modtraces}. The assertion about $f_p(-1)$ with three parameters
in the same conjecture follows from Theorem~\ref{th:signs}.

\section{A polarization of the transfer operator}\label{sec:pair}

The preceding estimates improve an initial congruence by repeated
contraction. To obtain the full exponent at every height, we now
retain the exact differences that disappear upon summation. A
two-variable polynomial then exhibits small invariant spaces. The
argument works at $u=1$ as well, where division by $1-u$ would
lose the information we need.

\subsection{Full blocks and exact differences}
Put $\mathcal B=\Zp\langle x\rangle$ and, for $z=\pm1$, define
\begin{align*}
 (\Delta_z H)(x)&=z(x+1/2)^nH(x+1)-x^nH(x),\\
 A_j(x)&=\begin{cases}
 L(px+j)^n&0\le j\le h,\\
 p^n(x+1/2)^n L(px+j)^n&h<j<p,
 \end{cases}\\
 (\mathscr F_z H)(x)&=\sum_{j=0}^{p-1}z^j A_j(x)H(px+j).
\end{align*}
This is the complete block of Section~\ref{sec:signs}. The identity
$w_{k+1}(k+1)=w_k(k+1/2)$ gives, with $\mathcal D_M$ evaluated at $z$,
\begin{equation}\label{eq:telmom}
 \mathcal D_M(\Delta_z H)=z^M(Mw_M)^n H(M),\qquad
 \mathcal D_M(\mathscr F_zH)=\mathcal D_{pM}(H).
\end{equation}
Indeed in the first sum the positive part is the negative part with
the index increased by one, and the term at zero vanishes. In the
second sum $A_j(k)=(w_{pk+j}/w_k)^n$, by the digit factorizations.
In particular
\begin{equation}\label{eq:telint}
 \mathscr F_z\Delta_z=\Delta_z G,\qquad
 (GH)(x)=p^n L(px)^nH(px),\qquad
 \mathscr F_z-S_z=\tfrac12p^n\Delta_z B_z .
\end{equation}
For the first formula, apply the telescoping sum just to the
block $pk,\ldots,pk+p-1$, removing its common factor $z^kw_k^n$.
Its boundary values are $p(k+1)$ and $pk$, and
$w_{pk}/w_k=L(pk)$. This gives the two terms in $\Delta_z GH$
since $z^p=z$. Equality at the nonnegative integers determines the
restricted series. The last identity follows from (3)\,\cite{P02}.

\subsection{The two-variable identity}
Write
\[
 R_n(x,y)=\sum_{i=0}^{n-1}(-1)^i x^{n-1-i}y^i,\qquad
 K_z(x,y)=R_n(x,y)-zR_n(x+1/2,y+1/2).
\]
Thus $(x+y)R_n(x,y)=x^n-(-y)^n$. Superscripts in parentheses
indicate which variable is acted on.

\begin{lemma}\label{lem:polarization}
There are integral restricted series $C_z(x,y)$ such that
\begin{equation}\label{eq:polarization}
 \mathscr F_z^{(x)}\mathscr F_z^{(y)}K_z
 =p^{n-1}K_z-\Delta_z^{(x)} C_z(x,y)
       +(-1)^n\Delta_z^{(y)} C_z(y,x).
\end{equation}
Moreover the coefficients of total degree $m$ in $C_z$ have
valuation at least $m/2$.
\end{lemma}
\begin{proof}
Set $s_j=px+j$, $t_k=py+k$ and
$A_p(x)=(x+1/2)^nL(p(x+1))^n/(x+1)^n$ temporarily, in the
fraction field. Then
\[
 A_j(x)(s_j+1/2)^n=A_{j+1}(x)s_{j+1}^n,\qquad 0\le j<p,
\]
by the ratio of consecutive weights. In the summand with indices
$j,k$ write $K_z(s_j,t_k)$ as
\[
 \frac{s_j^n}{s_j+t_k}-z\frac{(s_j+1/2)^n}{s_j+t_k+1}
 -(-1)^n\left(\frac{t_k^n}{s_j+t_k}
             -z\frac{(t_k+1/2)^n}{s_j+t_k+1}\right).
\]
Multiply by $z^{j+k}A_j(x)A_k(y)$. The first two terms telescope
in $j$, the other two in $k$. The endpoint $j=p$ contributes
$A_p(x)s_p^n=p^n(x+1/2)^nL(p(x+1))^n$. The endpoint $j=0$
contributes $p^nx^n L(px)^n$. Hence the result is
$-\Delta_z^{(x)} C^*(x,y)+(-1)^n\Delta_z^{(y)} C^*(y,x)$, with
\[
 C^*(x,y)=p^n\sum_{k=0}^{p-1}
          \frac{z^k L(px)^n A_k(y)}{p(x+y)+k}.
\]
From the oddness proved in Lemma~3.1\,\cite{P02},
$L(px)L(-px)=1$. Subtract $p^{n-1}/(x+y)$ from $C^*$.
The remaining $k=0$ term has numerator
$p^{n-1}(L(px)^nL(py)^n-1)$ divisible by $x+y$.
To divide, replace $y$ by $v-x$, remove the vanishing constant
coefficient in $v$, and divide by $v$. All other denominators
have unit constant terms. The removed polar part contributes
\[
 p^{n-1}\left(\frac{x^n-(-y)^n}{x+y}
 -z\frac{(x+1/2)^n-(-y-1/2)^n}{x+y+1}\right).
\]
This proves the identity with $C_z=C^*-p^{n-1}/(x+y)$.

For the degree bound we record the more precise estimate
\begin{equation}\label{eq:divided}
 v_p([x^m]L(px+d)^n),\quad v_p([x^m]A_j(x))
 \ \ge\ m-v_p(m!)\ \ge\ m/2
\end{equation}
for all integers $d$. In the proof of Lemma~3.1\,\cite{P02}
pair the units $a,b$ with the same residue. Expanding
$(a/b)^j$ or successively taking $p$th powers gives
$v_p(a^{-j}-b^{-j})\ge1+v_p(j)$. Thus $v_p(c_j)\ge j+1$.
In the polynomial $T_j$ the loss is at most
$\lfloor\log_p(j+1)\rfloor\le v_p((j+1)!)$.
More precisely, a contribution in degree $m$ comes from an index
$\ell+1\ge m$ in that formula and has valuation at least
$j+1-v_p(\ell+1)$. Since
$v_p(\ell+1)\le v_p(m!)+(\ell+1-m)$, this is at least
$m-v_p(m!)$. For the last inequality, if $\ell+1>m$ and
$v_p(\ell+1)=a$, then $m\ge p^a-(\ell+1-m)$.
When $a>\ell+1-m$, this gives $m\ge p^{a-(\ell+1-m)}$.
The case $\ell+1=m$ is immediate.

The resulting series $\ell(x)$ is a sum of integral multiples
of $p^mx^m/m!$ with zero constant term. Exponentiating preserves
this property. Indeed, for $\sum j k_j=m$,
$m!/\prod_j (j!)^{k_j}k_j!$ counts partitions into blocks of
the specified sizes. Products preserve it by the binomial theorem.
Translation of the gamma arguments by integers adds only unit
constants, factors $1+px/c$ with $c$ a unit, and their reciprocals.
The carry factor $p^n(x+1/2)^n$ also satisfies the bound.
This proves \eqref{eq:divided}. Multiplying by
$(p(x+y)+k)^{-1}$ for $k\ne0$ preserves the weaker bound $m/2$.
The linear substitutions in the division at $k=0$ preserve total
degree and division lowers degree by one, proving the claim.
\end{proof}

\subsection{Reduction at both signs}
At $z=-1$ the leading term of $\Delta_z x^k$ is $-2x^{n+k}$.
Successive subtraction in descending degree gives unique linear
operators $\rho,Q$ on polynomials with
\[
 H=\rho H+\Delta_z QH,\qquad \deg\rho H<n.
\]
They preserve integrality and the Gauss norm bound, so they extend
to restricted series by continuity. In particular
$\mathscr H_{-1}=\mathcal B/\Delta_{-1}\mathcal B$ is free of rank
$n$, represented by these remainders.

At $z=1$ we need only $n=4,6$. Work initially over $\mathbb Q_p$.
Now $\deg\rho H<n-1$. To control the division set
$X=x+1/4$ and use $(x-1/4)^k$ in the domain of $\Delta_1$.
Its image is
\[
 (X+1/4)^n(X+1/2)^k-(X-1/4)^n(X-1/2)^k.
\]
It has leading term $(k+n/2)X^{k+n-1}$, and every other term
has smaller degree of the same parity. Thus $\rho$ preserves
parity in $X$. The division of a monomial of degree $m\ge n-1$
loses at most
\begin{equation}\label{eq:loss}
 L_n(m)=\sum_{\substack{n-1\le i\le m\\i\equiv m\bmod 2}}
             v_p(i+1-n/2)
\end{equation}
powers of $p$, for both the remainder and the quotient.
Each step uses one division followed by integral subtractions.
There are at most $m/(2p^a)+1$ terms divisible by $p^a$,
as $2$ is invertible. Therefore
$L_n(m)\le m/(2(p-1))+\lfloor\log_p m\rfloor$.
This is sufficient when the coefficient valuations are at least
$m/2-O(1)$, since $m/2-L_n(m)$ tends to infinity.
The same bound after translation follows by expanding each
power binomially. Both divisions converge on this class of series,
and the identities $\rho\Delta_z=0$, $Q\Delta_z=1$ hold on it
by polynomial approximation. For two variables one subtracts
the two losses, so all divisions on \eqref{eq:polarization}
converge as well.

Put $M=\rho\mathscr F_z$ on the space of remainders. The operator
$\mathscr F_z$ sends every integral restricted series into the
class just used, by \eqref{eq:divided} and expansion of $H(px+j)$.
The same argument applies to $B_z$ and $G$, also after multiplying
the input by a scalar in $\mathbb Q_p$ to allow a bounded denominator.
In particular $\rho\Delta_z B_z=0$, and if a quotient $QH$ merely
has coefficients tending to zero, $GQH$ still belongs to the
required degree class. By \eqref{eq:telint} we have
$\rho\mathscr F_z=\rho S_z$, and $\rho\mathscr F_z^r=M^r\rho$
on polynomials. In fact, reducing an intermediate term gives
$\mathscr F_z\Delta_z QH=\Delta_z GQH$, whose remainder vanishes.
Both at $-1$ and at $1$ the degree of $K_z$ in each variable
is below the reduction threshold. At $1$ its terms of total
degree $n-1$ cancel. Applying both remainder maps gives
\begin{equation}\label{eq:polarfinite}
 (M\otimes M) K_z=p^{n-1} K_z .
\end{equation}
For $z=-1$, subtraction in the centred variable also respects
parity, since the corresponding polynomial is the negative
\emph{sum} of the two products displayed above. Hence $M$ respects
the reflection law of $S_z$ at both signs.

\subsection{Three parameters at the negative sign}
Take $n=3$, $z=-1$. The parity factor is $1$. In centred variables
$X=x+1/4$, $Y=y+1/4$ we have
\[
 K_{-1}=2(X^2-XY+Y^2+1/16).
\]
Set $P=X^2+1/32$. The even tensor is
$2(P\otimes1+1\otimes P)$. Write $M1=a+bP$, $MP=c+dP$.
Comparing coefficients in \eqref{eq:polarfinite} gives
\[
 ac=bd=0,\qquad ad+bc=p^2.
\]
Consequently the matrix is either diagonal with $ad=p^2$ or
antidiagonal with $bc=p^2$.

For $H=1,P$, the full block $\mathscr F_{-1}H$ has degree at
most two modulo $p^3$. For $p\ge5$ this follows directly from
\eqref{eq:divided}. At $p=3$ the two terms $A_0=L(3x)^3$ and $A_1=L(3x+1)^3$
are unit series, and $A_2$ carries $3^3$. The coefficients in degrees $m\ge4$
still have valuation at least three. The cubic term of
$\exp(3\ell)$ has valuation at least three, since each positive
degree in the exponential expansion gains at least one additional
power on top of $m-v_3(m!)$. The rational shift factors have
coefficients in $3^m\Zp$ in degree $m$, and $H(px+j)$ has the
same property. This proves the assertion also at three.
Thus $b,d\in p^2\Zp$ and
$Q\mathscr F_{-1}H\in p^3\mathcal B$. Moreover $a\equiv\mathcal T_p(-1)
\bmod p$, by evaluation at zero in \eqref{eq:telmom}.
The diagonal alternative forces $a$ to be a unit. The antidiagonal
one forces $c$ to be a unit and $v_p(b)=2$.

Let $T_r=\mathcal T_{mp^r}(-1)$ and $U_r=\mathcal D_{mp^r}(P)$.
In the first alternative \eqref{eq:telmom} gives
$T_{r+1}=aT_r+O(p^{3r+3})$. Taking $m=1$ identifies $a=f_p(-1)$.
In the second alternative,
\[
 T_{r+1}=bU_r+O(p^{3r+3}),\qquad
 U_{r+1}=cT_r+O(p^{3r+3}).
\]
Substituting the second equation in the first at the next height
gives
\begin{equation}\label{eq:negativejump}
 T_{r+2}\equiv p^2T_r\pmod {p^{3r+5}}\quad(r\ge0).
\end{equation}
For $m=1$ we also have $T_1=bP(0)+O(p^3)$ and $P(0)=3/32$.
The nonunit case excludes $p=3$ by the small-prime table.
It follows that $v_p(T_1)=2$. Iterating \eqref{eq:negativejump}
then gives $v_p(T_{2j})=2j$ and $v_p(T_{2j+1})=2j+2$
for every $j\ge0$, since the error has strictly larger valuation.

\subsection{Two invariant planes at the positive sign}\label{sec:planes}
Let $z=1$ and $n=4,6$. We use the following polynomials in $X=x+1/4$,
\[
 P_4(X)=X^2,\qquad P_6(X)=2X^4+\tfrac3{16}X^2.
\]
Expanding $K_1$ in the centred variables gives respectively
\[
 Y^2-X^2,\qquad
 P_6(Y)-P_6(X)+X^3Y-XY^3.
\]
Since $M$ preserves parity, the even component of
\eqref{eq:polarfinite} gives
\[
 M1\otimes MP_n-MP_n\otimes M1
   =p^{n-1}(1\otimes P_n-P_n\otimes1).
\]
The right side has column space precisely $\langle1,P_n\rangle$,
so both images belong to that plane. Put $P=P_n$ and write
\begin{equation}\label{eq:planemat}
 \mathscr F_1 1=a+bP+\Delta_1 H,\qquad
 \mathscr F_1 P=c+dP+\Delta_1 I,\qquad ad-bc=p^{n-1}.
\end{equation}
Here and below we suppress the translation in $P$ when using it
as a test function of $x$.

\begin{lemma}\label{lem:planebounds}
The four entries are integral and $a\equiv\mathcal T_p(1)\bmod p$.
The following are lower bounds on valuations, taking the minimum
over all coefficients for a series.
\[
\begin{array}{cc|rrrr}
 n&p& b& d&H&I\\\hline
 4&3&2&2&2&2\\
 4&\ge5&3&3&4&4\\
 6&3&5&5&5&4\\
 6&5&4&5&5&5\\
 6&\ge7&5&5&6&6
\end{array}
\]
\end{lemma}
\begin{proof}
\emph{Step 1. Cost of reducing the tail.}
Use $S_1$ instead of $\mathscr F_1$ in both columns. This does not
change the remainders and changes each quotient by a multiple of
$p^n$ by \eqref{eq:telint}. Only even powers of $X$ occur.
In degree $i$ the coefficients have valuation at least
$\min_{k\ge i}(k-v_p(k!))$, by \eqref{eq:divided} and translation.
The terms with $i\ge n$ contribute to both the remainder and the
quotient with valuation at least
\[
 B_n(i)=\min_{k\ge i}(k-v_p(k!))-L_n(i).
\]
The lower bounds for these tails in the five rows, in order, are
$2,4,4,5,6$. Here are details of the small arithmetic estimate.
For $i\ge32$ the lower bound $i/4-\log_3 i$ exceeds four, and for
$p\ge5$ the stronger bound $5i/8-\log_5 i$ exceeds six.
Both increase. For $n=6,p=3$ and $i\ge10$ the bound is at least
five. To verify all finite entries it suffices to use
\[
\begin{array}{l}
 p=3,5,7,11,13,17,19,23,29,31,\qquad i=n,n+2,\ldots,30,\\
 b_i=\min_{i\le k\le63}\left(k-\sum_{a=1}^5\lfloor k/p^a\rfloor\right),
 \qquad
 B_n(i)=b_i-\sum_{j=n,n+2,\ldots,i}\sum_{a=1}^5
           {\bf1}_{p^a\mid j+1-n/2}.
\end{array}
\]
Larger $k$ give at least $32$, whereas $k=i$ gives at most $30$.
For larger primes the minimum is $i$ and the loss is zero.
For example the first four bounds at $n=6,p=3$ are $4,4,5,6$.
These operations are included in the verification file.

\emph{Step 2. The two leading coefficients.}
The remaining terms have degree at most $n-2$.
For $n=4,p\ge5$, the proof of Proposition~\ref{prop:cubicgain}
gives constancy modulo $p^3$ on both tests. The degree-two residue
comparison there uses only the positive reflection sign, even when
the first truncation is a nonunit. For $n=6,p\ge7$
the coefficient of $X^4$ vanishes modulo $p^5$ on both tests.
Indeed multiply the rational function in \eqref{eq:residue} for
$m=5,l=0$ by $1$ or by $P_6(t+1/4)$. Its degree at infinity is
at most $-4h-5+4\le-2$. After extraction of $Y^4$ only precision
modulo $p$ is needed. The extra factor in the actual operator
differs just by the shift $-p/4$, so the same comparison that gave
\eqref{eq:fourthres} applies. The leading coefficient of $P_6$ is
a unit. The tail estimates give the stated bounds on $b,d$.
For $n=4,p=3$ use the degree-two estimate $2-v_3(2!)=2$
and the tail bound. For $n=6,p=5$ the degree-four estimate is
four, and the tail bound is five. In all cases the low coefficients
and the tail are integral, and \eqref{eq:telmom} evaluated at $M=1$
gives the claimed residue of $a$ once $b,H$ vanish modulo $p$.

\emph{Step 3. Six parameters at three and five.}
At $p=3$ the column of $1$ admits one additional power in degrees
six and eight. To see this, write the nonnegative-digit factors as
a constant times $\exp(6\ell)$ times the sixth power of a rational
shift factor from Section~3\,\cite{P02}. In degree $k>0$ the
exponential has valuation at least $k-v_3(k!)+1$, by the partition
argument in Lemma~\ref{lem:polarization}. A shift alone has valuation
at least $k$. Thus for $k\ge3$ the product gains at least one over
$k-v_3(k!)$, since $v_3(i!)\le v_3(k!)$ for $i\le k$.
The carry part is already divisible by $3^6$. Reduction in degrees
six and eight costs at most one power, and from degree ten onwards
the preceding general estimate suffices. These estimates
persist after translation. Hence the first-column tail has
valuation at least five, including its quotient.
In degree four the exponential gains at least two over
$4-v_3(4!)$, since $\ell$ is odd and every partition contributing
to degree four has at least two blocks. In lower positive degrees
its valuations are at least $2,4,3$ respectively. In degree four
a pure rational shift contributes an extra power beyond $3^4$,
since the fourth coefficient of a sixth power over $\mathbb F_3$
is zero. For a product involving the cubic exponential term and
a linear shift, the linear coefficient of the sixth power also
vanishes over $\mathbb F_3$. Thus degree four has valuation at
least five. Degrees $k\ge5$ have that bound by the preceding
argument, so centring preserves it. We conclude $v_3(b)\ge5$.
In degree four for the second column the general bound gives
at least three. Now $a$ is a unit since $\mathcal T_3(1)\equiv2\bmod3$.
It follows that $d=(3^5+bc)/a$ has valuation at least five.
At $p=5$ the first column only requires $v_5(b)\ge4$.
The second-column constant $c$ is divisible by five, since
\[
 \sum_{j=0}^{2}w_j^6 P_6(j+1/4)\equiv0\pmod5.
\]
Here the three weights reduce to $1,4,1$, and the polynomial values
to $0,0,0$. The last assertion follows also from
$P_6(X)\equiv 2X^2(X^2-1)\bmod5$ at $X=-1,0,1$.
Again $a$ is a unit and the determinant gives $v_5(d)\ge5$.
\end{proof}

\subsection{A three-term relation before modular identification}
Write $t=a+d$, $T_r=\mathcal T_{mp^r}(1)$ and
$U_r=\mathcal D_{mp^r}(P)$. With $e_r,g_r$ denoting boundary
errors, \eqref{eq:telmom} and \eqref{eq:planemat} give
\[
 \begin{gathered}
 T_{r+1}=aT_r+bU_r+e_r,\qquad U_{r+1}=cT_r+dU_r+g_r,\\
 v_p(e_r)\ge nr+v_p(H),\qquad v_p(g_r)\ge nr+v_p(I).
 \end{gathered}
\]
Substitution eliminates $U_r$ and gives
\begin{align}
 T_{r+2}-tT_{r+1}+p^{n-1}T_r
 &= e_{r+1}-d e_r+b g_r\notag\\
 &\equiv0\pmod{p^{nr+\kappa}},\qquad r\ge0,\label{eq:threeheight}\\
 \kappa&=
 \begin{cases}
 4 & n=4,\ p=3,\\
 7 & n=4,\ p\ge5,\\
 9 & n=6,\ p=3,5,\\
 11& n=6,\ p\ge7.
 \end{cases}\notag
\end{align}
For example at $n=6,p=5$ the three error bounds beyond $6r$ are
$11,10,9$. The table proves \eqref{eq:threeheight} without a unit
condition. It also gives
\begin{equation}\label{eq:trfirst}
 \mathcal T_p(1)\equiv t\pmod {p^{n-1}}
\end{equation}
except initially for $n=4,p=3$. Indeed the difference is
$bP_n(1/4)+e_0-d$ at $m=1$, and $P_6(1/4)=5/256$ supplies the
extra power at five. For $n=4,p=3$, $\mathcal T_3(1)$ is a unit
and the first-level result below will give the same conclusion.

Suppose $p\nmid\mathcal T_p(1)$. By Hensel's lemma the polynomial
$Z^2-tZ+p^{n-1}$ has a unique unit root $\lambda$ and other root
$\mu=p^{n-1}/\lambda$. Apply \eqref{eq:threeheight} at $m=1$
and divide by $T_{r+1}$, a unit by Theorem~\ref{th:signs}.
The limit of the ratios satisfies $f_p(1)=t-p^{n-1}/f_p(1)$,
so $f_p(1)=\lambda$. In particular the first-level congruence of
Theorem~\ref{th:signs} also gives \eqref{eq:trfirst} at $n=4,p=3$.
For general $m$ put $E_r=T_r-\lambda T_{r-1}$ for $r\ge1$. Then
\[
 E_{r+2}=\mu E_{r+1}+O(p^{nr+\kappa}).
\]
Thus $v_p(E_r)\ge(n-1)r$ propagates once
$nr+\kappa\ge(n-1)(r+2)$ in this recursion. The first-level
estimate for all $m$ follows from the same column bounds as
\eqref{eq:trfirst} outside $(4,3),(6,5)$. The two exceptional
pairs require verification through heights three and two, respectively.

\emph{Finite details at the two exceptional pairs.}
For the following tests let
$V_r(x)=\mathscr F_1^r 1(x)-\lambda\mathscr F_1^{r-1}1(x)$.
We need $w_k^n V_r(k)$ to vanish modulo $p^{(n-1)r}$ for every
$k\ge0$, since $E_r$ is its sum for $0\le k<m$.
At $p=3,n=4$, Theorem~\ref{th:signs} gives
\[
 (\mathcal T_{81},\mathcal T_{243},\lambda)
       \equiv(11677,10424,8933)\pmod {3^9}
\]
using the quotient at height five. For $r=1,2,3$, set $D=3^{3r}$.
For every $0\le k<D$ the following integer calculation gives zero
modulo $D$.
\[
 \sum_{j=3^rk}^{3^r(k+1)-1}w_j^4-
 8933\sum_{j=3^{r-1}k}^{3^{r-1}(k+1)-1}w_j^4.
\]
For reproducibility, start with $v=0,w=1$. At index $j$ add
$3^{4v}w^4\bmod D$ to the running prefix. Remove all factors
of three from $2j+1$ and $2j+2$, adding their valuation difference
to $v$. Multiply $w$ by the ratio of their unit parts modulo $D$.
Take differences of the resulting prefixes at the four endpoints.
The numbers of zero residues are $27$, $729$ and $19683$. For general $k$
reduce it modulo $D$. The value of $V_r$ is unchanged modulo $D$
by integrality of the restricted series. The valuation of $w_k$
cannot decrease on adjoining higher digits, since it is the number
of carries in $k+k$ in base three. This follows from the factorial
valuation of $\binom{2k}k$. Thus all indices are covered.

At $p=5,n=6$, the first five values of $\mathscr F_1 1$ modulo
$3125$ are $3051,3051,3051,551,551$, using
$\sum_{j=0}^4(w_{5k+j}/w_k)^6$ at $0\le k<5$.
The series is constant modulo $5^4$ in all positive-degree
coefficients by the first column of \eqref{eq:planemat}.
After division of its nonconstant part by $5^4$, its reduction
depends only on $k\bmod5$. The last two classes have $5\mid w_k$.
This gives the first level since $\lambda\equiv3051\bmod3125$.
For the second level the quotient at height five gives
\[
 (\mathcal T_{625},\mathcal T_{3125},\lambda)
 \equiv(1795951,612126,1715551)\pmod {5^{10}}.
\]
By \eqref{eq:divided} the reduction of $V_2$ has degree at most
$19$ modulo $5^{10}$. For each $i=0,\ldots,4$ evaluate at
$k=i+5j$, $0\le j<20$. The exact rational expression
\[
 \sum_{a=0}^{24}(w_{25k+a}/w_k)^6
 -1715551\sum_{a=0}^4(w_{5k+a}/w_k)^6
\]
has numerator divisible by $5^{10}$ for $i=0,1,2$ and by $5^4$
for $i=3,4$, with denominator prime to five.
These $100$ integer tests use $w_a=\binom{2a}a/4^a$ directly
and are in the accompanying verification file.
The twentieth forward difference in $j$ vanishes modulo $5^{10}$.
Its leading coefficient is one, so divisibility at twenty consecutive
indices propagates indefinitely. For the last two classes the factor
$w_k^6$ supplies the six missing powers. This proves at all odd
primes the asserted unit congruences for $n=4,6$.

\section{Closed digit paths and the two corrected modular comparisons}
\label{sec:modulartrace}

The same operator that computes a truncation by an open sequence of
digits computes a character sum by closing the sequence into a cycle.
We prove this before identifying any modular forms. Set $q=p^r$, with
$p$ odd and $r\ge1$. Write $\phi_q$ for the quadratic character of
$\mathbb F_q$, extended by zero. For $n\ge2$ and $u=\pm1$ put
\begin{equation}\label{eq:kummertrace}
 t_r=(-1)^{n-1}
 \sum_{\substack{x_i\in\mathbb F_q^\times\\x_1\cdots x_n=u}}
 \phi_q\left(\prod_{i=1}^n(1-x_i)\right).
\end{equation}
We keep the notation $\mathscr F_u$ for the complete-block operator.
In terms of ordinary digits it is
\[
 (\mathscr F_u H)(x)=\sum_{d=0}^{p-1}u^d
 \left(L(px+d)\,[p(x+1/2)]^{[d>h]}\right)^n H(px+d),
 \qquad h=(p-1)/2.
\]
Brackets in an exponent denote an indicator. Indeed replacing $d>h$
by the negative digit $d-p$ changes $x$ to $x+1$ in the argument
of $L$ and introduces the factor $p(x+1/2)$ by the endpoint
calculation in Lemma~\ref{lem:endpoint}. The same calculation gives
$(\mathscr F_u^r1)(0)=\mathcal T_{p^r}(u)$.

\subsection{A trace identity without an ordinarity assumption}

\begin{lemma}\label{lem:gktrace}
In the monomial basis of $\mathcal B_0=\Zp\langle x\rangle$ the
diagonal sum converges and satisfies
\[
 \operatorname{Tr}(\mathscr F_u^r)=t_r+\frac{q^n}{1-q}.
\]
\end{lemma}
\begin{proof}
\emph{Step 1. The trace of a branch.}
For $b\in\Zp$ and $A\in\mathcal B_0$, consider $H\mapsto
A(x)H(b+qx)$. If $A(x)=\sum_{k\ge0}A_k x^k$, the diagonal sum is
\[
 \sum_{j\ge0}\sum_{k=0}^j A_k\binom jk b^k q^{j-k}
 =\sum_{k\ge0}\frac{A_k b^k}{(1-q)^{k+1}}
 =\frac{1}{1-q}A\left(\frac{b}{1-q}\right).
\]
Indeed $A_k\to0$ and $q^{j-k}\to0$ as $j-k\to\infty$ justify
the rearrangement, and the inner negative-binomial series gives
the middle expression. Iteration yields one such branch for each
$b=\sum_{i=0}^{r-1} d_i p^i$, $0\le b\le q-1$. Its substitutions,
read from the last digit applied to the first, are evaluated along
the unique cycle
\[
 x_i=d_i+p x_{i+1},\qquad x_r=x_0=b/(1-q).
\]
Thus the numerator of its trace is the product of the digit weights,
with $L$ evaluated at $x_i$ and the factor $p(x_{i+1}+1/2)$ included
when $d_i>h$. The sign is $u^b$ since $p$ is odd.

\emph{Step 2. Character orthogonality.}
For the Teichm\"uller character $\omega$ of $\mathbb F_q^\times$ put
$J_b=\sum_{x\ne0}\omega^{-b}(x)\phi_q(1-x)$.
Expanding the indicator of the product condition gives
\[
 t_r=\frac{(-1)^{n-1}}{q-1}
       \sum_{b=0}^{q-2}u^b J_b^n.
\]
For these indices write $y_i=-x_i$. Then $0\le y_i<1$,
$py_{i+1}=y_i+d_i$ and the $y_i$ are the fractional parts of the
cyclic shifts of $b/(q-1)$. Put $e_i=[y_i>1/2]$. The Jacobi sum form
of Gross--Koblitz \cite{TwGK} gives
\begin{equation}\label{eq:gkcycle}
 -J_b=(-p)^{\sum_i e_i}
 \prod_i\frac{\Gamma_p(y_i)\Gamma_p(1/2)}
                    {\Gamma_p(y_i+1/2-e_i)}.
\end{equation}
In fact, in the quotient of Gauss sums the exponent of the
Gross--Koblitz uniformizer is
$(p-1)\sum_i(y_i+1/2-\{y_i+1/2\})$, and its $(p-1)$st power
is $-p$. If $b=0$, both sides are $1$. At $b=(q-1)/2$ the two
characters are quadratic and the Gauss sum quotient needs a separate
interpretation. Directly $J_b=-\phi_q(-1)$, by the substitution
$x\mapsto x/(1-x)$, and the right side in \eqref{eq:gkcycle} is
$(\Gamma_p(1/2)^2/\Gamma_p(1))^r=(-1)^{hr}$. These two exceptions
explain the strict inequality in $e_i$.

\emph{Step 3. Redistributing the carries.}
Reflection gives
\[
 \frac{\Gamma_p(y_i)\Gamma_p(1/2)}
      {\Gamma_p(y_i+1/2)}
 =(-1)^{[d_i>h]}L(x_i).
\]
To see the sign, the ratio of the two sides before inserting the
sign is $(-1)^{a_0(y_i)+a_0(y_i+1/2)+h+2}$.
Here $a_0(y_i)=p-d_i$ and $a_0(y_i+1/2)=h+1-d_i+p[d_i>h]$.
For $e_i=1$ the correction from shifting the denominator down by
one is $x_i+1/2$ if $d_i\ne h$ and $-1$ otherwise.
Now $e_{i+1}=1$ precisely when $d_i>h$ or when $d_i=h$ and $e_i=1$.
Summing over the cycle shows that the three signs from $-p$,
reflection and the $-1$ corrections cancel. Also
$x_i+1/2=p(x_{i+1}+1/2)$ whenever $d_i=h$.
Consequently
\begin{align*}
 -J_b
 &=\prod_i L(x_i)\,
   p^{\sum_i e_i}\prod_{\substack{e_i=1\\d_i\ne h}}(x_i+1/2)\\
 &=\prod_i L(x_i)\prod_{d_i>h}p(x_{i+1}+1/2).
\end{align*}
For the last equality, start with
$\prod_{e_{i+1}=1}p(x_{i+1}+1/2)$ and remove the factors with
$d_i=h$ using the displayed relation. If a factor $x_i+1/2$
vanishes, the cycle is the constant half cycle already handled.
This proves the branch formula for $0\le b\le q-2$ after taking
the $n$th power. The one word missing from the character group has
all digits $p-1$, all $x_i=-1$, and $L(-1)=-2$ by the functional
equation. It contributes $q^n/(1-q)$, which proves the identity.
\end{proof}

\begin{lemma}\label{lem:unitgk}
Suppose that $t_r=\sum_j m_j\alpha_j^r$ for all $r\ge1$ with
distinct nonzero algebraic integers $\alpha_j$ and nonzero signed
integer multiplicities $m_j$. Fix an embedding of the number field
of these roots into $\overline{\mathbb Q}_p$.
If $\mathcal T_p(u)$ is a unit, exactly one $\alpha_j$ is a unit,
with multiplicity $1$, and it equals $f_p(u)$. Otherwise no
$\alpha_j$ is a unit.
\end{lemma}
\begin{proof}
Fix $k\ge1$. Modulo $p^k$ the image of $\mathscr F_u$ is contained in
the polynomials of degree less than some $D$. Indeed $H(px+d)$ has
its coefficient in degree $a$ divisible by $p^a$, uniformly for all
$H\in\mathcal B_0$. Each of the finitely many prefactors in the
operator is a restricted series. Truncating these prefactors modulo
$p^k$ gives the desired bound. The diagonal sum of every positive
power therefore agrees modulo $p^k$ with the trace of the corresponding
power of the finite matrix on the first $D$ monomials.

Modulo $p$ the operator sends every function to a constant and sends
$1$ to $\mathcal T_p(u)$. If this vanishes, its square is zero
modulo $p$ and its $2k$th power vanishes modulo $p^k$. Otherwise
the characteristic polynomial of the matrix reduces to
$X^{D-1}(X-\mathcal T_p(u))$. The coprime factors lift by Hensel's
lemma. B\'ezout's identity applied to the matrix splits the free
module over $\mathbb Z/p^k\mathbb Z$ into two direct summands.
The first is nilpotent modulo $p$ and hence nilpotent modulo $p^k$.
The other has rank one by reduction, and the matrix acts there by
a unit $\lambda_k$. For sufficiently large $r$ this gives both
$\operatorname{Tr}(\mathscr F_u^r)\equiv\lambda_k^r$ and
$\mathcal T_{p^{r+1}}(u)\equiv\lambda_k\mathcal T_{p^r}(u)$
modulo $p^k$. Theorem~\ref{th:signs} identifies
$\lambda_k\equiv f_p(u)\bmod p^k$.

Lemma~\ref{lem:gktrace} now implies that the sum of the powers of
the unit roots, after subtracting $f_p(u)^r$ in the ordinary case,
tends to zero $p$-adically. Combine equal bases in this difference.
For $s$ distinct remaining units take $s$ consecutive values
starting at $r$ and multiply by the inverse Vandermonde matrix.
Every remaining coefficient times its unit to the power $r$ must
tend to zero, forcing every coefficient to vanish.
\end{proof}

\subsection{The cohomology of the product constraint}

\begin{lemma}\label{lem:kummercmp}
For $n\ge3$ and $u=\pm1$ let $U$ be the open part of
$\prod x_i=u$ where $x_i\ne0,1$ and let $\mathcal L$ be the
anti-invariant rank-one sheaf for $v^2=\prod_i(1-x_i)$, with
coefficients in $\mathbb Q_2$. The virtual representation
\[
 W=(-1)^{n-1}\sum_j(-1)^j
       H_c^j(U_{\overline{\mathbb Q}},\mathcal L)
\]
is unramified at every odd prime and has trace $t_r$ at the $r$th
power of geometric Frobenius at $p$. For $u=-1$ only degree $n-1$
occurs and its dimension is $n$. If also $n$ is odd, the involution
$I:(x_i,v)\mapsto(x_i^{-1},v)$ splits this space into rational
$2$-adic representations $W^+,W^-$ of dimensions $(n+1)/2,(n-1)/2$.
\end{lemma}

\begin{proof}
\emph{Step 1. A relative compactification.}
Work over $\mathbb Z[1/2]$. Take homogeneous coordinates
$t_0,\ldots,t_{n-1}$ on $\mathbb P^{n-1}$, put $t_n=ut_0$ and
$x_i=t_i/t_{i-1}$. The inverse on the torus sets $t_0=1$ and
$t_i=x_1\cdots x_i$. The defining function for the cover is
\[
 P=\prod_{i=1}^n(t_{i-1}-t_i)\Big/\prod_{i=0}^{n-1}t_i .
\]
The boundary consists of the coordinate hyperplanes and the
consecutive difference hyperplanes. Blow up the coordinate subspaces
on which a proper cyclic interval of at least two coordinates vanishes,
taking strict transforms in decreasing order of interval length.
At the generic point of a length-$a$ center there are $a$ denominator
and $a-1$ numerator factors. Thus the exceptional divisor has order
$-1$ in $P$.

Here is a local verification of the crossings. At any given point
the zero coordinates occur in disjoint consecutive blocks. The
relevant centers are subintervals within a block. Nonzero neighboring
coordinates that satisfy an equality form paths, and their differences
are independent local coordinates after normalizing one nonzero
coordinate. Within a block of length $a$, rescaling coordinates by
units reduces the equations to the coordinate walls and ordinary
consecutive differences. The first blowup in this block is its origin.
In a chart divide by a chosen pivot coordinate, leaving a normalized
list with pivot $1$ and an independent exceptional parameter. The
strict transforms are the same coordinate and difference equations
in the normalized list. Intervals through the pivot have no strict
transform in this chart. The remaining zero blocks have length
less than $a$. Induction, beginning with a single coordinate wall,
proves that the boundary has relative simple normal crossings there.
Equations in disjoint blocks and the nonzero path coordinates use
separate variables. When all coordinates are nonzero the only
possible cycle of equalities requires $u=1$. At this one point
all $n$ differences vanish and any $n-1$ are independent.
Blowing up the point separates them into a general-position
hyperplane arrangement on the exceptional projective space, with
the exceptional parameter independent of those equations. Its
order in $P$ is $n$.

\emph{Step 2. Specialization.}
Blow up pairwise intersections of odd-order boundary components until
the odd components are disjoint. Each new exceptional order is even,
being the sum of the two orders at the generic intersection.
A pair of strict transforms so separated stays disjoint. Locally
these are blowups of coordinate intersections, so the relative simple
normal crossings property persists. Normalizing in the double cover
now gives locally, after removing squares and an \'etale change for
a unit, either two sheets or the equation $v^2=z_1$ for a boundary
coordinate $z_1$. In particular the resulting proper cover is smooth
over the base, with relative simple normal crossings boundary.
Proper smooth base change on the cover and on the intersections of
its boundary components, followed by the alternating resolution
of the boundary, shows that compactly supported cohomology of the
open cover is lisse over the base and commutes with specialization.
Indeed the resolution has lisse terms on its cohomology page, and
kernels, images and extensions in this finite spectral sequence
remain lisse. Take the anti-invariant summand under the deck
transformation. This proves the unramified assertion, functorially
for automorphisms of the open cover. The trace formula
\cite{TwMilne} gives \eqref{eq:kummertrace}, because the trace on
the anti-invariant stalk over a rational point is the quadratic
character of $P$.

\emph{Step 3. Concentration at $-1$.}
Before the extra blowups of Step 2, all boundary orders for $u=-1$
are odd. Over $\mathbb C$ the local monodromy around every component
is $-1$. On a punctured normal polydisc the local cohomology is
computed by the tensor product of the circle complexes, each with
differential $-2$. At each boundary point this complex is acyclic.
Hence extension by zero equals derived direct image and the map
from compactly supported to ordinary cohomology is an isomorphism.
The smooth affine variety $U$ of complex dimension $n-1$ has the
homotopy type of a CW complex of real cell dimension at most $n-1$
by the affine Lefschetz theorem \cite{TwAndreotti}. Ordinary
cohomology with local coefficients therefore vanishes above $n-1$,
and duality gives vanishing for compact supports below $n-1$.
Comparison transfers the conclusion to the $2$-adic sheaf.

The compactly supported Euler characteristic for a local system is
its rank times that of the base by a finite stratified triangulation.
Inclusion-exclusion for $x_i=1$ leaves only the $n$ choices of
$n-1$ imposed equalities. Fewer leave a positive-dimensional torus
with Euler characteristic zero, and all $n$ are incompatible with
$u=-1$. Thus $\chi_c(U)=(-1)^{n-1}n$.

\emph{Step 4. Rational splitting.}
For odd $n$ and $u=-1$, replacing each $x_i$ by its reciprocal
multiplies $P$ by $(-1)^n/u=1$, so $I$ acts over the ground field.
Its only fixed point on $U$ has all $x_i=-1$ and it fixes both
points of the cover there. The alternating trace on the anti-invariant
part is $2-1=1$. Indeed for a finite-order action an equivariant
triangulation and barycentric subdivision leave only the fixed
simplices in the alternating trace with compact supports, and the
invariant part for the deck action is the cohomology of the base.
The degree $n-1$ is even. The two dimensions now follow from
their sum and difference.
\end{proof}

\subsection{The eigenform at level 256}

To remove the sign ambiguity, write $\chi_a(p)=(\frac{a}{p})$ at
odd primes, and set $\eta_j=\eta(j\tau)$. Use $Q=e^{2\pi i\tau}$
for the Fourier variable in this subsection. Put
\[
 C=\eta_1^2\eta_2\eta_4\eta_8^2=\sum c_j Q^j,\qquad
 B=\eta_4^6=\sum b_j Q^j .
\]
Write $P_a$ for projection to exponents congruent to $a$ modulo $8$.
With $\kappa^2=-2$ define
\begin{align}
 G&=P_1\left(\frac{\eta_4^4\eta_8\eta_{16}^2}{\eta_{32}}\right)
      -2\kappa\eta_8^5\eta_{32}
      +4\eta_8^3\eta_{32}^3 \notag\\
  &\hspace{10mm}
      +2P_5\left(\frac{\eta_1^4\eta_{16}\eta_{64}^2}{\eta_4}\right)
      +8\kappa P_7\left(\eta_4^2\eta_{16}^2\eta_{64}^2\right)
    =\sum \delta_j^*Q^j .\label{eq:twform}
\end{align}
This normalization matters even away from the two sign discrepancies
in Section~\ref{sec:signcheck}. In the order of the odd exponents
from $1$ through $29$, the coefficients of $G$ are
\[
 1,-2\kappa,4,8\kappa,1,10\kappa,20,-8\kappa,
 -10,-10\kappa,32,-8\kappa,-9,-20\kappa,20 .
\]
The displayed expansion in \cite[Conjecture~1.4]{BD} agrees at
all these indices except $25$, where it prints $+9$.
An eigenform with coefficient $4$ at $5$ and character $\chi_{-4}$
must have coefficient $4^2-\chi_{-4}(5)5^2=-9$ at $25$. We specify
the eigenform by \eqref{eq:twform} rather than inferring a unique
form from the short expansion.

\begin{lemma}\label{lem:twforms}
The forms $C,B,G$ are normalized cuspidal Hecke eigenforms of weight
three on $\Gamma_0(N)$ for $N=8,16,256$, with characters
$\chi_{-8},\chi_{-4},\chi_{-4}$, respectively.
\end{lemma}
\begin{proof}
For a quotient $\prod_{\delta\mid N}\eta_\delta^{r_\delta}$
in the formulas, check the two eta congruences and cusp orders
\cite[Theorems~1.64--1.65]{TwOno}. The following rows give
$\sum\delta r_\delta/24$, $\sum(N/\delta)r_\delta/24$,
the parity of $\sum v_2(\delta)r_\delta$ and the minimum over
$c\mid N$ of $\sum (N/\delta)\gcd(c,\delta)^2r_\delta$.
\[
\begin{array}{c|rrrr}
 &\text{first}&\text{second}&\text{parity}&\text{minimum}\\\hline
 C&1&1&1&24\\
 B&1&1&0&24\\
 G_1&1&13&0&312\\
 G_2&3&7&0&168\\
 G_3&5&5&0&120\\
 G_4&6&41&0&384\\
 G_5&7&7&0&168
\end{array}
\]
Here $G_i$ denotes the $i$th eta quotient in \eqref{eq:twform},
before scalar multiplication and projection. The weight is three
in every row. The character is therefore the quadratic symbol
with numerator $-\prod\delta^{r_\delta}$, and all cusp orders are
positive. To justify projection write $P_a$ as the average of the
eight translates $\tau\mapsto\tau+j/8$ weighted by
$\exp(-2\pi i a j/8)$. For
$\left(\begin{smallmatrix}a'&b\\c&d\end{smallmatrix}\right)
\in\Gamma_0(256)$, conjugation by this translation adds
$(d-a')j/8-cj^2/64$ to the upper right entry and subtracts $cj/8$
from $d$. These are integral changes since $a'\equiv d\bmod8$ and
$256\mid c$. The character is unchanged, and translations send cusps
to cusps. This proves the modularity assertions including projection.

For clarity we detail a finite Hecke certificate. Let
$D=\lfloor 3[\mathrm{SL}_2(\mathbb Z):\Gamma_0(N)]/12\rfloor$.
The three bounds are $3,6,96$. For coefficients $a_m$ of each
form, the following recurrence was checked for every prime
$\ell\le D$ and $1\le m\le D$:
\[
 a_{\ell m}+\chi(\ell)\ell^2 a_{m/\ell}=a_\ell a_m
 \quad (a_{m/\ell}=0\text{ if }\ell\nmid m).
\]
At $\ell=2$ this is the $U_2$ formula, with character value zero.
The file \texttt{modular\_trace.py} carries out these tests over
$\mathbb Z[\kappa]$ using the pentagonal-number expansion through
$D^2$. The first $D$ coefficients therefore vanish for
$T_\ell F-a_\ell F$ for each form $F$. The valence bound gives
equality of forms. The Hecke product and prime-power recursions
then give $T_m F=a_m F$ for all $m\le D$, using $a_1=1$.
For arbitrary $k$ the $m$th coefficient of $T_k F$ is the first
coefficient of $T_m T_k F=T_k T_m F$, hence is $a_m a_k$ for
$m\le D$. Applying the same bound once more yields the assertion
for every $k$.
\end{proof}

\subsection{Identifying both summands}

Use $\rho_F$ for the two-dimensional representation attached to an
eigenform $F$ in Lemma~\ref{lem:twforms}, in the convention where
geometric Frobenius has trace $a_p(F)$ and determinant
$\chi_F(p)p^2$. Denote by $\mathbb Q_2(-1)$ the representation with
geometric Frobenius $p$. Quadratic characters have the same values
in either Frobenius convention.

\begin{proposition}\label{prop:modpieces}
At $u=-1$ the two summands of Lemma~\ref{lem:kummercmp} have the
following semisimplifications over $E=\mathbb Q_2(\kappa)$:
\[
\begin{array}{c|cc}
 n & (W^+)^{\mathrm{ss}} & (W^-)^{\mathrm{ss}}\\\hline
 3 & \chi_{-1}\otimes\rho_C &
      \chi_{-1}\otimes\mathbb Q_2(-1)\\
 5 & \chi_2\otimes\operatorname{Sym}^2\rho_G &
      \rho_B\otimes\mathbb Q_2(-1).
\end{array}
\]
On the right semisimplification is understood throughout.
\end{proposition}
\begin{proof}
By Deligne's theorem \cite{TwDeligne} the systems of eigenvalues
away from the level give the indicated representations over the
completions of the coefficient fields, passing to the underlying
newform if necessary. We use the dual if Frobenius is normalized
arithmetically. These coefficient fields are contained in $E$ by
the formulas of Lemma~\ref{lem:twforms}. Every level and every
character conductor is a power of two. Lemma~\ref{lem:kummercmp}
gives the same finite ramification restriction on the geometric side.
Moreover $X^2+2$ is Eisenstein, so $E$ is totally ramified with
residue field $\mathbb F_2$. The dimensions on the two sides agree
by the splitting lemma. Pad each side by the same number of trivial
summands to reach dimension three. We can now apply the dimension-three
trace test of Greni\'e \cite[\S4, end of the example]{TwGrenie}.
It suffices to compare traces at
\[
 5,7,11,13,17,19,23,31,73,137,257,337 .
\]
For the geometric Frobenius convention, apply the arithmetic version
to the duals. We give the trace comparison in detail.

For $W$ the ordinary trace is $t_1$ of \eqref{eq:kummertrace}.
Write $t'_1$ for the trace with $I$ inserted. The twisted trace
formula counts points satisfying $x_i^p=x_i^{-1}$ and $x_1\cdots x_n=-1$,
with the local sign from the cover. Equivalently one descends the
open cover from $\mathbb F_{p^2}$ using the order-two automorphism
$I$ and applies the ordinary trace formula to the descended variety.
Since $P^p=P$ on this set and $I$ leaves $v$ unchanged, that sign
is $\phi_p(P)$. An index with $x_i=1$ contributes zero.
The two traces are $(t_1+t'_1)/2$ and $(t_1-t'_1)/2$.

Both sums require only polynomial multiplication. Let $a$ generate
$\mathbb F_p^\times$. In $\mathbb Z[X]/(X^{p-1}-1)$ take the
coefficient of $X^{(p-1)/2}$ in
\[
 \left(\sum_{j=0}^{p-2}\phi_p(1-a^j)X^j\right)^n.
\]
This is $t_1$ since $n$ is odd. For $t'_1$ take $\zeta$ of order
$2(p+1)$ in $\mathbb F_{p^2}^\times$. Its square generates the
norm-one group. Set $s_0=0$ and for $1\le j\le p$ put
\[
 s_j=(1-\zeta^{2j})^{(p-1)/2}\zeta^{j-(p+1)/2}.
\]
Each $s_j$ is a sign since $(1-\zeta^{2j})^{p-1}=-\zeta^{-2j}$.
If $\sum j_i=(p+1)/2+k(p+1)$, the sign of the product is
$(-1)^{(n-1)/2-k}\prod_i s_{j_i}$. Hence $t'_1$ is
$(-1)^{(n-1)/2}$ times the coefficient of $X^{(p+1)/2}$ in
$(\sum_{j=0}^p s_j X^j)^n$ modulo $X^{p+1}+1$.
Here are the resulting traces.
\[
\begin{array}{r|rr|rr}
 p & W^+_3 & W^-_3 & W^+_5 & W^-_5\\ \hline
 5&0&5&9&-30\\
 7&0&-7&-79&0\\
 11&-14&-11&79&0\\
 13&0&13&-231&130\\
 17&2&17&-189&-510\\
 19&34&-19&-161&0\\
 23&0&-23&401&0\\
 31&0&-31&961&0\\
 73&-142&73&-5229&-8030\\
 137&-238&137&-1869&28770\\
 257&386&257&56451&-131070\\
 337&-478&337&88931&-117950
\end{array}
\]
On the modular side the four traces are
\[
 \chi_{-1}(p)c_p,\quad \chi_{-1}(p)p,\quad
 \chi_2(p)\big((\delta_p^*)^2-\chi_{-1}(p)p^2\big),\quad p b_p .
\]
Indeed $\alpha^2+\alpha\beta+\beta^2=(\alpha+\beta)^2-\alpha\beta$
for the two roots of the weight-three polynomial of $G$. The Fourier
expansions above reproduce each entry exactly, as verified in
\texttt{modular\_trace.py}. These are all the tests required by
the cited theorem. Cancelling the common trivial summands proves
the proposition.
\end{proof}

\begin{proposition}[Corrected comparisons at the negative sign]
\label{prop:modtraces}
For $n=3,5$, respectively, set
\[
 A_{3,p}=\chi_{-1}(p)c_p,\qquad
 A_{5,p}=\chi_2(p)\big((\delta_p^*)^2-2\chi_{-1}(p)p^2\big).
\]
At every odd prime, $\mathcal T_p(-1)$ is a unit precisely when
$A_{n,p}$ is a unit. In that case $f_p(-1)$ is the unique unit
root of
\[
 X^2-A_{n,p}X+D_{n,p},\qquad
 D_{3,p}=\chi_{-8}(p)p^2,\quad D_{5,p}=p^4.
\]
In particular, with $d_p^*=\chi_{-8}(p)((\delta_p^*)^2-2p^2)$,
\[
 \mathcal T_p(-1)\equiv
 \begin{cases}
 \chi_{-1}(p)c_p & (n=3),\\
 \chi_{-1}(p)d_p^* & (n=5)
 \end{cases}
 \pmod{p^2}
\]
at every such ordinary prime. For three parameters one also has
$\mathcal T_p(-1)\equiv A_{3,p}-D_{3,p}/A_{3,p}\pmod{p^3}$.
\end{proposition}
\begin{proof}
All eigenvalues of $W^-$ are divisible by $p$ by the Tate twists
in Proposition~\ref{prop:modpieces}. For $n=3$ the characteristic
polynomial of $W^+$ is exactly the indicated quadratic, since
the scalar quadratic twist has square one. For $n=5$, if
$\alpha,\beta$ are the roots for $G$, then the middle eigenvalue
$\chi_2(p)\alpha\beta=\chi_2(p)\chi_{-1}(p)p^2$ is a nonunit.
The remaining eigenvalues $\chi_2(p)\alpha^2,\chi_2(p)\beta^2$
have sum $A_{5,p}$ and product $p^4$. All eigenvalues here are
algebraic integers. The indicated quadratic has a unit root
precisely when its trace is a unit, since its constant coefficient
is divisible by $p$. Lemma~\ref{lem:unitgk} identifies the root.
Now $f_p(-1)=A_{n,p}-D_{n,p}/f_p(-1)$ gives
$f_p(-1)\equiv A_{n,p}\bmod p^{n-1}$. For $n=5$ the congruence
$A_{5,p}\equiv\chi_{-1}(p)d_p^*\bmod p^2$ uses
$\chi_{-1}\chi_{-8}=\chi_2$. For $n=3$ replacing the denominator
by $A_{3,p}$ costs at least four powers of $p$. Apply
Theorem~\ref{th:signs} to finish.
\end{proof}

Thus the trace correction in dimension five contains two pieces.
The exterior character gives the required sign modulo $p^2$.
Inside the trace it is the determinant $\chi_{-1}(p)p^2$ of the
weight-three form that must be subtracted twice before one can
use the polynomial at arbitrary precision.

\section{Seven parameters and the residual quartic}\label{sec:twseven}

The last example of \cite[\S4, p.~955]{BD} suggests a further
factorization. We use the polynomial convention
$P_p(T)=\det(1-T\operatorname{Frob}_p\mid W)$, so that
$\log P_p(T)=-\sum_{r\ge1}t_rT^r/r$. Our $t_r$ is the finite
hypergeometric sum $H_q(u)$ of \cite[\S4]{BD}. Indeed in $J_b$ make
the substitution $x=y/(y-1)$, omitting the zero summand at $x=1$.
The resulting Jacobi sum is
\[
 \omega^{-b}(-1)J(\omega^{-b},\phi_q\omega^b)
 =\omega^{-b}(-1)\frac{g_q(\omega^{-b})g_q(\phi_q\omega^b)}
                              {g_q(\phi_q)}.
\]
The product character is nontrivial. Inserting this expression
in the orthogonality formula for $t_r$ gives the stated convention.

Let $i^2=-1$ and define
\[
 H=\eta_2^4\eta_8^2+4(1+i)\eta_4^2\eta_{16}^4
     =\sum_{j\ge1}\varphi_j Q^j,\qquad
 a_p^*=\chi_{-1}(p)\varphi_p^2-2p^2.
\]
The coefficients through $Q^{23}$ agree with the form identified
by Roberts in \cite[p.~955]{BD}. This is a weight-three normalized
eigenform on $\Gamma_0(32)$ with character $\chi_{-4}$.
Indeed the two rows in the eta check of Lemma~\ref{lem:twforms}
are $(1,3,0,72)$ and $(3,1,0,24)$. The same Hecke check has bound
$12$ and requires $60$ coefficient comparisons. The verifier uses
the relation $i^2=-1$ and the same pentagonal series.

\begin{proposition}\label{prop:twseven}
For $n=7$, $u=-1$ and every odd $p$,
\[
 P_p(T)=(1-p^3T)(1-pa_p^*T+p^6T^2)Q_{4,p}(T),
 \qquad Q_{4,p}(T)=\det(1-T\operatorname{Frob}_p\mid W^+).
\]
For $p\equiv3,5\bmod8$, writing $\gamma_p$ for the trace on $W^+$,
\[
 Q_{4,p}(T)=(1-p^6T^2)(1-\gamma_p T+p^6T^2).
\]
In this case ordinarity is equivalent to $p\nmid\gamma_p$.
At ordinary primes in these two classes $f_p(-1)$ is the unit
root of $X^2-\gamma_p X+p^6$ and agrees with $\gamma_p$ modulo
$p^6$. In particular $\mathcal T_p(-1)\equiv\gamma_p\bmod p^2$.
\end{proposition}
\begin{proof}
\emph{Step 1. The three-dimensional summand.}
The same trace comparison as in Proposition~\ref{prop:modpieces}
now uses $\mathbb Q_2(i)$, a totally ramified extension since $i-1$
satisfies $X^2+2X+2=0$. At the twelve primes in the same order, the
traces on $W^-$, computed by the two convolutions there, are
\begin{gather*}
 -105,\ 105,\ -1155,\ 351,\ 595,\ -4123,\ 24633,\ 1953,\\
 -71029,\ 3242379,\ -16973565,\ -35036205 .
\end{gather*}
They are exactly $p(\chi_{-1}(p)\varphi_p^2-p^2)$.
Greni\'e's criterion therefore identifies the semisimplification
with that of
$\chi_{-1}\otimes\operatorname{Sym}^2\rho_H\otimes\mathbb Q_2(-1)$.
The product of the original two roots for $H$ is
$\chi_{-1}(p)p^2$, so the mixed term becomes $p^3$.
The two remaining terms have sum $pa_p^*$ and product $p^6$.
In particular the character inside the determinant correction
gives $a_p^*=\chi_{-1}(p)(\varphi_p^2-2\chi_{-1}(p)p^2)$.
This differs from the coefficient printed in \cite[p.~955]{BD}
when $p\equiv3\bmod4$.

\emph{Step 2. The determinant is a global character.}
The clean comparison of compact and ordinary cohomology in
Lemma~\ref{lem:kummercmp}, together with $\mathcal L^{\otimes2}$
trivial, gives a perfect symmetric pairing on the middle cohomology
with values in $\mathbb Q_2(-6)$. The involution is an isometry, so
the two eigenspaces are orthogonal and the restrictions nondegenerate.
Thus $W^+(3)$ is orthogonal of rank four. Its determinant is a
quadratic character unramified at all odd primes. The only possibilities
are $1,\chi_{-1},\chi_2,\chi_{-2}$, since a quadratic field has
squarefree radicand dividing $2$ up to sign. Values at $3$ and $5$
distinguish all four.

Compute the power traces $s_j$ of $W^+$ for these primes by
subtracting $p^{3j}+v_j$ from $t_j$, where
\[
 v_0=2,\qquad v_1=pa_p^*,\qquad
 v_j=pa_p^*v_{j-1}-p^6v_{j-2}.
\]
The ordinary cyclic convolution from Proposition~\ref{prop:modpieces}
works over $\mathbb F_{p^j}$ with a primitive generator. For
$1\le j\le4$ it gives
\[
\begin{array}{c|rrrr}
 p&s_1&s_2&s_3&s_4\\\hline
 3&-22&484&37466&948676\\
 5&90&8100&-3489750&535922500
\end{array}
\]
Starting at $e_0=1$, the recursion
$k e_k=\sum_{j=1}^k(-1)^{j-1}e_{k-j}s_j$ yields
$e_4=-531441$ and $-244140625$, respectively. In each case this
is $-p^{12}$, so $\det W^+(3)=\chi_2$.

\emph{Step 3. Orthogonal symmetry.}
At a prime with $\chi_2(p)=-1$, normalized eigenvalues occur in
reciprocal pairs, except possibly $1,-1$. The determinant forces
an odd multiplicity of $-1$, and the even rank then forces an odd
multiplicity of $1$. Remove one of each. The remaining two have
product one. Undoing the normalization gives the asserted quartic
factorization. All roots contributed by $W^-$ and both removed
eigenvalues are divisible by $p$. The last assertions follow from
Lemma~\ref{lem:unitgk} and Theorem~\ref{th:signs}, exactly as in
Proposition~\ref{prop:modtraces}. The precision $p^6$ here concerns
the limiting quotient and is not asserted for the first truncation.
\end{proof}

\subsection{Which summand can carry the unit root?}
For every odd $n\ge3$ at $u=-1$, all eigenvalues of $W^-$
have positive $p$-adic valuation. To see this, take $q=p^r$.
The ordinary and twisted sums for the traces of $W$ and $IW$
are respectively over the groups of orders $q-1$ and $q+1$
with product constraint $-1$. In the second group
$\prod (1-x_i)$ belongs to $\mathbb F_q$, because inversion
preserves this product. In both sums the character reduces to
$\prod(1-x_i)^{(q-1)/2}$. Expanding and eliminating $x_n$
leaves only equal exponents. Indeed each difference from the
last exponent has absolute value less than both group orders.
The resulting common sum is multiplied by $(q-1)^{n-1}$ or
$(q+1)^{n-1}$, both congruent to $1\bmod p$. The trace difference
is therefore divisible by $p$ at every height.

For completeness this trace congruence alone would allow a unit
of multiplicity divisible by $p$. At the ordinary primes
Lemma~\ref{lem:unitgk} excludes that possibility, since the full
representation is actual and has precisely one unit with multiplicity
one. Its presence in $W^-$ would already contradict the trace
at height one. At nonordinary primes there is no unit in the full
representation. Thus in all cases a unit can occur only in $W^+$.

\subsection{The first two coefficients at the negative sign}
\label{sec:negquartic}
We first give an estimate independent of the dimension, then
identify the algebraic group and tensor structure of the quartic
in Proposition~\ref{prop:twseven}. Write $\tau_+$ and $\tau_-$ for
the Frobenius traces on the two eigenspaces in
Lemma~\ref{lem:kummercmp} at $u=-1$. A slope is the valuation of
an eigenvalue, with $v_p(p)=1$.

\begin{proposition}\label{prop:negtwo}
For every odd $n\ge3$ and every odd prime $p$,
\[
                 \tau_+\equiv\mathcal T_p(-1)\pmod{p^2}.
\]
If the right side vanishes modulo $p$, all slopes on $W$ are
at least one. Otherwise $W^+$ contains the unique unit eigenvalue
and every other slope on $W^+$ is at least two. In both cases
the coefficient of $T^2$ on $W^+$ belongs to $p^2\mathbb Z$.
\end{proposition}
\begin{proof}
\emph{Step 1. Two cyclic groups.}
Write $h=(p-1)/2$, $D=ph$. For $L=p-1,p+1$, let
\[
 R_L(a)=\sum_{\substack{0\le j\le D\\ j\equiv a\bmod L}}
                    (-1)^j\binom Dj .
\]
In the unramified quadratic extension lift the two cyclic groups by
roots of unity of orders dividing $L$. On either group the product
$P=\prod_i(1-x_i)$ with $\prod_i x_i=-1$ lies in $\mathbb Z_p$,
since in the second case Frobenius inverts the coordinates and
$(-1)^n/(-1)=1$. Its $D$th power agrees with the quadratic
character modulo $p^2$, by the Teichm\"uller decomposition for units
and by $D\ge3$ for nonunits. Eliminate $x_n=-1/(x_1\cdots x_{n-1})$.
Summation kills every term except those with equal exponents modulo
$L$, and $x_n$ contributes the extra sign $(-1)^a$. Thus the
ordinary and twisted traces used in Proposition~\ref{prop:modpieces}
are respectively congruent to
\[
                   L^{n-1}\sum_{a\bmod L}(-1)^a R_L(a)^n
                   \pmod{p^2}.
\]
Their half-sum gives $\tau_+$. The same formulas over extensions,
before reduction, give rational power traces from the two integer
character sums. Newton's identities and integrality of eigenvalues
on the cohomology of the open cover show that each determinant
polynomial has integer coefficients. For integrality one can use
the smooth proper strata in Step 2 of Lemma~\ref{lem:kummercmp}.

\emph{Step 2. The signed average.}
Put $A_a=(-1)^a\binom ha$ and $c_i=(-1)^i\binom{h-1}i$,
extending the latter by zero. We use the elementary digit calculation
given in Step 4 of Proposition~\ref{prop:possplit} below. That
calculation concerns $R_L$ alone before taking $n$th powers.
For clarity the two surviving lists are
\[
 R_{p-1}(a)\equiv A_a-ph B^-_a,\qquad
 R_{p+1}(-a)\equiv A_a-ph B^+_a\pmod{p^2},
 \qquad 0\le a\le h .
\]
Indeed indices $pi$ give $A_i$ modulo $p^2$, and $pi+d$ with
$1\le d<p$ give $-ph c_i/d$. At the first length $d\equiv a-i$
modulo $p-1$ and at the second $d\equiv i-a$ modulo $p+1$.
For $F(j)=\sum_{0\le i<j}c_i/(j-i)$, reflection of the right tails
gives
\begin{align*}
 B^-_a+B^+_a
 &\equiv F(a)-F(a-1)+(-1)^h(F(h-a)-F(h-a-1))\\
 &\equiv A_a(H_{h-a}+H_a-2H_h)\pmod p ,
 \qquad H_j=\sum_{i=1}^j1/i .
\end{align*}
Here $F(j)-F(j-1)$ is the coefficient of $z^j$ in
$-(1-z)^h\log(1-z)$, as seen by multiplying the two series.
All other residue classes vanish modulo $p$ before taking powers.
Since $n-1$ is even the prefactors have opposite linear terms,
and $(-1)^{-a}=(-1)^a$. Consequently
\[
 \tau_+\equiv\sum_{a=0}^h (-1)^a A_a^n
 \left(1-\frac{nph}2(H_{h-a}+H_a-2H_h)\right)\pmod {p^2}.
\]
Now $(-1)^{h-a}A_{h-a}^n=(-1)^a A_a^n$ since $n$ is odd.
We may therefore replace $H_a$ by $H_{h-a}$ under the sum.
As $h\equiv-1/2\bmod p$, the resulting parenthesis agrees with
the $n$th power of
\[
 \frac{w_a}{A_a}=\prod_{j=0}^{a-1}
       \left(1-\frac{p}{2(h-j)}\right)
 \equiv 1-\frac p2(H_h-H_{h-a})\pmod{p^2}.
\]
The terms $h<a<p$ contribute zero. This proves the congruence.

\emph{Step 3. Slopes and the second coefficient.}
Use the negative-sign remainder matrix $M$ in the centred basis
$1,X,\dots,X^{n-1}$, $X=x+1/4$. Its power traces equal $t_r$.
Indeed the calculation of \eqref{eq:trresidual} below works at
$-1$ with degree cutoff $n$ and no division loss, by
\eqref{eq:telint}. Thus $M$ and $W$ have the same characteristic
polynomial. No identification of the two parity decompositions
is required.

All rows of $M$ of index at least two are divisible by $p^2$,
and row one by $p$, by the affine expansion before
(2)\,\cite{P02}. Reduction by $\Delta_{-1}$ is integral and
does not alter an affine polynomial. The first column is constant
modulo $p^2$ by \eqref{eq:constant}, since the parity factor is
one. Its constant entry reduces to $\mathcal T_p(-1)$ modulo $p$.
If the latter is zero, all diagonal entries are multiples of $p$.
Every principal minor of size $k\ge2$ avoiding row zero is a
multiple of $p^k$. If row zero is used, the term using column
zero in that row gains a factor $p$. Every other term takes an
entry of column zero outside row zero, gaining $p^2$ in that
entry and at least $p$ in each of the $k-2$ remaining positive
rows. Hence the characteristic polynomial after the substitution
$X=pZ$ and division by $p^n$ is monic integral.

In the ordinary case $M$ preserves parity. On the even subspace
every row except the first is divisible by $p^2$, so the coefficient
of degree $k$ in its determinant polynomial costs at least
$2(k-1)$ powers of $p$. Its linear coefficient is a unit. The
Newton polygon therefore gives one unit and other slopes at least
two. On the odd subspace the first row costs one power of $p$ and
the other rows cost at least two. In fact these others cost at
least three for all odd primes, including the case $p=3$
where \eqref{eq:divided} alone would cost only two in degree three.

Indeed for any odd input polynomial $H$ in $X$, the terms with
$d>h$ vanish modulo $p^3$ since $n\ge3$. Factor $L(px)^n$ out
of the others, using the exact shift formula after
Lemma~3.1\,\cite{P02}. The remaining series has its coefficient
of degree $j$ in $p^j\Zp$, by the rational factors and $H(px+d)$.
Its constant term is divisible by $p$, since the whole output
is constant modulo $p$ and its remainder is odd. Every coefficient
of $L(px)^n$ of degree at least two costs at least two powers.
Consequently their product has all coefficients of degree at least
three in $p^3\Zp$, even at $p=3$. Translation and integral
reduction preserve this bound.

The odd block thus has coefficient bounds $3k-2$ for $k\ge1$.
If its trace has valuation one, it has one slope one and all
others at least three. Otherwise all slopes are at least two
since $3k-2\ge2k$ for $k\ge2$. In the first case the single
slope one cannot lie in $W^+$, as $\tau_+-f_p(-1)$ vanishes
modulo $p^2$ by Step 2 and Theorem~\ref{th:signs}. The coefficient
of degree two is a sum of products of two distinct indexed
eigenvalues, each of valuation at least two in total in either
case. This proves the proposition.
\end{proof}

\subsection{A square class and a splitting test for the quartic}
\label{sec:quarticsquare}
Take $n=7$. Set $P=p^6$, $v=pa_p^*$ and write
$\gamma=\gamma_p$ for the trace on $W^+$ at every odd prime.
The first two coefficients can be computed without a twisted sum:
\begin{equation}\label{eq:twoquartic}
 \gamma=t_1-p^3-v,\qquad
 b=\frac{\gamma^2-t_2+v^2-P}{2}.
\end{equation}
Indeed the square trace on $W^-$ is $P+v^2-2P=v^2-P$.
For $p\equiv1,7\bmod8$, reciprocal symmetry with determinant
one after normalization gives
\[
 Q_{4,p}(T)=1-\gamma T+bT^2-P\gamma T^3+P^2T^4.
\]
Put
\[
 D_p=\gamma^2-4(b-2P),\qquad
 E_p=(b+2P)^2-4P\gamma^2 .
\]
These symbols are local to the quartic calculation.

\begin{proposition}\label{prop:quarticsquare}
For every prime $p\equiv1,7\bmod8$ there is an integer $h_p$
such that $E_p=2h_p^2$. Put $r,s=(\gamma\pm\sqrt{D_p})/2$.
Then
\[
 Q_{4,p}(T)=(1-rT+PT^2)(1-sT+PT^2).
\]
When $E_p\ne0$, this polynomial is reducible over $\mathbb Q$
if and only if $D_p$ is a square in $\mathbb Q$. In the irreducible
case its Galois group is cyclic of order four if $D_p$ is twice
a rational square, and dihedral of order eight otherwise.
If $E_p=0$, one factor is $(1\mp p^3T)^2$.
\end{proposition}

\begin{proof}
\emph{Step 1. Field-independent pairing.}
Use the rational Betti realization of the plus part in
Lemma~\ref{lem:kummercmp}, twisted by three, and let $B$ be a
matrix of its symmetric pairing. For every prime $\ell$, comparison
with \'{e}tale cohomology is compatible with this pairing, the deck
projector and inversion. The projectors are taken over $\mathbb Q_\ell$
even when $\ell=2$. Thus the square class of $\det B$ gives the
pairing discriminant over each $\mathbb Q_\ell$. A change of
trivialization of the one-dimensional target would multiply the
determinant by a fourth power. For $p\ne\ell$ the trace formulas
for $W$ and $IW$ give the same power traces of the plus part
at every $\ell$, hence the same characteristic polynomial by
Newton's identities.

For $p$ as in the proposition let $g$ be the normalized Frobenius
on this four-dimensional space, with eigenvalues the original
ones divided by $p^3$. The matrix $B(g-g^{-1})$ is alternating
since $g^tB=Bg^{-1}$. Its determinant is a square by the
Pfaffian identity. Also
\begin{align*}
 \det(g-g^{-1})
 &=\det(1-g)\det(1+g)\\
 &=Q_{4,p}(p^{-3})Q_{4,p}(-p^{-3})=E_p/p^{12}.
\end{align*}
Here $\det g=1$ and the rank is even. If $E_p\ne0$, this puts
$E_p$ in the square class of $\det B$ over every
$\mathbb Q_\ell$ with $\ell\ne p$. A rational number which is
a square in all such fields is a rational square. Indeed its
square class could only be $1,-1,p,-p$ by the valuations. Each
nontrivial class is a nonsquare at infinitely many primes by
quadratic reciprocity and Dirichlet's theorem on progressions.
Hence the same square class holds over $\mathbb Q$.

\emph{Step 2. Determination at one prime.}
We record three computations also needed below.
\[
\begin{array}{r|r|r|r|r|r}
p&v&t_1&t_2&\gamma&b\\\hline
7&-238&169&275703&64&-166306\\
17&-4318&407&65194151&-188&-35325626\\
41&-129806&-178289&11122862807&-117404&7380164902
\end{array}
\]
To reproduce the table for $q=p,p^2$ choose a generator $a$ of
$\mathbb F_q^\times$ and extract the coefficient at residue
$(q-1)/2$ in
\[
 \left(\sum_{j=0}^{q-2}\phi_q(1-a^j)X^j\right)^7
          \pmod{X^{q-1}-1}.
\]
At degree two use $\mathbb F_p[u]/(u^2-z)$ with $z$ the least
positive nonsquare. Then $\phi_{p^2}(x+uy)=\phi_p(x^2-zy^2)$
by the norm formula. Multiplying the eta products defining $H$
through degree $p$ gives $\varphi_7=-8i,\varphi_{17}=18$,
$\varphi_{41}=-14$. Use \eqref{eq:twoquartic} in the last two
columns. The integer program \texttt{quartic.py} checks all
these entries. Substitution gives
\[
\begin{array}{r|r|r}
 p&D_p&E_p\\\hline
 7&4^2\cdot100657&2\cdot37632^2\\
 17&320^2\cdot3266&2\cdot9063040^2\\
 41&128^2\cdot1358879&2\cdot3394920704^2
\end{array}
\]
The first row fixes the class as $2$. Since $E_p$ is integral
and $2$ is squarefree, $E_p/2$ is an integer square whenever
$E_p\ne0$. The zero case is immediate.

\emph{Step 3. Splitting fields.}
The identities $r+s=\gamma$ and $rs=b-2P$ give the factorization.
Moreover $(r^2-4P)(s^2-4P)=E_p$, so the zero case is as stated.
If $E_p\ne0$ then $r\ne s$ since otherwise $E_p$ is a rational
square, contradicting its square class. If $D_p$ is a rational square, both factors are rational.
Otherwise $K=\mathbb Q(\sqrt{D_p})$ is quadratic and the norm
of $r^2-4P$ is $E_p$, a nonsquare. Thus $r^2-4P$ is a nonsquare
in $K$. A root $\alpha$ of $X^2-rX+P$ generates $K$ inside
$\mathbb Q(\alpha)$ since $r=\alpha+P/\alpha$, and has degree
two over $K$. This proves irreducibility.

The splitting field is obtained over $K$ by adjoining square roots
of $r^2-4P$ and $s^2-4P$. Both radicands are nonsquares and their
product is a square in $K$ exactly when $K=\mathbb Q(\sqrt2)$.
In the independent case the group has order eight and acts on
two pairs by internal swaps and exchange of pairs. This is the
full dihedral group of order eight. In the dependent case the
group is transitive of order four. The discriminant of the monic
reciprocal polynomial is $E_p P^2D_p^2$, since the resultant of
the two quadratic factors is $P(r-s)^2$. It is a nonsquare, so
the group cannot be the transitive Klein four group, whose
permutations are even. This gives the cyclic case.
\end{proof}

\begin{corollary}\label{cor:qsplitunit}
For all odd primes $\mathcal T_p(-1)$ is a unit precisely when
$p\nmid\gamma$. At such a split prime $p\equiv1,7\bmod8$ the
quadratic $X^2-\gamma X+b-2P$ has a unique unit root $r_p$
in $\Zp$. Then $f=f_p(-1)$ is the unit root of
$X^2-r_p X+P$, and
\[
 f\equiv r_p\pmod{p^6},\qquad
 f\equiv\gamma-\frac b\gamma-\frac{b^2}{\gamma^3}\pmod{p^6}.
\]
In particular $v_p(f-\gamma)=v_p(b)$ when $v_p(b)<6$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:negtwo} gives the unit criterion and
$p^2\mid b$. For split $p$ the quadratic for $r_p$ reduces to
$X(X-\gamma)$ with distinct roots. Hensel's lemma gives both
lifts. Only the unit lift yields a quadratic with a unit root,
and Lemma~\ref{lem:unitgk} identifies it. Now $f-r_p=-P/f$.
Writing $z=(b-2P)/\gamma^2$, the number $1-z-z^2$ satisfies
$Y^2-Y+z\equiv0\bmod z^3$ by expansion. Since $p^2\mid z$
and the derivative at one is a unit, $r_p/\gamma$ agrees with
this value modulo $p^6$. Replacing $b-2P$ by $b$ gives the claim.
As in Proposition~\ref{prop:twseven}, the higher precision
concerns the limiting quotient.
\end{proof}

\section{Algebraic monodromy and tensor induction}
\label{sec:quarticgroup}

We now determine the algebraic group of the Galois action
on the quartic summand. Denote by $G_F$ the absolute
Galois group of a number field $F$, viewed in $G_{\mathbb Q}$
after fixing an embedding. Let $V=W^+(3)$, let $\rho$ be its
$2$-adic action and set $E=\mathbb Q(\sqrt2)$. The determinant
calculation in Proposition~\ref{prop:twseven} identifies $G_E$
with the inverse image of the special orthogonal group. Algebraic
monodromy means the Zariski closure of the Galois image. In the
proof of the next proposition the ground field for algebraic
groups is $k=\overline{\mathbb Q}_2$, unless specified otherwise.

\begin{proposition}\label{prop:qgroup}
The algebraic monodromy group of $V$ is the full orthogonal
group. Its restriction to $G_E$ has algebraic monodromy
$\mathrm{SO}(V)$. The representation remains absolutely
irreducible over every finite extension of the ground number field.
\end{proposition}

\begin{proof}
\emph{Step 1. Two maximal tori.}
Let $\mathcal G$ be the algebraic monodromy group and $\mathcal H$
its identity component. For $p=7,17$ take a Frobenius matrix
$g_p$ on $V$. Write its eigenvalues as $x,x^{-1},y,y^{-1}$
using reciprocal pairs. The rows in Proposition~\ref{prop:quarticsquare}
give $v_p(\gamma)=0$ and $v_p(b)=2$ in both cases. The monic
polynomial before normalization has coefficient valuations
$12,6,2,0,0$ in ascending order. The consecutive slopes of its
lower polygon are $-6,-4,-2,0$. The normalized valuations thus
form the set $\{-3,-1,1,3\}$. Here the valuations refer to an
embedding of the algebraic eigenvalues into
$\overline{\mathbb Q}_p$, independently of the realization in $k$.
Label $x,y$ with valuations $-3,-1$.

For each of the two primes, $D_p$ is a nonsquare in $\mathbb Q$:
$317^2<100657<318^2$ and $57^2<3266<58^2$.
An automorphism of the splitting field exchanges the two
reciprocal pairs since it interchanges the roots of
$X^2-\gamma X+b-2P$. If $x^i y^j$ is a root of unity, valuations
give $3i+j=0$. Applying that automorphism first gives
$\pm i\pm3j=0$, which forces $i=j=0$.
Consequently the powers of $g_p$ are Zariski dense in an entire
two-dimensional torus. In detail, the four distinct eigenlines
pair nontrivially exactly with their inverse partners, so the
diagonals $(a,a^{-1},b',b'^{-1})$ form a torus in $\mathrm{SO}(V)$.
A Laurent polynomial vanishing on all powers would give a linear
relation among the powers of the distinct numbers $x^i y^j$.
The Vandermonde determinant makes every coefficient zero.
This torus is connected, contains $g_p$ and lies in $\mathcal H$.
In particular both $g_7$ and $g_{17}$ belong to $\mathcal H$.

\emph{Step 2. The possible Lie algebras.}
Identify $V_k$ with $k^2\otimes k^2$ equipped with the product
of two standard alternating forms. Such an identification exists
since the product form is nondegenerate symmetric and $k$ is
algebraically closed. The map
\[
 \mathrm{SL}_2(k)\times\mathrm{SL}_2(k)
 \longrightarrow \mathrm{SO}(V_k),\qquad
 (A,B')\longmapsto A\otimes B'
\]
has kernel $\{(1,1),(-1,-1)\}$, so its image has dimension six.
It is onto since the special orthogonal group in dimension four
is connected of dimension six. Equivalently the differential
identifies the Lie algebra with
$\mathfrak{sl}_2\oplus\mathfrak{sl}_2$. Swapping the tensor
factors has determinant $-1$, as the alternating line has
dimension one. Thus every orthogonal element of determinant
$-1$ interchanges the two simple ideals by conjugation.

The two-dimensional torus at $7$ is maximal. A torus acting
faithfully on a nondegenerate orthogonal four-space has at most
two independent weights since nonzero weights come in opposite
pairs. We can arrange that this torus is the image of the two
diagonal tori. Indeed use the four mutually paired eigenlines
above as a tensor basis, scaling the vectors to make the two
nonzero pairings agree with the product form. Hence
$\operatorname{Lie}\mathcal H$ contains both standard diagonal
directions. As it is stable under conjugation by this torus, the
only other possible directions are sums of the four one-dimensional
root spaces, two in each copy of $\mathfrak{sl}_2$. These are
distinct weight spaces, so each is either present or absent. In
each simple ideal there are only three possibilities: the diagonal
line, a triangular algebra, or the full three-dimensional algebra.
Some element of $\mathcal G$ has determinant $-1$, and
$\mathcal H$ is normal in $\mathcal G$. Therefore the two dimensions
are equal. If they are both three, $\mathcal H=\mathrm{SO}(V_k)$.
Otherwise $\mathcal H$ is triangularizable over $k$.
Indeed one can choose an upper triangular basis separately in each
factor so that its Lie algebra is contained in the resulting
triangular Lie algebra on the tensor product. Intersecting with
the upper triangular subgroup then preserves the dimension of
$\mathcal H$ in characteristic zero, and connectedness gives
the inclusion of groups.

\emph{Step 3. Incompatible local splitting.}
Suppose the latter alternative holds. In a common triangular basis
the diagonal entries on $\mathcal H$ are four characters. They
are distinct since their values on $g_7$ are distinct. Restriction
to the torus at $7$ and invariance of the pairing show that they
come in two inverse pairs. More explicitly, the character multiset
of the dual representation consists of their inverses and agrees
with the original multiset since the representation is self-dual.
No character equals its own inverse on the torus.

The group $\mathcal H$ is stable under
$\operatorname{Gal}(k/\mathbb Q_2)$ because it is the identity
component of the closure of matrices over $\mathbb Q_2$.
Coefficient conjugation thus permutes the four characters, by
uniqueness of the composition factors of a triangular representation.
In particular it induces a fixed permutation action on their two
inverse pairs. At any rational matrix in $\mathcal H$ with distinct
pair sums, this permutation action on the two sums has the same
kernel: evaluation commutes with coefficient conjugation and the
two values are distinct. The pair sums at $g_p$ are $r/p^3,s/p^3$.
Their splitting field over $\mathbb Q_2$ is
$\mathbb Q_2(\sqrt{D_p})$. At $7$ this is the base field since
$100657\equiv1\bmod8$, whereas at $17$ it is quadratic since
$v_2(3266)=1$. The contradiction excludes triangularization.

We have proved $\mathcal H=\mathrm{SO}(V_k)$. Both determinant
components occur, so $\mathcal G=\mathrm O(V_k)$ and the image
of $G_E$ is dense in the identity component. Every subgroup of
finite index has closure containing $\mathcal H$: finitely many
translates of a closed subgroup of smaller dimension cannot cover
$\mathcal G$. The natural representation of $\mathrm{SO}(V_k)$
is irreducible, as seen from the tensor model. Its diagonal torus
has four distinct weights and the two factors separately exchange
the two basis lines in their own space. A nonzero invariant subspace
must therefore contain all four weight lines. This proves the last
assertion.
\end{proof}

The preceding proof also gives a useful dimension-four test. In
an orthogonal representation with both determinant components,
it suffices to exhibit two rational matrices in the determinant-one
component whose powers each generate a two-dimensional torus
and whose inverse-pair sums have different quadratic splitting
fields over the coefficient field. The proof does not require
semisimplicity as a hypothesis.

\begin{proposition}\label{prop:qasai}
Over $k$ there is a continuous irreducible representation
$R:G_E\longrightarrow\mathrm{GL}_2(k)$ with finite determinant
and a finite-order character $\nu$ of $G_{\mathbb Q}$ such that
\[
              V_k\simeq \nu\otimes\operatorname{As}_{E/\mathbb Q}(R).
\]
Here $\operatorname{As}$ denotes tensor induction, defined explicitly
below. The projective representation of $G_E$ is unramified above
odd primes. For a split odd prime $p$ the two traces of
$\operatorname{Ad}^0R$ at the primes of $E$ over $p$, as an
unordered pair, are
\[
               \frac{b\pm\sqrt{E_p}}{2P}.
\]
For an inert odd prime the trace at the prime over $p$ is
$\gamma^2/P-1$.
\end{proposition}
\begin{proof}
Modulo scalars the tensor model identifies the projective special
orthogonal group with $\mathrm{PGL}_2\times\mathrm{PGL}_2$.
On $G_E$ let $a,b'$ be the two projective maps. Fix
$\sigma\in G_{\mathbb Q}\setminus G_E$. Its action in the
projective model is $(U\otimes V')$ followed on the right by
the swap, so on vectors it sends $x\otimes y$ to
$Uy\otimes V'x$ projectively. Conjugating by $1\otimes U$
makes this $y\otimes UV'x$. Squaring and conjugating the action
of $h\in G_E$ show in the new coordinates that
\[
 UV'=a(\sigma^2),\qquad b'(h)=a(\sigma h\sigma^{-1}).
\]
The first map $a$ has Zariski dense image by
Proposition~\ref{prop:qgroup}. Since it is obtained from the
original unramified projective action, its inertia action at each
odd prime is trivial.

We spell out the lifting input. Local continuous sections of
$\mathrm{SL}_2(k)\to\mathrm{PGL}_2(k)$ exist by extracting a
square root of a determinant in a small neighbourhood of a fixed
unit. One can work in a finite extension of $\mathbb Q_2$ for
the tensor model and enlarge it for finitely many such square
roots. A finite disjoint clopen refinement on the compact
profinite group $G_E$ gives a continuous choice $A(h)$ lifting
$a(h)$ to determinant one. Its multiplicative error is a continuous
two-cocycle in $\{\pm1\}$. Include this group in the discrete
group of all roots of unity in $k$, with trivial action, identified
with $\mathbb Q/\mathbb Z$. Tate's vanishing theorem
\cite[Theorem~2.1.1]{QPatrikis} gives
$H^2(G_E,\mathbb Q/\mathbb Z)=0$. The inverse cocycle is therefore
the coboundary of a continuous scalar cochain, with finite image
by compactness. Multiplying $A$ by this cochain gives $R$ with
finite determinant. Projective density implies irreducibility.

Define its tensor induction on $h\in G_E$ by
$R(h)\otimes R(\sigma h\sigma^{-1})$ and on $\sigma$ by
$x\otimes y\mapsto y\otimes R(\sigma^2)x$. Squaring this map
gives the prescribed value at $\sigma^2$, and conjugation sends
the map at $h$ to the one at $\sigma h\sigma^{-1}$. These identities
give a representation on the index-two extension. Its projectivization
agrees with that of $V_k$ by construction. The scalar discrepancy
is a continuous character $\nu$. Taking determinants shows that
$\nu^4$ has finite order, hence so does $\nu$.

For a matrix $A$ in dimension two, its conjugation on trace-zero
endomorphisms has trace $(\operatorname{Tr}A)^2/\det A-1$.
Indeed the trace on all endomorphisms is
$\operatorname{Tr}A\operatorname{Tr}(A^{-1})$ and the scalar
line contributes one. For split $p$ take a lift of $g_p$ in the
two special linear factors, with traces $a_1,a_2$. The projective
classes give the two Frobenius actions in question. Their adjoint
traces $u_i=a_i^2-1$ satisfy
\[
 u_1+u_2=b/P,\qquad (u_1+1)(u_2+1)=\gamma^2/P .
\]
The first equality follows by taking the exterior square of the
tensor product: its summands are the symmetric square of either
space tensored with the exterior square of the other. Each exterior
square is trivial and each symmetric-square trace is $a_i^2-1$.
The second equality follows from $a_1a_2=\gamma/p^3$.
Their quadratic discriminant is $(b/P+2)^2-4\gamma^2/P=E_p/P^2$,
giving the formula. For inert $p$ write $g_p$ as
$x\otimes y\mapsto Ay\otimes B'x$ with both determinants one.
Its trace is $\operatorname{Tr}(AB')$ by direct summation of the
diagonal entries. Its square gives the two factors $AB',B'A$,
and the Frobenius over $E$ is that square. This proves the inert
formula.
\end{proof}

This is a Galois-theoretic tensor induction. The construction
alone does not address the Hodge conditions. We prove the de Rham
property in Proposition~\ref{prop:qgeometric}. For the related automorphic recognition
problem for other special hypergeometric motives see
\cite{QAsai}. The two adjoint traces here are independent of
the scalar choices in the lift.

\begin{corollary}\label{cor:qdensity}
A positive lower proportion of all primes give irreducible quartics
over $\mathbb Q$ with dihedral Galois group of order eight. Among
split primes the case $E_p=0$ has density zero.
\end{corollary}
\begin{proof}
Let $\Gamma$ be the compact image of the $2$-adic representation
on $V$. It preserves a $\mathbb Z_2$-lattice, obtained by
taking the span of the orbit of a lattice, which is bounded by
compactness. For $g\in\Gamma$ of determinant one put
\[
  d(g)=(\operatorname{Tr}g)^2-4(\operatorname{Tr}(\wedge^2g)-2),
  \qquad e(g)=\det(1-g)\det(1+g).
\]
Their values at $g_p$ are $D_p/P$ and $E_p/P^2$.
At $p=41$ the first is in the $2$-adic square class of
$1358879\equiv7\bmod8$, and the second is nonzero. The conditions
$\det g=1$, $e(g)\ne0$ and $d(g)$ in this square class define a
conjugation-invariant open set containing $g_{41}$. For an explicit
finite condition take matrices congruent to $g_{41}$ modulo
$2^{18}$ and all their conjugates. Indeed $v_2(d(g_{41}))=14$,
so the unit part is fixed modulo eight. Also $v_2(e(g_{41}))=17$, as the last row in the table shows,
so the second condition is preserved as well. The finite Chebotarev theorem applied to this
conjugacy class gives positive density. At every unramified prime
in it neither $D_p$ nor $D_p/2$ is a rational square. Apply
Proposition~\ref{prop:quarticsquare}.

For the second assertion put $\Gamma^+=\Gamma\cap\mathrm{SO}(V)$.
Its Zariski closure is the connected special orthogonal group,
and $e$ is nonzero on that group by the same example.
We give the measure argument. If a proper closed algebraic subset
of the group met $\Gamma^+$ in positive Haar measure, choose an
irreducible one of smallest dimension with that property. Distinct
translates by $\Gamma^+$ meet in smaller dimension, hence in
measure zero. Since all translates have the same positive
measure, there are finitely many of them. The stabilizer in
$\Gamma^+$ has finite index and is therefore Zariski dense in
the connected group by the dimension argument above. For each
point of the chosen closed subset, its entire left orbit would
then lie in that subset by continuity in the Zariski topology.
This is impossible. Hence $\{g\in\Gamma^+:e(g)=0\}$ has Haar
measure zero. Its conjugation-invariant congruence neighbourhoods
$e(g)\equiv0\bmod 2^j$ shrink to it. Finite Chebotarev bounds
the upper density by the measure of each such neighbourhood.
These measures tend to zero, finishing the proof.
\end{proof}

\subsection{Generic dihedral splitting of the residual quartic}
\label{sec:qgeneric}

We strengthen the positive lower bound to an exact density.
The key finite input is that the two projective factors have
different splitting types at Frobenius $7$ for infinitely many
auxiliary coefficient primes. We use only the orthogonal action
here. In particular no compatibility among the lifts $R$ is needed.

\begin{proposition}\label{prop:qgeneric}
Outside a set of rational primes of natural density zero, every
prime $p\equiv1,7\bmod8$ has $Q_{4,p}$ irreducible over
$\mathbb Q$ with dihedral Galois group of order eight. Consequently
the set of all odd primes with this property has natural density
$1/2$.
\end{proposition}
\begin{proof}
\emph{Step 1. Reduction at split coefficient primes.}
Let $\ell>7$ satisfy
\begin{equation}\label{eq:qaux}
  \left(\frac{2}{\ell}\right)=1,\qquad
  \left(\frac{D_7}{\ell}\right)=-1.
\end{equation}
There are infinitely many such primes by finite Chebotarev:
$D_7=4^2\cdot100657$ has square class different from both $1$
and $2$, by its odd valuation parity at some odd prime.
We may discard any fixed finite set of coefficient primes.

There is a common integral lattice for the Betti comparison away
from finitely many primes. Indeed use compactly supported integral
cohomology of the open double cover modulo torsion, project to
the deck and inversion eigenspaces by the two half-sum or
half-difference projectors, and take the Tate twist. Integral
comparison with finite coefficients followed by inverse limit
gives a Galois-stable lattice over $\mathbb Z_\ell$. Torsion is
finite by finite triangulation, and only finitely many primes
divide the denominators or determinant of the rational pairing.
It follows that the reduction has a nondegenerate symmetric form
of square discriminant over $\mathbb F_\ell$ by
Proposition~\ref{prop:quarticsquare}. In dimension four this form
is split. For example, a diagonal ternary form over the finite
field has a nonzero zero by intersecting a set of squares times
one coefficient with a translate of a set of squares times a
second coefficient, each of size $(\ell+1)/2$. Split off a
hyperbolic plane. The remaining binary form has negative square
discriminant, hence also splits.

In a tensor basis as in Proposition~\ref{prop:qgroup}, each
determinant-one element $g$ now has two projective factors
$A,B'\in\mathrm{PGL}_2(\mathbb F_\ell)$. Indeed over the
algebraic closure the ordered projective factors are unique by
the tensor description. Frobenius preserves each, and normalizing
a nonzero matrix entry to one gives representatives over the
ground field. For these representatives
$g=c(A\otimes B')$ with $c\in\mathbb F_\ell^\times$ and
$c^2\det A\det B'=1$ by the form. An element of determinant
minus one exchanges the factors up to projective conjugation.
Write
\[
             m(A)=(\operatorname{Tr}A)^2/\det A.
\]
Taking the exterior square as in Proposition~\ref{prop:qasai}
gives
\begin{align*}
 (\operatorname{Tr}g)^2&=m(A)m(B'),\\
 \operatorname{Tr}(\wedge^2g)&=m(A)+m(B')-2,\\
 d(g)&=(m(A)-4)(m(B')-4).
\end{align*}
Since the product of the two determinants is a square, the last
line has the square class of the product of the two ordinary
quadratic discriminants whenever these are nonzero.

\emph{Step 2. Large projective images from one rational prime.}
At $g_7$, the value $d(g_7)=D_7/7^6$ is a nonsquare by
\eqref{eq:qaux}. Exactly one projective factor has its eigenlines
over $\mathbb F_\ell$ and the other has conjugate eigenlines over
$\mathbb F_{\ell^2}$. Both have order greater than five for all
the chosen $\ell$ outside another finite set. To see this, the
two numbers $m(A),m(B')$ are reductions of the roots of the
fixed rational polynomial
\[
       Z^2-(b/7^6+2)Z+\gamma^2/7^6,
\]
where $b,\gamma$ are taken at seven. In characteristic zero the
projective eigenvalue ratios are, up to inversion and exchange,
$xy$ and $x/y$ in the notation of Step 1 of
Proposition~\ref{prop:qgroup}. Indeed the tensor eigenvalues are
$a b',a/b',b'/a,(a b')^{-1}$ for eigenvalues $a,b'$ of the two
special linear factors. Hence neither projective ratio is a root
of unity. If $u$ is either ratio then $m=2+u+u^{-1}$. Each of
$u^j-1$ for $1\le j\le5$ is nonzero and reduces to zero at
only finitely many primes of a common number field, after removing
denominators. The two reduced quadratic equations for the ratios
therefore exclude orders through five.

Let $J$ be either projective image of $G_E$ at $\ell$. The
image of an element outside $G_E$ interchanges the two factors.
Thus $J$ contains both a split and a nonsplit element of order
greater than five, by using $g_7$ and its conjugate. We show that
$J$ contains $\mathrm{PSL}_2(\mathbb F_\ell)$.

First suppose $\ell\nmid |J|$. Each nonidentity element fixes
two points on the geometric projective line. Each nontrivial
point stabilizer is cyclic since, with that point at infinity,
the multiplier map on affine transformations has translation
kernel of $\ell$-power order. If $e_i$ are stabilizer orders,
one for each orbit with nontrivial stabilizer, counting pairs
of a point and a nonidentity element fixing it gives
\[
                 \sum_i(1-1/e_i)=2-2/|J|.
\]
There are two or three terms since $|J|>5$. With two terms both
orders equal $|J|$, so the whole group fixes the same pair of
points. With three terms order them increasingly. The sum of the
reciprocals is greater than one, and the largest order is greater
than five. Therefore the first two orders are $2,2$ and the third
is $|J|/2$. The orbit with that last stabilizer has two points,
and every element of order greater than five must have both of
its fixed points in this orbit. Either possibility contradicts
the presence of two different splitting types.

Thus $\ell\mid |J|$. An element of order $\ell$ is projectively
unipotent with a unique rational fixed point. Its powers form
the full group of translations after that point is moved to
infinity, because $\ell$ is prime. A nonsplit element moves the
point. Conjugating gives a second such subgroup with a different
fixed point. Sending these two points to infinity and zero gives
the upper and lower elementary unipotents, which generate
$\mathrm{PSL}_2(\mathbb F_\ell)$ by row elimination.

\emph{Step 3. Independence in the derived group.}
Take any finite set of the retained primes and let $J_*$ be the
joint image of $G_E$ in the product of the pairs of projective
groups. Its commutator subgroup projects onto every
$S_\ell=\mathrm{PSL}_2(\mathbb F_\ell)$: the projective quotient
by $S_\ell$ is abelian and $S_\ell$ is nonabelian simple for
$\ell\ge5$. For completeness, take $u\in\mathbb F_\ell^\times$ with
$u^2\ne1$. Commuting $\operatorname{diag}(u,u^{-1})$ with the
upper unipotent of parameter $x$ gives the upper unipotent of
parameter $(u^2-1)x$, and similarly for the lower group.
Hence $S_\ell$ is perfect. Its faithful action on the projective
line is doubly transitive since the stabilizer of infinity
contains the translations. The orbits of a normal subgroup
form an invariant partition, so any nontrivial normal subgroup
is transitive. The quotient is then an image of the solvable
point stabilizer and also perfect, forcing it to be trivial.

A subdirect subgroup of a product of nonabelian simple
groups is the entire product unless its projection onto some
pair is the graph of an isomorphism. Indeed, add the factors
one at a time. If the previous product is full, the kernel of
projection to it maps to a normal subgroup of the last factor.
A full kernel gives the product. A trivial kernel gives a
surjection from the previous product to the last factor. The
images of the separate factors are normal and commute, so exactly
one is nontrivial and maps isomorphically onto the last factor.

The orders $\ell(\ell^2-1)/2$ distinguish different primes. At
one prime a graph in the two copies would be normalized by the
image of $g_7$, by normality of the commutator subgroup. Its two
conjugation actions on $S_\ell$ would then be intertwined by the
graph isomorphism and have equal order. The centralizer of
$S_\ell$ in the projective group is trivial: commuting with all
translations forces a translation, and commuting also with the
opposite unipotents forces the identity. Hence the projective
orders themselves would be equal. They divide $\ell-1$ and
$\ell+1$ respectively, since in the nonsplit case the eigenvalue
ratio goes to its inverse under Frobenius. Both are greater than
five, a contradiction. Thus $J_*$ contains the full product of
the $S_\ell$'s, with two copies at each prime.

\emph{Step 4. A uniform finite-field bound.}
Condition on a coset of that full product in $J_*$. Within this
coset all projective factors are independently uniform in their
specified determinant classes. To count one such class fix a
representative determinant $e\in\mathbb F_\ell^\times$.
Each projective matrix of that class has exactly two representatives
of determinant $e$. For a fixed trace $t$ the matrix with rows
$(a,b')$ and $(c',t-a)$ has determinant $e$ when
$b'c'=a(t-a)-e$. There are $\ell-1$ solutions for a nonzero
right side and $2\ell-1$ for zero. Thus the count is
\[
 \ell(\ell-1)+\ell\big(1+\chi(t^2-4e)\big)
                 =\ell\big(\ell+\chi(t^2-4e)\big)
\]
with $\chi$ the quadratic character extended by zero. The sum
of $\chi(t^2-4e)$ over $t$ is $-1$, since the equation
$(t-y)(t+y)=4e$ has $\ell-1$ solutions. Each nonzero sign
therefore occurs for at least $(\ell-3)/2$ traces. Out of
$\ell(\ell^2-1)$ matrices of determinant $e$, either splitting
type has probability at least
$(\ell-3)/(2(\ell+1))\ge1/4$.

Consequently $d(g)$ is a nonsquare with conditional probability
at least $2(1/4)^2=1/8$ for each auxiliary prime. The bound is
independent of the coset. For $k$ auxiliary primes the proportion
where none detects a nonsquare is at most $(7/8)^k$.

\emph{Step 5. Density.}
A rational square or twice a rational square cannot give a
nonsquare after reduction at any of the selected primes, since
$2$ is a square there. Outside the finitely many ramified or
selected primes, $d(g_p)=D_p/p^6$ on the determinant kernel.
The joint projective kernel in $G_E$ is normal in $G_{\mathbb Q}$
because the two coordinates are exchanged up to conjugation.
The simultaneous test on the kernel of the determinant is invariant
under this exchange. Finite Chebotarev over $\mathbb Q$ therefore
bounds the upper density of split primes with $D_p$ a square or
twice a square by $\tfrac12(7/8)^k$ for every $k$. Letting $k$
grow gives zero. The set with $E_p=0$ already has density zero
by Corollary~\ref{cor:qdensity}. Proposition~\ref{prop:quarticsquare}
now gives the result, since the split primes have density $1/2$
and the inert quartics always factor.
\end{proof}

\subsection{The quartic at all coefficient primes}\label{sec:qallell}

The preceding argument at two used the two different local splitting
behaviours of $D_7$ and $D_{17}$. These classes can coincide at
another coefficient prime. We now remove that restriction using
the common Frobenius traces and the arithmetic of the determinant
field.

\begin{corollary}\label{cor:quarticcompatible}
Let $\ell$ be any prime and $V_\ell$ the plus part of the
seven-parameter realization with $\mathbb Q_\ell$ coefficients
and Tate twist three. Then the conclusions of
Propositions~\ref{prop:qgroup} and \ref{prop:qasai} hold over
$\overline{\mathbb Q}_\ell$, with the unramified and Frobenius
statements restricted to odd $p\ne\ell$. The construction of
the lifts is made separately at each coefficient prime.
\end{corollary}

\begin{proof}
The normalized characteristic polynomials at $p\nmid 2\ell$
are independent of $\ell$ by Step 1 of
Proposition~\ref{prop:quarticsquare}. The common determinant
character is $\chi_2$, by finite Chebotarev applied to the two
quadratic characters. We need one further consequence at the
coefficient prime two. The rational primes splitting in
$E=\mathbb Q(\sqrt2)$ and having $\gamma_p=0$ form a set of
density zero: apply the last paragraph of Corollary~\ref{cor:qdensity}
to the regular function $\operatorname{Tr}$ on $\mathrm{SO}(V)$.
It is nonzero at the identity.

\emph{Step 1. A character over the real quadratic field.}
For any continuous character $\xi:G_E\to L^\times$, $L$ a finite
extension of $\mathbb Q_\ell$, we claim that $\xi^\sigma/\xi$ has
finite image, where $\sigma$ is a lift of the nonidentity automorphism
of $E$. The image of $\xi$ is compact, hence in the unit group.
Taking a fixed positive power places it inside a sufficiently deep
principal unit group on which the logarithm is injective. Write
$\lambda$ for the resulting continuous additive character after
taking the logarithm. By global reciprocity
\cite[Chapter~V, \S\S3--5]{QMilneCFT} it is enough to examine
the local components on the ideles. All local unit groups away
from $\ell$ map to zero: a pro-group of residue characteristic
different from $\ell$ maps trivially to the additive group of $L$,
as does a finite group. The archimedean groups map to zero by
connectedness on their identity components and finiteness of the
component groups.

On sufficiently deep principal units at the places above $\ell$,
the local logarithms identify the product with a lattice in
$E\otimes_{\mathbb Q}\mathbb Q_\ell$. A continuous additive map
on the lattice is $\mathbb Z_\ell$-linear by density of $\mathbb Z$,
so extends to a $\mathbb Q_\ell$-linear map. Let $\epsilon=1+\sqrt2$
and choose an even positive $N$ such that $\epsilon^N$ is in
these principal unit groups. Reciprocity for the principal idele
$\epsilon^N$ shows that the linear map kills its logarithm. This
vector is nonzero by injectivity, and its conjugate is its negative
because the norm is one. It spans the anti-invariant line of the
two-dimensional vector space. Consequently $\lambda^\sigma-\lambda$
vanishes on all the deep principal units, hence on all the local
units above $\ell$ by finite index. It factors through the finite
ideal class group and is zero. Exponentiating gives the claim
for the original character, as its ratio has a fixed positive power
equal to one.

\emph{Step 2. Triangularity on the whole determinant kernel.}
Write $\mathcal G_\ell,\mathcal H_\ell$ for the closure and its
identity component. At least one of $7,17$ differs from $\ell$.
Using that prime in Step 1 of Proposition~\ref{prop:qgroup} puts
a maximal torus inside $\mathcal H_\ell$. Step 2 there applies
unchanged. If $\mathcal H_\ell$ is proper in the special orthogonal
group, its Lie algebra is either the sum of two triangular algebras
or the sum of two diagonal algebras.

In the first case the image of $G_E$ preserves the resulting
triangular flags in both two-dimensional factors projectively.
Indeed it normalizes the Lie algebra of $\mathcal H_\ell$ and
acts by inner conjugations in each simple ideal. The upper
triangular trace-zero algebra has a unique common invariant line,
which its normalizer must preserve. The tensor action of $G_E$
is thus triangular in a common basis. In the second case
$\mathcal H_\ell$ is the torus. Its four weight lines are
permuted by the whole Galois image. An element of determinant
one acts on the labels of a tensor basis by independently swapping
or fixing the two lines in each factor, because the two diagonal
Lie algebras must be preserved. Any nonidentity such permutation
has no fixed weight line, so the corresponding matrix has trace
zero. The permutation action of the whole group is continuous
with finite image. If a nontrivial permutation occurred on $G_E$,
finite Chebotarev applied to the permutation action together with
$\chi_2$ would give positive density of split primes of trace zero.
The common trace calculation at two excludes this. Thus in the
torus case the determinant kernel is diagonal in a common basis.

\emph{Step 3. Excluding both cases.}
Let $\xi_1,\ldots,\xi_4$ be the diagonal characters on $G_E$
in the triangular basis. A finite extension of $\mathbb Q_\ell$
suffices for the basis. These characters are pairwise distinct
even after restriction to any finite-index subgroup, since the
closure of that subgroup contains $\mathcal H_\ell$ and the
four torus weights are distinct. Conjugation by $\sigma$ permutes
the characters by uniqueness of composition factors. By Step 1,
each conjugate agrees with the original on a finite-index subgroup.
Thus the permutation fixes each character. When restricted to
$\mathcal H_\ell$, they define four algebraic characters, all
fixed by conjugation by the image of $\sigma$. Indeed diagonal
entries are regular on the triangular group and $G_E$ has dense
image in its closure.

This is impossible. In the diagonal case a determinant-minus-one
element normalizing the torus exchanges the two tensor factors
up to independent permutations of their weight lines. The induced
permutation $(i,j)\mapsto(\pi(j),\pi'(i))$ of the four labels
cannot be the identity. In the triangular case the same assertion
holds on diagonal characters: each of the two maps accompanying
the swap must carry the unique invariant line of one triangular
algebra to that of the other. Relative to the adapted bases these
maps are upper triangular, so the swap interchanges the middle two
diagonal characters. This excludes the proper connected group.
The last paragraph of Proposition~\ref{prop:qgroup} now proves
absolute irreducibility after every finite restriction. The lifting
argument of Proposition~\ref{prop:qasai} uses Tate's vanishing
with the same trivial coefficient group of roots of unity at
every $\ell$ and gives the remaining assertions.
\end{proof}

\subsection{Splitting over moving number fields}
\label{sec:qbasechange}

The same finite quotients control an arbitrary square class,
including one that changes with the prime cutoff. This also
determines what happens to the remaining quadratic factor at
inert primes. Throughout this subsection, split and inert refer
to $E=\mathbb Q(\sqrt2)$. Write $\pi(X)$ for the number of
rational primes up to $X$ and put
\[
 \Delta_p=
 \begin{cases}
 D_p,&p\text{ split},\\
 \gamma_p^2-4p^6,&p\text{ inert}.
 \end{cases}
\]
Write $L_p$ for the splitting field of $Q_{4,p}$ over $\mathbb Q$.
Let $D_4$ denote the dihedral group of order eight and $V_4$ the
Klein four group.

\begin{proposition}\label{prop:qescapes}
Uniformly in a rational square class, one has
\[
 \max_{\delta\in\mathbb Q^\times/\mathbb Q^{\times2}}
 \#\{2<p\le X:p\text{ prime},\
       \Delta_p=0\text{ or }[\Delta_p]=\delta\}
                   =o(\pi(X)).
\]
Fix an integer $d\ge1$. For each $X$ choose a number field $K$
of degree at most $d$, common to all primes up to $X$, and write
$F$ for its normal closure. With at most $o_d(\pi(X))$ exceptions
among these primes, the following statements hold.
\begin{enumerate}
\item At split primes, $L_p\cap F=E\cap F$ and $Q_{4,p}$ is
irreducible over $K$. Its Galois group over $K$ is $D_4$ when
$\sqrt2\notin K$ and $V_4$ when $\sqrt2\in K$.
\item At inert primes, $L_p$ is quadratic and $L_p\cap F=\mathbb Q$.
Over $K$ the factorization consists of the two rational linear factors
and one irreducible quadratic.
\end{enumerate}
In particular the proportion of irreducible quartics over $K$
tends uniformly to $1/2$. The field is allowed to depend on $X$
with no height or discriminant bound.
\end{proposition}

\begin{proof}
\emph{Step 1. Both determinant components in the finite quotients.}
Use any $k$ retained auxiliary primes from the proof of
Proposition~\ref{prop:qgeneric}. In the tensor basis for each
$\ell$, let $S$ exchange the two factors. Every orthogonal element
of determinant $(-1)^\epsilon$, $\epsilon\in\{0,1\}$, is of the form
\[
       g=c(A\otimes B')S^\epsilon,\qquad
       c^2\det A\det B'=1 .
\]
Indeed $gS^\epsilon$ has determinant one. The pair of projective
classes and $\epsilon$ give a homomorphism into the group of
pairs with the interchange action, since
$S(A\otimes B')S=B'\otimes A$. In the joint finite image the
subgroup
\[
       N=\prod_\ell
       \big(\mathrm{PSL}_2(\mathbb F_\ell)
                \times\mathrm{PSL}_2(\mathbb F_\ell)\big)
\]
on the determinant-one component occurs by Step 3 of that proof.
The subgroup is normal, since it is preserved by inner conjugations
and by the swap. Conditional on any coset of $N$, the projective
classes of $A,B'$ are independent and uniform in their prescribed
determinant classes at all the auxiliary primes. This assertion
also holds in the other component, since multiplying by the swap
only permutes the two coordinates.

\emph{Step 2. Two signs with positive probability.}
On the first component consider $d(g)$ from
Corollary~\ref{cor:qdensity}. The two ordinary quadratic
discriminants of $A,B'$ have, separately for either nonzero sign,
probability at least $1/4$ by Step 4 of
Proposition~\ref{prop:qgeneric}. Their product has the square
class of $d(g)$ when nonzero. Taking the two equal signs or the
two opposite signs shows that either sign for $d(g)$ has
probability at least $2(1/4)^2=1/8$.

On the other component the identity
$\operatorname{Tr}((A\otimes B')S)=\operatorname{Tr}(AB')$
follows by summing the entries $A_{ij}B'_{ji}$. Thus
\[
 (\operatorname{Tr}g)^2-4
   =\frac{(\operatorname{Tr}(AB'))^2-4\det(AB')}{\det(AB')}.
\]
Conditional on any fixed first projective coordinate, the
product $AB'$ is uniform in its determinant class. That class
is the square class because $c^2\det(AB')=1$. Hence either sign
of this expression has probability at least $1/4$. Both of the
tests are functions on the projective quotient, invariant under
conjugation in the full image. Indeed replacing $g$ by $-g$ has
no effect on either expression. On Frobenius at $p\ne 2,\ell$
the test on the appropriate component is $\Delta_p/p^6$ modulo
$\ell$. The denominator is a square unit.

\emph{Step 3. Uniformity before passing to the limit.}
Represent a rational square class by a signed squarefree integer
$z$. If a nonzero integer $\Delta_p$ has this class, write
$\Delta_p=z(a/b)^2$ with $\gcd(a,b)=1$ and $b>0$. Then $b^2$
divides $z$, so $b=1$. At each $\ell$ the possible signs of the
test are consequently contained in
$\{0,(\frac{z}{\ell})\}$. This restriction holds also for
$\Delta_p=0$. It excludes at least one of the two nonzero signs
even when $\ell\mid z$. Conditional on a coset of $N$, the
probability of passing all the tests is at most $(7/8)^k$
by independence. Averaging preserves the bound.

There are only $3^k$ local sign prescriptions. For fixed $k$,
finite Chebotarev applied to their conjugation-invariant subsets
has an error $o_k(\pi(X))$ simultaneous for all prescriptions,
by taking a maximum over this finite list. Discarding the finitely
many primes of ramification and the chosen coefficient primes,
the upper limit of the maximum proportion is at most $(7/8)^k$.
First taking $X$ to infinity and then $k$ to infinity proves
the first assertion.

\emph{Step 4. The intersections of the fields.}
The normal closure $F$ has degree at most $d!$. Its quadratic
subfields correspond to nontrivial homomorphisms from its
Galois group to $\{\pm1\}$, of which there are at most $d!-1$.
Indeed the largest elementary abelian quotient has order at
most $d!$ and so does its dual. Let $\mathcal C_F$ comprise
their square classes and the trivial class. Remove the primes
with $\Delta_p=0$ or $[\Delta_p]\in\mathcal C_F\cup2\mathcal C_F$.
Step 3 bounds their number by $o_d(\pi(X))$. Also remove the
split primes with $E_p=0$, a set of density zero by
Corollary~\ref{cor:qdensity}.

At an inert prime left over,
$L_p=\mathbb Q(\sqrt{\Delta_p})$ by
Proposition~\ref{prop:twseven}, so the asserted intersection
and factorization follow. At a remaining split prime the Galois
group over $\mathbb Q$ is $D_4$ by
Proposition~\ref{prop:quarticsquare}. Its three quadratic fields are
\[
  E,\qquad \mathbb Q(\sqrt{D_p}),\qquad
                  \mathbb Q(\sqrt{2D_p}).
\]
Indeed the first comes from the discriminant, the second from
the two pair sums, and the third from multiplying their square
classes. They are distinct. There are no others since the
abelianization of $D_4$ has order four.

The intersection $L_p\cap F$ is Galois over $\mathbb Q$. If
its degree were at least four, it would contain a quadratic
field different from $E$. In fact the only normal subgroup of
order two in $D_4$ is the center, whose quotient is $V_4$, and
the trivial subgroup gives the full field. Consequently
$L_p\cap F=E\cap F$ by the two excluded classes. Intersecting
with $K$ gives $L_p\cap K=E\cap K$. Restriction identifies
$\operatorname{Gal}(L_p K/K)$ with
$\operatorname{Gal}(L_p/(L_p\cap K))$, since the fixed field in
$L_p$ of the restricted action is precisely $L_p\cap K$. When
$E\subset K$ this is the even subgroup in the permutation action
on the roots. The two odd internal swaps and the even exchange
of the pairs exhibit its four elements as the identity and all
three double transpositions. Hence it is the transitive group
$V_4$. Both possible groups act transitively, giving the claimed
irreducibility. The final proportion follows from the density
of the split primes.
\end{proof}

\begin{corollary}\label{cor:qfamilies}
For each fixed positive integer $j$, a proportion tending to one
of ordered $j$-tuples of split primes up to $X$ have splitting
fields linearly disjoint as a family over $E$, each with Galois
group $V_4$ over $E$. There exists an infinite such family.
\end{corollary}
\begin{proof}
Start with $K=E$. After $i$ successful choices take $K$ to be
the compositum of $E$ and the first $i$ splitting fields. It
is Galois of degree $2\cdot4^i$ over $\mathbb Q$. The proposition
excludes $o_j(\pi(X))$ choices at each stage, uniformly in the
previous primes. The next field meets $K$ in exactly $E$, so
the degree over $E$ multiplies by four. There are asymptotically
$\pi(X)/2$ available split primes. Summing over the finitely
many possible stages of a first failure gives a proportion
$o_j(1)$. For an infinite family choose one new prime at a time,
using the proposition with each fixed finite compositum.
\end{proof}

\section{Hodge types and the two projective factors}
\label{sec:qasaihodge}

We give a period calculation to determine the Hodge types used
in lifting the two projective factors. We use the convention that
$\mathbb Q_\ell(-1)$ has Hodge--Tate weight one.

\begin{lemma}\label{lem:qht}
For odd $n\ge3$ at $u=-1$, the Hodge numbers of the Betti
realization of $W$ in bidegrees $(n-1-j,j)$, $0\le j\le n-1$,
are all one. Inversion acts on these lines by $(-1)^j$.
In particular for $n=7$, at every $\ell$ the representation
$V_\ell=W^+(3)$ is de Rham with weights $-3,-1,1,3$.
It is crystalline at odd $\ell$.
\end{lemma}
\begin{proof}
\emph{Step 1. A top form.}
Put $m=n-1$. Vary the product parameter $t$ on
$\mathbb C\setminus\{0,1\}$. The normal crossings construction of
Lemma~\ref{lem:kummercmp} works over this base, since the cycle
of equalities requires $t=1$. Its argument for the boundary and
the Euler characteristic gives the same clean comparison
$H_c^m\simeq H^m$ and rank $n$ for the deck anti-invariant part
in every fibre. Here and below $H^m$ refers to the cohomology
of the open double cover. Restriction from the smooth projective
compactification surjects onto this part, since the comparison
factors through restriction. The image is pure of weight $m$ by
functoriality and strictness of mixed Hodge structures
\cite{QHodge}. The relative normal crossings compactification
also gives local topological triviality of the open family by
the local triviality theorem for a proper smooth family with
relative normal crossings boundary. Equivalently one can lift
base vector fields in the local crossing charts, tangent to
each boundary component, and patch with a partition of unity.
Properness gives local flows.

Write $x_n=t/(x_1\cdots x_m)$, $P=\prod_i(1-x_i)$, $v^2=P$.
Consider the relative form
\[
 \Omega=\bigwedge_{i=1}^m \frac{dx_i}{x_i},
 \qquad \omega_t=\Omega/v.
\]
The form $\omega_t$ extends holomorphically on the compactification.
Indeed in the homogeneous coordinates of
Lemma~\ref{lem:kummercmp}, $\Omega$ is the standard logarithmic
volume form up to sign, by the triangular change of logarithmic
coordinates. At a coordinate wall its order is $-1$, and at
a difference wall it is zero. On blowing up a zero block of
length $a$ its order on the exceptional divisor is
$-a+(a-1)=-1$, by the Jacobian in the pivot chart. Thus
at every initial boundary component, with $e=\operatorname{ord} P$
equal to $1$ or $-1$, we have
$\operatorname{ord}\Omega=(e-1)/2$. Blowing up the intersection
of two odd components creates an even component with
\[
 \operatorname{ord}P=e_1+e_2,\qquad
 \operatorname{ord}\Omega=(e_1-1)/2+(e_2-1)/2+1=(e_1+e_2)/2 .
\]
Over an even component division by $v$ gives order zero.
Over an odd one the ramification index is two, and the
resulting order is $2(e-1)/2+1-e=0$. These codimension-one
calculations suffice on a smooth variety.

\emph{Step 2. A period with all logarithmic powers.}
For $0<t<1$ use the smooth affine cover
\[
 Y_t:\quad \prod_{i=1}^n(1-y_i^2)=t,\qquad x_i=1-y_i^2 .
\]
The only possible critical point away from $t=0$ is the origin
over $t=1$. The group of independent changes of signs acts on
$Y_t$. The part of its cohomology on which each change acts
by minus one identifies with the deck anti-invariant cohomology
above. In fact the finite map to the product torus has no
higher direct images with rational coefficients. On the open
locus $x_i\ne1$ the required summand is the Kummer local system
via $v=\prod y_i$. At a point with $x_i=1$ the $i$th sign fixes
the entire fibre, so the summand has zero stalk. This extension
by zero agrees with derived direct image from the open locus,
by the punctured polydisc calculation of
Lemma~\ref{lem:kummercmp} at the difference walls. All these
identifications commute with variation of $t$.

In the real cube $(-1,1)^n$ the fibre is a compact oriented
hypersurface, since $|y_i|\le\sqrt{1-t}$ and the gradient does
not vanish. The orientations induced by the gradient are
reversed by each change of one sign. The pullback of $\omega_t$
is regular on $Y_t$: in a chart with $y_n\ne0$ the differentials
$dx_i=-2y_i\,dy_i$ cancel the first $m$ factors of $v$, and any
nonzero $y_i$ can be used as the last coordinate. Its sign
changes cancel the orientation changes. Thus the period on
the full real cycle is, up to an overall sign, $2^n$ times
the integral on the positive orthant. The cycles vary smoothly
on this real interval. With $s=-\log t$, $a_i=-\log x_i$,
the integral is
\[
 F(t)=\int_{\substack{a_i>0\ (1\le i\le m)\\
                       a_1+\cdots+a_m<s}}
     \prod_{i=1}^n(1-e^{-a_i})^{-1/2}
         \,da_1\cdots da_m,\qquad a_n=s-\sum_{i=1}^m a_i .
\]
Hence for $\Re z>0$, taking the Laplace transform in $s$ gives
\[
 \int_0^1 t^{z-1}F(t)\,dt
    =G(z):=\left(\int_0^1 u^{z-1}(1-u)^{-1/2}\,du\right)^n
    =\left(\frac{\sqrt{\pi}\,\Gamma(z)}
                         {\Gamma(z+1/2)}\right)^n.
\]
The factorization uses absolute integrability with $\Re z>0$.

On every vertical line of positive real part,
$G(z)=O((1+|\Im z|)^{-n/2})$, so Mellin inversion applies.
Moving the line to $\Re z=-N-1/4$ gives
\[
 F(t)=\sum_{a\ge0}\operatorname*{Res}_{z=-a}G(z)t^{-z}
     =\sum_{a\ge0} t^a P_a(\log t),\qquad
 P_0(X)=\frac{(-X)^m}{m!}+\text{lower powers}.
\]
Here are the details of the shift. At fixed $N$ the horizontal
sides tend to zero by Stirling's estimate in a fixed strip. On
the left line use
\[
 \frac{\Gamma(z)}{\Gamma(z+1/2)}
       =\cot(\pi z)\frac{\Gamma(1/2-z)}{\Gamma(1-z)} .
\]
The cotangent is bounded independently of $N$, and Stirling's
estimate in the right half-plane bounds the ratio on the right
by $O((1+|z|)^{-1/2})$. The vertical remainder is therefore
$O(t^{N+1/4}(1+N)^{1-n/2})$ for real $0<t<1$. The same estimates
on circles $|z+a|=1/4$ bound the coefficients of $P_a$ by
$O((1+a)^{-n/2})$ by the residue formula. Each $P_a$ has degree
at most $m$, and the highest term for $a=0$ uses
$G(z)\sim z^{-n}$. The series converges normally on compact
subsets of the logarithmic cover of $0<|t|<1$, also after any
fixed number of logarithmic differentiations.

\emph{Step 3. A basis at the fibre $-1$.}
Let $\theta=t\,d/dt$. The identity
$(z+1/2)^nG(z+1)=z^nG(z)$ gives the equation
\[
                 \big(\theta^n-t(\theta+1/2)^n\big)F=0 .
\]
Indeed $\theta^n$ multiplies the residue integrand by $(-z)^n$.
For the second term replace the variable of integration by $z+1$,
obtaining $(-z-1/2)^nG(z+1)t^{-z}$. The unmatched residue at zero
in the first term vanishes, since $z^nG(z)$ is regular there.

The first $n$ branches obtained by circling zero are linearly
independent. Their constant-power terms are the translates
$P_0(X+2\pi i j)$ for $0\le j\le m$. These are independent by
the Taylor expansion in the shift and the Vandermonde determinant,
since $P_0$ and its first $m$ derivatives have distinct degrees.
A nonzero polynomial in $\log t$ cannot be cancelled by the
remaining $O(t(1+|\log t|^m))$ terms as $t$ decreases to zero.
The differential equation has order $n$ and leading coefficient
$t^n(1-t)$ in ordinary derivatives. At any point away from
$0,1$ its solutions are determined by their first $n$ initial
data. The continuations of the $n$ branches thus have invertible
Wronskian there, also for the derivatives $\theta^j$ by triangular
change of basis. They are periods over continued cycles of the
same rank-$n$ local system. Hence the classes
$\nabla_\theta^j\omega_t$, $0\le j\le m$, are independent at
every such point, including $-1$. Here $\nabla$ is the
Gauss--Manin connection.

By Griffiths transversality on the smooth projective family,
the $j$th derivative belongs after restriction to $F^{m-j}$
of the open fibre. Thus $\dim F^a\ge m+1-a$ for $0\le a\le m$.
Purity and Hodge symmetry give
$\dim F^a+\dim F^{m+1-a}=m+1$ for $1\le a\le m$, so all bounds
are equalities. The graded line at $m-j$ is generated by the
$j$th derivative modulo the previous ones. Near $-1$ choose
$\lambda(t)^2=-1/t$ with $\lambda(-1)=1$. Inverting all coordinates
and sending $v$ to $\lambda(t)v$ defines a map $I_t$ to the
fibre at $1/t$. Since $m$ is even,
$I_t^*\omega_{1/t}=\lambda(t)^{-1}\omega_t$.
Pullback changes $\theta$ on the reciprocal parameter to
$-\theta$ on the original one. Differentiating $j$ times, every
term differentiating the scalar has lower derivative order.
Consequently $I_{-1}$ acts by $(-1)^j$ on the indicated graded
line. Hodge decomposition gives the same action on its bidegree.

Finally the filtered de Rham comparison for the smooth open
cover \cite{QBeilinson} commutes with the two involutions. For
$n=7$ the plus part before twisting therefore has weights
$0,2,4,6$. The twist subtracts three. At odd $\ell$ the compact
model in Lemma~\ref{lem:kummercmp} has good reduction, and
the open anti-invariant cohomology is a quotient of its middle
cohomology. Crystalline comparison for smooth proper varieties
with good reduction and stability under quotients give the claim.
\end{proof}

\begin{proposition}\label{prop:qgeometric}
Every finite-determinant lift $R$ of either projective factor
in Proposition~\ref{prop:qasai} is unramified outside a finite set,
totally odd and de Rham at every place above $\ell$. Its two
labelled Hodge--Tate multisets over $E$, up to interchanging
the embeddings, are
\[
                      \{-1,1\},\qquad \{-2,2\}.
\]
\end{proposition}
\begin{proof}
\emph{Step 1. The adjoint representations.}
The orthogonal form identifies $\wedge^2V_\ell$ with the
skew-adjoint endomorphisms by sending $x\wedge y$ to the map
$z\mapsto B(y,z)x-B(x,z)y$. On restriction to $G_E$, the two
simple ideals in the tensor description therefore give
\[
   (\wedge^2 V_\ell)|_{G_E}
      \simeq\operatorname{Ad}^0 R
          \oplus (\operatorname{Ad}^0 R)^\sigma
\]
after extending scalars. Here $\sigma$ induces the nonidentity
automorphism of $E$. Both summands are de Rham since they are
direct summands of a de Rham representation. Their union of
Hodge--Tate multisets at either embedding is the multiset of
pair sums of $-3,-1,1,3$, namely $-4,-2,0,0,2,4$.
Each summand is orthogonal of rank three by the trace pairing,
so each multiset is symmetric around zero and has a zero.
Conjugation exchanges the two embeddings. The labelled weights
of $\operatorname{Ad}^0 R$ are therefore $-2,0,2$ and $-4,0,4$,
up to order.

\emph{Step 2. From the adjoint to the lift.}
We have
$\operatorname{Sym}^2 R\simeq\operatorname{Ad}^0 R\otimes\det R$,
and finite characters are de Rham of weight zero. For a fixed
embedding let $\alpha,\beta$ be the two labelled Sen weights
of $R$. Functoriality of the Sen operator gives
$\alpha+\beta=0$ from the determinant, and
$2\alpha,\alpha+\beta,2\beta$ from the symmetric square.
Step 1 shows that $\alpha,\beta$ are distinct integers, as
displayed in the proposition. The labelled Sen operators
are thus diagonalizable with integral eigenvalues, so $R$
is Hodge--Tate. Apply the local lifting theorem of
Wintenberger and Conrad in \cite[Theorem~2.1.6]{QPatrikis}
to $\mathrm{GL}_2\to\operatorname{im}(\operatorname{Sym}^2)$,
whose kernel is $\{\pm1\}$. The given lift is Hodge--Tate
on inertia. Thus there is a de Rham lift. Two lifts of the
same symmetric square map differ by a quadratic character,
so the given one is de Rham as well.

\emph{Step 3. The finite places and the real places.}
The constructed lift takes values in a finite coefficient
extension. Any other finite-determinant lift of the same
projective map differs by a character whose square has finite
image, so the same assertion holds after enlarging that field.
Choose an invariant lattice. Away from $2\ell$ and the
ramification of the finite determinant, inertia acts by
scalars of square one. Reduction modulo a sufficiently high
power of the uniformizer distinguishes $1$ and $-1$, even
over two. The reduction has finite image and is ramified at
only finitely many places, proving the first assertion.

Since $E$ is totally real, complex conjugation $c$ belongs to
$G_E$. Betti comparison identifies its action with that induced
by the real structure, up to the scalar of the twist. There is
no diagonal Hodge type in the plus part by
Lemma~\ref{lem:qht}. Complex conjugation interchanges the two
indices, so its trace is zero. Write its action on $V_\ell$
as $A\otimes B'$ in the two special linear factors. Its square
is one, so $A^2=(B')^2=1$ or $A^2=(B')^2=-1$ by the kernel
of the tensor map. The former would make both matrices scalar,
since a determinant-one involution in dimension two is scalar.
This would contradict trace zero. In the latter case both
projective classes are nontrivial involutions, since a scalar
in $\mathrm{SL}_2$ has square one. Thus $R(c)$ is a nonscalar
involution in $\mathrm{GL}_2$, with determinant $-1$.
This works at both real places.
\end{proof}

\subsection{Potential automorphy and compatible tensor induction}
\label{sec:qpotential}

\begin{proposition}\label{prop:qpotential}
There is a rank-two strictly pure compatible system
$(R_\lambda)_\lambda$ over $E$ with finite determinant and
a finite character $\nu$ of $G_{\mathbb Q}$ such that, at every
coefficient place $\lambda$ over $\ell$, after scalar extension,
\[
          V_\ell\simeq\nu_\lambda\otimes
                         \operatorname{As}_{E/\mathbb Q}(R_\lambda).
\]
Here $\nu_\lambda$ denotes the corresponding realization of
the same character. A member of the rank-two system becomes
automorphic over a finite totally real Galois extension of $E$,
with classical weights $3$ and $5$ above the two embeddings.
For the same initial coefficient prime the rank-four representation
$V_\ell$ is potentially automorphic over a totally real extension
of $\mathbb Q$.
\end{proposition}
\begin{proof}
We verify the hypotheses of
\cite[Corollary~4.5.2 and Theorem~5.5.1]{QBLGGT}.
We use their convention allowing a totally real field in the
compatible-system theorem.

\emph{Step 1. A coefficient prime with large residual image.}
Choose a retained $\ell>11$ in the proof of
Proposition~\ref{prop:qgeneric}. The integral form is unimodular
and split modulo $\ell$. We may lift the tensor basis to
$\mathbb Z_\ell$ with exactly the product form. Indeed if the
current Gram matrix is $B_0+\ell^j C$ with $B_0$ the desired
matrix, a change by $1-\ell^j B_0^{-1}C/2$ corrects it modulo
$\ell^{j+1}$. The limit gives the assertion. Construct $R$ in
this tensor model, taking the first factor. Its projective
reduction agrees with the first finite-field factor used above.
For details, given $h\in G_E$, represent each algebraic projective
factor by an integral matrix with at least one unit entry,
scaling the two separately. Their tensor product still has a
unit entry. The scalar relating it to the integral orthogonal
matrix must be a unit, since that matrix also has a unit entry.
The determinant of the tensor product then forces the determinants
of both integral representatives to be units. Since $\det R(h)$
is a unit, the scalar relating the first representative to $R(h)$
is a unit as well. These choices prove simultaneously that $R$
preserves the standard lattice and that reduction has the claimed
projective action.

The subgroup $G_{E(\zeta_\ell)}$ contains the commutator subgroup
of $G_E$ because the cyclotomic extension is abelian. Thus its
residual projective image on the two factors contains
$\mathrm{PSL}_2(\mathbb F_\ell)^2$ by Step 3 of
Proposition~\ref{prop:qgeneric}. The first factor alone rules
out an invariant line for the reduction of $R$ over the algebraic
closure, using the two opposite unipotents. On the tensor space
the same product acts projectively irreducibly. Indeed an invariant
subspace is stable under each elementary unipotent in either
factor, since scalar multiplication does not affect invariance.
Subtracting the identity gives the two off-diagonal matrix units
in each factor and their products give the two diagonal units.
Together they generate the entire endomorphism algebra of the
tensor space. This proves residual irreducibility also for
$V_\ell$ on $G_{\mathbb Q(\zeta_\ell)}$, which contains the
subgroup just used. Both irreducibility tests are absolute
and therefore persist upon semisimplification.

\emph{Step 2. Potential diagonalizability.}
For $V_\ell$ use Lemma~\ref{lem:qht} and
\cite[Lemma~1.4.3(2)]{QBLGGT}. The field $\mathbb Q_\ell$
is unramified over itself and the crystalline weights have
width $6\le\ell-2$. For $R$ at either place of $E$ over
$\ell$, the projective action is crystalline because its faithful
adjoint representation is a summand of $\wedge^2 V_\ell$.
Apply \cite[Theorem~2.1.6]{QPatrikis} to the central quotient
$\mathrm{GL}_2\to\mathrm{PGL}_2$. The required Hodge--Tate
lift on inertia exists by Proposition~\ref{prop:qgeometric}.
We obtain a local crystalline lift $R_0$. It differs from $R$
by a character, which is de Rham since it occurs as a line in
the de Rham representation $R_0^\vee\otimes R$ or its dual.
A de Rham character is potentially crystalline, since it is
potentially semistable and the rank-one monodromy operator is
zero. The width of the labelled weights of $R_0$ is the same
as that of $R$, hence at most four. The local base is again
$\mathbb Q_\ell$, since $\ell$ splits in $E$. The same
Fontaine--Laffaille criterion applies to $R_0$. Tensoring with
a potentially crystalline character preserves potential
diagonalizability, by the tensor property of the relation
$\sim$ in \cite[\S1.4, property (5)]{QBLGGT} after a common
finite extension. This proves the assertion for $R$.

\emph{Step 3. Polarization and the automorphy theorems.}
The exterior product polarizes $R$ with multiplier $\det R$,
which is totally odd. The symmetric pairing on $V_\ell$
has multiplier one, giving the orthogonal case of total
oddness in \cite[\S2.1]{QBLGGT}. Both representations are
unramified outside a finite set and de Rham with distinct
integral labelled weights. We chose $\ell>11$, so
$\ell\ge2(r+1)$ in both ranks $r=2,4$, and neither totally
real base contains $\zeta_\ell$. The preceding steps verify
the remaining conditions. Corollary~4.5.2 of \cite{QBLGGT}
now gives the two potential automorphy assertions. In rank
two the classical weights are the Hodge--Tate gaps plus one,
giving $3$ and $5$.

Theorem~5.5.1 of \cite{QBLGGT} gives a strictly pure compatible
system containing $R$. Enlarge its coefficient field to contain
the values of the finite characters $\det R$ and $\nu$ of
Proposition~\ref{prop:qasai}. The determinant at every place
agrees with the realization of the original finite determinant,
by compatibility of the good Frobenius polynomials and Chebotarev.

\emph{Step 4. Recovering the quartic at every coefficient place.}
For a good rational prime split in $E$ the trace of tensor
induction is the product of the two traces above it. For an
inert prime it is the trace at the unique place above it,
because the square of a Frobenius lift outside $G_E$ represents
the Frobenius over $E$, and
$\operatorname{Tr}((A\otimes B')S)=\operatorname{Tr}(AB')$.
Here $S$ is the swap. These expressions are compatible across
coefficient places, as are their products with $\nu_\lambda$.
At the chosen initial place they agree with the traces of the
quartic by Proposition~\ref{prop:qasai}. The common traces
of $V_\ell$ at good primes therefore give equality at every
coefficient place. Chebotarev and Brauer--Nesbitt identify the
semisimplifications. The left side is irreducible by
Corollary~\ref{cor:quarticcompatible}, so the right side has
only one composition factor and is itself irreducible.
This removes the semisimplification.
\end{proof}

\section{The tetrahedral reduction and Hilbert modularity over the quadratic field}
\label{sec:r13autom}

We now prove automorphy over $E=\mathbb Q(\sqrt2)$ itself.
The useful coefficient prime is $7$. A cyclic permutation of the
seven variables determines the reduction of the projective traces
at every rational prime split in $E$. In particular, the residual
image at this particular coefficient prime can be determined
without any assertion about an integral tensor basis at $7$.

Fix a primitive seventh root of unity $\zeta$ and put
\[
 L=E(\zeta+\zeta^{-1}),\qquad
 d_j=(1+\zeta^j)^7\quad(1\le j\le3),\qquad
 K=L(\sqrt{d_1},\sqrt{d_2},\sqrt{d_3}).
\]
The $d_j$ are real since $(1+\zeta^{-j})^7=(1+\zeta^j)^7$.
They are units, since the norm of $1+\zeta$ in the cyclotomic
field is $\Phi_7(-1)=1$. They are permuted by conjugation, and
\begin{equation}\label{eq:r13prod}
 (1+\zeta)(1+\zeta^2)(1+\zeta^3)
   =\sum_{i=0}^6\zeta^i+\zeta^3=\zeta^3,\qquad
 d_1d_2d_3=1 .
\end{equation}
Thus $K$ is Galois over $\mathbb Q$. The field $E$ is disjoint
from $\mathbb Q(\zeta)$ since the unique quadratic subfield of the
latter is $\mathbb Q(\sqrt{-7})$. In particular $[L:E]=3$.

\begin{lemma}\label{lem:r13cyclic}
Let $p\nmid14$ split in $E$ and let
$s_a=\operatorname{Tr}(\operatorname{Frob}_p^a\mid W^+)$ for
$n=7$, $u=-1$. The following table holds modulo $7$.
In the last two rows $p$ splits completely in $L$, and the
quadratic residue tests are made at any prime of $L$ over $p$.
\[
\begin{array}{l|rrr}
 &s_1&s_2& b=(s_1^2-s_2)/2\\\hline
 p\not\equiv\pm1\pmod7 &1&1&0\\
 p\equiv\pm1\pmod7,\ \text{all }d_j\text{ squares} &4&4&6\\
 p\equiv\pm1\pmod7,\ \text{some }d_j\text{ nonsquare} &0&4&5
\end{array}
\]
\end{lemma}
\begin{proof}
Put $q=p^a$ for $a=1,2$. The two counts in the proof of
Proposition~\ref{prop:modpieces} give $2s_a=t_a+t'_a$. In the
first count the coordinates satisfy $x_i^q=x_i$, and in the second
they satisfy $x_i^q=x_i^{-1}$. In both counts the product is $-1$
and the summand is $\phi_q(\prod_i(1-x_i))$. Indeed inversion
preserves this product and acts trivially on the square-root
coordinate. The character is therefore evaluated in $\mathbb F_q$
even in the twisted count.

The cyclic permutation of the seven coordinates preserves each
summand. Every orbit has length seven except a constant tuple.
Its common coordinate satisfies $x^7=-1$, hence is
$-\zeta^j$ in the residue field of a prime above $p$ for
$0\le j\le6$. The term with $j=0$ contributes $\phi_q(2^7)=1$
in both counts, since $p$ splits in $E$. The other six terms
occur in the first count exactly when $q\equiv1\pmod7$, and in
the second exactly when $q\equiv-1\pmod7$. Their sum in the
applicable count is $2\sum_{j=1}^3\phi_q(d_j)$ by pairing $j$
and $-j$. Dividing by two gives
\[
 s_a\equiv
 \begin{cases}
 1,&q\not\equiv\pm1\pmod7,\\
 1+\sum_{j=1}^3\phi_q(d_j),&q\equiv\pm1\pmod7.
 \end{cases}
\]
If $p\not\equiv\pm1$, its square is neither $1$ nor $-1$
modulo $7$, giving the first row. Otherwise all $d_j$ reduce to
$\mathbb F_p^\times$, and each is a square in $\mathbb F_{p^2}$,
so $s_2\equiv4$. By \eqref{eq:r13prod} the three signs over
$\mathbb F_p$ are all positive or exactly two are negative.
This gives the other two rows, independently of the choice of prime.
\end{proof}

\begin{proposition}\label{prop:r13tetra}
Let $R$ be any finite-determinant lift of either projective
factor at $\ell=7$ as in Corollary~\ref{cor:quarticcompatible}.
Reduce on a stable lattice and write $\bar R$ for the resulting
representation over $\overline{\mathbb F}_7$. Its projective
kernel fixes precisely $K$. The projective images of
$G_E$, $G_L$ and $G_{E(\zeta)}$ are, respectively,
\[
                 A_4,\qquad C_2\times C_2,\qquad C_2\times C_2.
\]
In particular $\bar R|_{G_{E(\zeta)}}$ is absolutely irreducible.
At either place $v\mid7$ the local projective image is cyclic of
order three and $\bar R|_{G_{E_v}}$ splits into two characters.
\end{proposition}
\begin{proof}
\emph{Step 1. A repeated root in the residual trace equation.}
For $h\in G_E$ write
$m(h)=(\operatorname{Tr}\bar R(h))^2/\det\bar R(h)$.
This depends only on the projective class. For a Frobenius at
either prime over a split $p\nmid14$, the two projective
invariants in characteristic zero are the roots of
\[
 Z^2-(b/p^6+2)Z+s_1^2/p^6 .
\]
Indeed, after scaling the two factors to determinant one, the
tensor trace squared is the product of the invariants. Its
exterior-square trace is their sum minus two by the two symmetric
squares. This is the calculation in
Proposition~\ref{prop:qgeneric}, made before reducing. An invariant
lattice in $R$ exists by compactness. The invariants are integral
at $7$ because determinants are units, and the formula also works
for any Frobenius lift at a place of scalar ramification.

As $p^6\equiv1\pmod7$, the three rows of
Lemma~\ref{lem:r13cyclic} give the polynomials
\[
      (Z-1)^2,\qquad Z^2-Z+2=(Z-4)^2,\qquad Z^2
\]
in $\mathbb F_7[Z]$. No labelling of roots is needed. It follows
for every $h\in G_E$ that
\begin{equation}\label{eq:r13m}
 m(h)=
 \begin{cases}
 1,& h\notin G_L,\\
 4,& h\in G_K,\\
 0,& h\in G_L\setminus G_K .
 \end{cases}
\end{equation}
In fact for degree-one primes the last two cases are exactly
the simultaneous square tests in the table, by the Frobenius
action on the three square roots. Apply Chebotarev over $E$ in
the finite Galois extension cut out jointly by $\bar R$ and $K$.
Every conjugacy class is represented by a degree-one prime away
from any fixed finite set, since primes of higher residue degree
have Dirichlet density zero.

\emph{Step 2. Irreducibility and exclusion of unipotents.}
If $z$ is the ratio of the eigenvalues of $\bar R(h)$, then
$m(h)=2+z+z^{-1}$. Thus $m=1$ gives a primitive cube root,
$m=0$ gives $z=-1$, and $m=4$ gives $z=1$. A complex
conjugation $c$ lies in $G_L$ and has eigenvalues $1,-1$ by
Proposition~\ref{prop:qgeometric}, which remain distinct modulo
seven. If there were a common invariant line, the ratio $z$
of the two diagonal characters in a triangular basis would be
a character. For $h\notin G_L$ both $h$ and $ch$ are outside
$G_L$, whereas $z(ch)=-z(h)$ cannot also have order three.
This proves absolute irreducibility.

If a nonidentity projective unipotent occurred, some conjugate
would have a different fixed line by irreducibility. Using the two
lines as axes, representatives up to scalar would be
\[
 U=\begin{pmatrix}1&a\\0&1\end{pmatrix},\qquad
 D=\begin{pmatrix}1&0\\b'&1\end{pmatrix},\qquad ab'\ne0.
\]
The invariant of $U^iD$ is $(2+iab')^2$ for $i\in\mathbb F_7$.
Seven distinct arguments have at least four distinct squares,
contrary to \eqref{eq:r13m}. Hence $m=4$ means projective
identity, proving the assertion about the kernel.

\emph{Step 3. The groups and the local restrictions.}
The image $J$ of $G_L$ has exponent two, so is abelian. It is
nontrivial by $c$, and has order at most four by
\eqref{eq:r13prod}. If its order were two, the action of
$G_E/G_L$ by conjugation would be trivial. Multiplying the unique
involution by an element outside $J$ would give order six in
place of three. Thus $J$ is the Klein four group. For the same
reason an order-three element outside $J$ permutes the three
involutions cyclically. The resulting semidirect product is
$A_4$. Its commutator subgroup is $J$, since the commutators with
a three-cycle generate $J$ and the quotient is cyclic.
The image of $G_{E(\zeta)}$ contains that commutator subgroup
and is contained in $J$, giving equality. A Klein four subgroup
in characteristic seven cannot fix a projective point. Otherwise
in an affine coordinate the multiplier would embed it into the
multiplicative group, since nontrivial translations have order
seven. A finite subgroup of a field's multiplicative group is
cyclic. This proves absolute irreducibility on the cyclotomic
restriction.

Finally $7$ splits in $E$, so $E_v=\mathbb Q_7$ and $L/E$
is totally ramified of degree three at $v$. The projective
inertia image surjects onto $\operatorname{Gal}(L/E)$.
Wild inertia dies in $A_4$ and the tame image is cyclic, hence
has order three. Its normalizer in $A_4$ is itself, since there
are four Sylow three-subgroups. The decomposition group has the
same projective image. Every representative is a scalar times a
power of one diagonalizable matrix with distinct eigenvalues.
This gives the asserted local splitting.
\end{proof}

\begin{lemma}\label{lem:r13weight}
The representation $\bar R$ in Proposition~\ref{prop:r13tetra}
has a regular algebraic cuspidal modular lift over $E$.
It also has such a lift $R_0$ which at both places over seven
is ordinary and potentially crystalline with weights $\{0,1\}$.
\end{lemma}
\begin{proof}
\emph{Step 1. A weight-one form.}
The finite linear image $B$ of $\bar R$ has order prime to seven.
Its scalar subgroup has order prime to seven and its projective
quotient has order twelve. We can lift the representation of $B$
to characteristic zero preserving its finite image. Here is the
lifting argument. Work over the Witt vectors of a finite field
containing all entries. Starting with a representation modulo
$7^i$, choose matrix lifts $A_g$ modulo $7^{i+1}$, and write
\[
 A_g A_h A_{gh}^{-1}=1+7^i e(g,h).
\]
The error takes values in matrices over the residue field, with
$g$ acting by conjugation by its residual matrix. Associativity
gives
\[
 e(g,h)+e(gh,t)=g\cdot e(h,t)+e(g,ht).
\]
Average over $t\in B$ and put $b(g)=|B|^{-1}\sum_t e(g,t)$.
Then $e(g,h)=b(g)+g\cdot b(h)-b(gh)$. Replacing $A_g$ by
$(1-7^i b(g))A_g$ kills this error. The inverse limit gives
the lift, which is faithful by reduction. A scalar element of
$B$ is central and still acts by a scalar, since irreducibility
of the reduction implies absolute irreducibility of the lift
by intersecting a putative invariant line with the lattice.
Conversely a scalar lift reduces to a scalar. The projective
image is therefore still $A_4$. Both complex conjugations retain
eigenvalues $1,-1$.

Via an isomorphism $\overline{\mathbb Q}_7\simeq\mathbb C$
this is a totally odd tetrahedral Artin representation.
Langlands' tetrahedral argument
\cite[\S3(i), proof of Theorem~3.3]{Q13Langlands}
gives the associated cuspidal representation of
$\mathrm{GL}_2(\mathbb A_E)$. At each real place the parameter
is $1\oplus\operatorname{sgn}$, giving the holomorphic
weight-one vector. Write $f$ for the normalized parallel
weight-one Hilbert eigenform and $\psi$ for its finite character.
We take the correspondence with geometric Frobenius, passing to
the dual Artin representation if the opposite Frobenius convention
is used. Thus at every good prime $\mathfrak q$ the Hecke polynomial
is the characteristic polynomial in the variable
$\det(1-T\operatorname{Frob}_{\mathfrak q})$ of the finite lift.

\emph{Step 2. An explicit passage to regular weight.}
The Minkowski bound for $E$ is $\sqrt8/2<2$. Its class number
is one and the unit $1+\sqrt2$ has norm $-1$, so the narrow
class number is also one. We use the single Fourier expansion
indexed by totally positive elements, with the standard cusp
scaling in which their principal ideals index the coefficients.
We may remove Euler factors at a finite set of bad primes,
including the primes over seven. Indeed the operator
$1-V_{\mathfrak q}U_{\mathfrak q}$, after including $\mathfrak q$
in the level, deletes precisely the coefficients divisible by
$\mathfrak q$. Here $U_{\mathfrak q}$ reads the coefficient at
$\mathfrak q\mathfrak a$ and $V_{\mathfrak q}$ extends by zero
from that sublattice of indices. These are the usual degeneracy
and Hecke operators with this coefficient normalization.
More explicitly, choose totally positive generators of the
different and of the prime in question. In the coefficient
formulas of \cite[\S\S2.2--2.3]{Q13Moy}, scaling the operator
in parallel weight $k$ by $(N\mathfrak q)^{k/2-1}$ makes the
leading coefficient one. At a prime dividing the level only
that term remains. The degeneracy map multiplies each Fourier
index by the chosen generator, increasing the level by another
factor of $\mathfrak q$.
This preserves the first coefficient and the good Hecke
eigenvalues, allowing a larger level. The remaining coefficients
are integral at seven by the good Euler factors, whose reciprocal
roots are roots of unity. Continue to write $f$ for this form.

Use the level-one parallel weight-six Eisenstein series
\cite[Chapter~5, (5.1)--(5.2)]{Q13Goren}
\[
 G_6=\frac{\zeta_E(-5)}4+
  \sum_{\alpha\gg0}
  \left(\sum_{\mathfrak b\mid(\alpha)}
              (N\mathfrak b)^5\right)q^\alpha ,
 \qquad \alpha\in\mathcal O_E .
\]
For the quadratic character $\chi_8$ of conductor eight, the
Bernoulli evaluation gives
\begin{align*}
 L(-5,\chi_8)
  &=-\frac{8^5}{6}\sum_{a=1,3,5,7}
                \chi_8(a) B_6(a/8)\\
  &=-\frac{8^5}{3}\bigl(B_6(1/8)-B_6(3/8)\bigr)=-361,
\end{align*}
where $B_6(x)=x^6-3x^5+5x^4/2-x^2/2+1/42$.
As $\zeta(-5)=-1/252$, the constant term of $G_6$ is
$361/1008$. Hence $H_6=(1008/361)G_6$ has constant term one
and all its other coefficients are divisible by seven.
The cusp form $fH_6$ of parallel weight seven is congruent to
$f$ at every coefficient. At a good prime $\mathfrak q$
the parallel weight-$k$ Hecke operator has coefficients
\[
 a_{\mathfrak a}(T_{\mathfrak q}g)=
 a_{\mathfrak a\mathfrak q}(g)+
 \psi(\mathfrak q)(N\mathfrak q)^{k-1}
                    a_{\mathfrak a/\mathfrak q}(g)
\]
with the final term zero for a nonintegral index. The factor
$(N\mathfrak q)^6$ reduces to one. Thus $fH_6$ is a nonzero
simultaneous eigenvector modulo the maximal ideal for all the
good operators, with the required eigenvalues and determinants.

For completeness take the lattice of forms with integral
coefficients in the span of its good Hecke translates over a
sufficiently large finite extension of $\mathbb Q_7$. It is finite
over the valuation ring since finitely many coefficient maps
already separate this finite-dimensional space. It is stable
under the good operators by the displayed formula, and reduction
on it injects into coefficientwise reduction by its definition.
The image of the good Hecke algebra on the lattice is finite and
torsion free over the valuation ring. The maximal ideal defined
by the residual eigenvalues contains a minimal prime which
survives on inverting seven, since seven is a non-zero-divisor.
Passing to the corresponding characteristic-zero field factor
and choosing a prime over that maximal ideal gives a simultaneous
characteristic-zero eigensystem reducing to the given one.
Indeed the algebra acts faithfully, and the commuting good Hecke
operators on cusp forms are simultaneously diagonalizable in
characteristic zero.

For the parallel weight-seven eigenform let $\pi_g^u$ be its
unitary representation. Its parameters at a good prime are the
classical Hecke roots divided by $(N\mathfrak q)^3$.
Set $\pi_g=\pi_g^u\otimes|\det|^{-5/2}$. The infinitesimal
weights $1/2,-11/2$ give regular algebraicity. In
\cite[Theorem~2.1.1(2)]{QBLGGT} the additional factor
$|\det|^{-1/2}$ restores the classical roots for geometric
Frobenius. The determinant is the character of $\psi$ times
$\epsilon_7^{-6}$, where $\epsilon_7$ is the cyclotomic character.
This last power reduces to one. Chebotarev and Brauer--Nesbitt now identify
the semisimple residual representation with $\bar R$.
This proves modularity in regular weight.

\emph{Step 3. An ordinary lift.}
By Proposition~\ref{prop:r13tetra} the cyclotomic restriction
is absolutely irreducible. Its image is adequate by
\cite[Proposition~2.1.1]{Q13BLGG}, since the characteristic
is seven. Moreover both local reductions above seven are
reducible. Apply \cite[Theorem~2.1.2(2)]{Q13BLGG} to obtain
$R_0$. Weight zero in that reference means potentially crystalline
with weights $\{0,1\}$, as specified in its \S1.1.
\end{proof}

\begin{proposition}[Hilbert modularity over the quadratic field]
\label{prop:r13autom}
Every finite-determinant lift $R$ as in
Proposition~\ref{prop:r13tetra} is automorphic over $E$.
In particular the compatible system in
Proposition~\ref{prop:qpotential} can be taken to be the system
of a cuspidal Hilbert eigenform over $E$ of labelled weights
$3,5$, in the normalization with finite determinant.
\end{proposition}
\begin{proof}
\emph{Step 1. Local properties of the two lifts.}
For $R$, Proposition~\ref{prop:qgeometric} gives total oddness,
finite ramification and the labelled weights
$\{-1,1\}$ and $\{-2,2\}$. Its potential diagonalizability at
both places over seven follows from Step 2 of the proof of
Proposition~\ref{prop:qpotential} applied only to the rank-two
factor. To check the numerical range, $E_v=\mathbb Q_7$ and
the projective action is crystalline by the adjoint summand of
$\wedge^2 V_7$. A crystalline local lift differs from $R$ by a
de Rham character. Its weight width is $2$ or $4$, at most
$7-2=5$. Apply \cite[Lemma~1.4.3(2)]{QBLGGT} and twist back
by the potentially crystalline character. This argument requires
no Fontaine--Laffaille assertion for the width-six quartic at
seven. For $R_0$ of Lemma~\ref{lem:r13weight}, potential
diagonalizability follows from ordinarity and potential
crystallinity by \cite[Lemma~1.4.3(1)]{QBLGGT}.

We check also that the automorphic representation $\pi_0$
giving $R_0$ has level potentially prime to seven in the sense
of \cite[\S2.1]{QBLGGT}. A two-dimensional local parameter
with nonzero monodromy would make the corresponding component
a character twist of Steinberg. At the given place $E_v=\mathbb Q_7$
the inverse of this character on $\mathbb Z_7^\times$ factors
through $(\mathbb Z/7^a\mathbb Z)^\times$ for some $a$. Twist
globally by a finite Dirichlet character pulled back along the
norm to $\mathbb Q$, choosing its local unit character to be that
inverse. At $v$ we now have an unramified twist of Steinberg,
hence an Iwahori fixed vector. By
\cite[Theorem~2.1.1(4)]{QBLGGT} the corresponding twisted
Galois representation would have nonzero monodromy. It is still
potentially crystalline, a contradiction. Thus monodromy vanishes,
and a finite local extension killing the finite inertial image
of the Weil parameter gives the required unramified base change.

\emph{Step 2. Base change and lifting with the multiplier.}
Take an imaginary quadratic extension $M/E$ split at the places
over seven and linearly disjoint over $E$ from
$E^{\ker\bar R}(\zeta)$. For example, take $M=E(\sqrt{-q})$
for a rational prime $q\equiv-1\pmod7$ unramified in that finite
extension and different from two. Dirichlet's theorem supplies
such primes. The radicand is a square at seven by Hensel's lemma,
and ramification at $q$ gives disjointness. Thus
$\zeta\notin M$ and
\[
 \bar R(G_{M(\zeta)})=\bar R(G_{E(\zeta)}).
\]
In particular both lifts remain absolutely irreducible on $G_M$,
by the invariant-line lattice argument.

Write $\mu=\det R$ and $\mu_0=\det R_0$ on $G_E$. The exterior
pairings polarize the two representations, with totally odd
multipliers. For the CM-field convention take either representation
$S$ and a complex conjugation $c$. Then
$B_c(x,y)=\det(x,S(c)y)$ is symmetric since $S(c)^2=1$ and
$\det S(c)=-1$. For $h\in G_M$ one has
\[
 B_c(S(h)x,S(chc)y)=\det S(h)\,B_c(x,y).
\]
This gives the sign $+1=-\det S(c)$ at both real places.
For $R_0$ total oddness also follows at each complex
conjugation by reduction, since the two possible signs remain
distinct. In the automorphic normalization of
\cite[\S2.1]{QBLGGT}, the central character $\omega_{\pi_0}$
gives the multiplier
$r_{7,\iota}(\omega_{\pi_0})\epsilon_7^{-1}=\det R_0$,
as may be checked on the unramified determinants. Here
$\epsilon_7$ is the cyclotomic character. By soluble base change
\cite[Lemma~2.2.2]{QBLGGT}, the pair
$(R_0|_{G_M},\mu_0)$ is automorphic. The quadratic base change
is cuspidal by irreducibility on $G_M$, and the local components
above seven are unchanged since those places split. Consequently
the residual pair
\[
    (\bar R|_{G_M},\bar\mu)
      =(\bar R_0|_{G_M},\bar\mu_0)
\]
is potentially diagonalizably automorphic. Equality of multipliers
here is on $G_E$, the Galois group of the maximal totally real
subfield of $M$.

Now apply \cite[Theorem~4.2.1]{QBLGGT} over the imaginary CM
field $M$. The polarized pair $(R|_{G_M},\mu)$ is regular
algebraic and irreducible. Step 1 verifies potential
diagonalizability. The cyclotomic restriction of the reduction
is irreducible by the displayed image equality and
Proposition~\ref{prop:r13tetra}. The dimension parameter $d$
in that theorem is at most two, hence $7\ge2(d+1)$.
The preceding paragraph supplies the residual automorphy
hypothesis. We obtain automorphy of $(R|_{G_M},\mu)$.
A second application of \cite[Lemma~2.2.2]{QBLGGT} descends it
to $(R,\mu)$ over $E$.

\emph{Step 3. Weights and compatibility.}
For an algebraic weight $(a_1,a_2)$ in the convention of
\cite[Theorem~2.1.1(3)]{QBLGGT}, the Hodge--Tate numbers are
$\{a_2,a_1+1\}$. Thus the labelled algebraic weights here are
$(0,-1)$ and $(1,-2)$, with classical weights
$a_1-a_2+2=3,5$. The determinant has weight zero and equals
the original finite character $\mu$. Equivalently, the twist
$R(-2)$ has weights $\{1,3\}$ and $\{0,4\}$ and determinant
$\mu\epsilon_7^{-4}$. Twisting that pure weight-four
Galois normalization back by $(2)$ gives exactly $R$.

Take the system of this eigenform in the finite-determinant
normalization. At seven the character $\nu$ and the tensor
induction identity are supplied by
Corollary~\ref{cor:quarticcompatible}. The trace comparison
in Step 4 of Proposition~\ref{prop:qpotential}, starting at
seven, carries the identity to every coefficient place.
Thus a single eigenform suffices throughout.
\end{proof}

The argument identifies the projective residual field and proves
existence over $E$. It does not single out an eigenform of
minimal level. Indeed finite character twists of the rank-two
lift preserve the projective factors and can be compensated in
the tensor induction by a finite character over $\mathbb Q$.

\begin{corollary}[Automorphy of the quartic over the rational field]
\label{cor:r13quartic}
The normalized quartic system $V_\ell$ is attached to a regular
algebraic cuspidal automorphic representation of
$\mathrm{GL}_4(\mathbb A_{\mathbb Q})$.
\end{corollary}
\begin{proof}
\emph{Step 1. A cuspidal tensor product.}
Let $\pi$ correspond to $R$ in Proposition~\ref{prop:r13autom},
and write $\sigma$ for the conjugation of $E/\mathbb Q$.
With $|\ |$ denoting the idelic norm put
$\pi^u=\pi\otimes|\det|^{-1/2}$.
The central character of $\pi$ is the norm times the finite
character corresponding to $\det R$, as follows from
\cite[Theorem~2.1.1(2)]{QBLGGT} by taking determinants. Thus
$\pi^u$ is the unitary normalization, and at good finite places
its Satake parameters are the geometric Frobenius eigenvalues
of $R$. Denote by $\xi$ the finite Hecke character of $E$
corresponding to $\nu|_{G_E}$. Form
\[
              U=\bigl(\pi^u\boxtimes(\pi^u)^\sigma\bigr)
                    \otimes (\xi\circ\det).
\]
Neither factor has a nontrivial quadratic self-twist. Otherwise
comparison of Frobenius traces and Chebotarev would give such a
self-twist of the corresponding rank-two representation. An
intertwiner would be scalar on restriction to the kernel of the
twisting character by Schur's lemma. Indeed the projective image
is Zariski dense in $\mathrm{PGL}_2$ and remains so on every
finite-index subgroup by connectedness. A scalar cannot implement
a nontrivial self-twist. This excludes automorphic induction from
quadratic fields. Also, a character twist preserves the difference
of the two infinitesimal weights at each fixed real place, whereas
conjugation exchanges the differences two and four. Ramakrishnan's
tensor product and cuspidality criterion
\cite[Theorem~M]{Q13Ram} therefore make $U$ unitary cuspidal.

\emph{Step 2. The infinitesimal character.}
We spell out the deduction from the archimedean factor identity
in Theorem~M. At either real place the two unitary discrete-series
parameters have exponents $2$ and $4$ on the unit circle in
$\mathbb C^\times$. Their tensor product has exponent pairs
$\pm2$ and $\pm6$. Twisting by a sign has no effect on these
two-dimensional parameters. Thus the predicted factor at each
place is
\[
 \Gamma_{\mathbb C}(s+1)\Gamma_{\mathbb C}(s+3)
       =\prod_{j=1}^4\Gamma_{\mathbb R}(s+j).
\]
Here $\Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2)$, with $\pi$
in this formula the circle constant, and
$\Gamma_{\mathbb C}(s)=2(2\pi)^{-s}\Gamma(s)$.

To separate the two places in the global factor identity,
twist by a unitary Hecke character whose archimedean part is
$|x_1|^{it}|x_2|^{-it}$ with $t$ a sufficiently large integer
multiple of $\pi/\log(1+\sqrt2)$. This character is trivial on
units since $1+\sqrt2$ generates the units up to sign. Its
extension unramified at finite places is defined on principal
fractional ideals by the inverse value on a generator, which
suffices since the class number is one. Twisting one tensor
factor twists $U$ by the same character by strong multiplicity
one. The two lists of gamma shifts are now translated by $it$
and $-it$ and have disjoint imaginary parts for large $t$.
A product of real gamma factors determines its multiset of
shifts. Indeed, if $P(z)$ is its pole order at $s=-z$, the
multiplicity of the shift $z$ is $P(z)-P(z-2)$. This proves the
displayed identity at each real place separately. The same
argument applies after an additional sign twist at both real
places, obtained by pulling back an odd Dirichlet character
along the norm.

For clarity, a one-dimensional real Weil constituent
$\operatorname{sgn}^{\delta}|\ |^b$ contributes the shift
$b+\delta$, and a two-dimensional constituent induced from
$(z/|z|)^m|z|_{\mathbb C}^b$, $m>0$, contributes the two
shifts $b+m/2,b+m/2+1$, where $|z|_{\mathbb C}=|z|^2$.
A one-dimensional constituent would have both $b$ and $b+1$
among the positive shifts upon comparing the two sign twists.
Unitarity identifies the parameter with its conjugate dual, so
the constituent with exponent $-\overline b$ would also occur.
This is impossible. Thus the four shifts $1,2,3,4$ must pair
as $(1,2)$ and $(3,4)$. The two values $b+m/2$ are $1,3$.
By conjugate duality the two values $b-m/2$ are $-1,-3$.
This gives the infinitesimal character $\{3,1,-1,-3\}$.

\emph{Step 3. Normalization and descent.}
Put $\Pi_E=U\otimes|\det|^{3/2}$. Its infinitesimal character is
$(9/2,5/2,1/2,-3/2)$. Subtracting the half-sum
$(3/2,1/2,-1/2,-3/2)$ gives $(3,2,1,0)$, so it is regular
algebraic. The unramified parameters of $U$ are those of
$V_7|_{G_E}=\nu|_{G_E}\otimes R\otimes R^\sigma$.
Orthogonality and strong multiplicity one give $U^\vee\simeq U$.
Hence $\Pi_E\simeq\Pi_E^\vee\otimes|\det|^3$, and the
polarization character $|\ |^3$ has Galois multiplier
$\epsilon_7^{-3}\epsilon_7^3=1$. The normalization in
\cite[Theorem~2.1.1(2)]{QBLGGT} cancels the $3/2$ twist.
Comparison at good primes therefore gives
$r_{7,\iota}(\Pi_E)\simeq V_7|_{G_E}$.
This restriction is absolutely irreducible by
Corollary~\ref{cor:quarticcompatible}. Apply
\cite[Lemma~2.2.2]{QBLGGT} to $E/\mathbb Q$ and the pair
$(V_7,1)$. The resulting cuspidal representation over
$\mathbb Q$ gives $V_\ell$ at every coefficient prime by
compatibility of good Frobenius polynomials and Chebotarev.
\end{proof}

\section{The level-eight factors and the fifth power}\label{sec:modplus}

We now identify $t$ in \eqref{eq:threeheight}. The first prime-level
input gives the character sum exactly. A second one distinguishes
two possible traces by their residues modulo $p^3$.

\subsection{Removing the trace of the exact differences}
Continue with $n=4,6$ and $u=1$. For every $r\ge1$ one has
\begin{equation}\label{eq:trresidual}
 \operatorname{Tr}(M^r)=t_r .
\end{equation}
To see this, apply the identity
$\mathscr F_1^r=\rho\mathscr F_1^r+\Delta_1 Q\mathscr F_1^r$
to all monomials. The first summand has image in degrees below
$n-1$ and its trace is $\operatorname{Tr}(M^r)$, by reduction of
each intermediate iterate. The second has trace
$\operatorname{Tr}(Q\mathscr F_1^r\Delta_1)$.
For clarity, this last cyclic permutation is legitimate in the
monomial basis. The coefficient in row $i$ of $\mathscr F_1^r$
has valuation at least $i/2$, uniformly in the column, by
\eqref{eq:divided} applied at the last step. The rows of
$Q\mathscr F_1^r$ still tend uniformly to zero by \eqref{eq:loss},
since only degrees at least $i+n-1$ can contribute to row $i$
of the quotient. In the sum
$\sum_{i,j}(\Delta_1)_{ij}(Q\mathscr F_1^r)_{ji}$ the entries of
$\Delta_1$ are integral and $i\le j+n$. Modulo any fixed precision
only finitely many pairs survive. Reversing the order of summation
therefore gives the same value.

By \eqref{eq:telint}, $Q\mathscr F_1^r\Delta_1=Q\Delta_1 G^r=G^r$.
The map $G$ is triangular in the monomial basis, with diagonal
$p^{n+i}$ at degree $i$, since $L(0)=1$. Hence
$\operatorname{Tr}(G^r)=q^n/(1-q)$ for $q=p^r$.
Subtract this from Lemma~\ref{lem:gktrace} to obtain
\eqref{eq:trresidual}.

\subsection{From prime traces to the full polynomial}
Use the two level-eight newforms
\begin{align*}
 \sum_{j\ge1}a(j)Q^j&=\eta(2\tau)^4\eta(4\tau)^4,\\
 \sum_{j\ge1}b(j)Q^j&=\eta(2\tau)^{12}
       +32\eta(2\tau)^4\eta(8\tau)^8,\qquad Q=e^{2\pi i\tau}.
\end{align*}
Their weights are four and six and the characters are trivial.
The two expressions for the weight-six form in \cite[(1.4)]{OSZ}
identify it with the normalization in \cite{FOP}.
Write $\alpha,\beta$ for the roots of $Z^2-a(p)Z+p^3$ and
$\gamma,\delta$ for the roots of $Z^2-b(p)Z+p^5$.

\begin{proposition}\label{prop:evenpositive}
The eigenvalues of $M$ with multiplicities are
\[
 \begin{array}{c|l}
 4 & \alpha,\beta,p\\
 6 & \gamma,\delta,p\alpha,p\beta,\chi_{-1}(p)p^2 .
 \end{array}
\]
The trace $t$ on the plane of \eqref{eq:planemat} is $a(p)$
in dimension four and $b(p)$ in dimension six.
\end{proposition}
\begin{proof}
\emph{Step 1. Normalization at a prime.}
Let $G_n$ denote the Gaussian $ {}_nF_{n-1}(1)$ of
\cite[(1.3)]{FOP}. For even $n$, $t_1=-p^{n-1}G_n$.
In fact, writing $\phi=\phi_p$, one normalized Jacobi sum is
\[
 \binom{\phi\chi}{\chi}
 =\frac1p\sum_{x\ne0,1}\phi(x)\chi\big(x/(x-1)\big).
\]
In its $n$th power the character average imposes
$\prod x_i/(x_i-1)=1$. Substitution $y_i=1-1/x_i$
makes this $\prod y_i=1$, and $\phi(x_i)=\phi(1-y_i)$.
The prefactor $p/(p-1)$ of the character sum leaves precisely
$p^{1-n}$. The sign in \eqref{eq:kummertrace} is negative.
By \cite[(1.12) and Corollary~1.2]{FOP},
\[
 a(p)=-p^3G_4-p,\qquad
 b(p)=-p^5G_6+p^4G_4+(1-\phi(-1))p^2.
\]
Eliminating $G_4$ yields $t_1=a(p)+p$ and
$t_1=b(p)+pa(p)+\chi_{-1}(p)p^2$ in the two dimensions.

\emph{Step 2. Traces at every power.}
Lemma~\ref{lem:kummercmp} supplies a virtual representation over
$\mathbb Q_2$ for the left side, unramified at each odd prime.
For the right side use the two modular representations in the
geometric convention of Section~\ref{sec:modulartrace}. Take
their direct sums with the indicated powers of $\mathbb Q_2(-1)$
and quadratic character. In dimension six this gives the weight-six
representation, the weight-four representation tensored with
$\mathbb Q_2(-1)$, and $\chi_{-1}\otimes\mathbb Q_2(-2)$.
Their traces agree at all odd primes by Step~1. By Chebotarev
density and continuity the characters agree on the whole Galois
group, including every power of each geometric Frobenius.
This uses equality of characters and works for a virtual representation
by subtraction. Thus \eqref{eq:trresidual} gives all power sums of
the displayed lists. The identities are algebraic, so they may be
read in $\overline{\mathbb Q}_p$. Newton's identities determine
the characteristic polynomial, since the lengths are $n-1$.

\emph{Step 3. Selecting the factor.}
The two roots on the invariant plane have product $p^{n-1}$.
By Deligne's bound \cite{WeilI}, the two modular roots of weight
$k$ have absolute value $p^{(k-1)/2}$ under every complex embedding.
The extra one-dimensional term in either row has smaller absolute
value, so cannot be on the plane. In dimension four this proves
$t=a(p)$. In dimension six the partner of a chosen eigenvalue
$\xi$ must be $p^5/\xi$. Hence $t=b(p)$ or $pa(p)$, even when
roots of the two factors coincide.

To decide between them, \eqref{eq:trfirst} and
\cite[Theorem~1.1]{OSZ} imply
$t\equiv\mathcal T_p(1)\equiv b(p)\bmod p^3$. If $p\ge17$,
\[
 |b(p)-pa(p)|\le4p^{5/2}<p^3 .
\]
Both traces are integers. They therefore coincide whenever the
second alternative is possible. For the remaining primes the
coefficients are
\[
\begin{array}{c|rrrrr}
 p&3&5&7&11&13\\\hline
 a(p)&-4&-2&24&-44&22\\
 b(p)&20&-74&-24&124&478\\
 (b(p)-pa(p))\bmod p^3&5&61&151&608&192
\end{array}
\]
obtained by multiplying the displayed eta products through degree
thirteen. Thus the second alternative never changes the answer.
\end{proof}

For $n=4$, the prime-level specialization of \eqref{eq:trfirst} recovers
Kilbourn's theorem~\cite[Theorem~1]{Kilbourn19}. In fact
$w_j^4=2^{-8j}\binom{2j}{j}^4$, and the preceding proposition gives
$t=a(p)$, so the modulus is $p^3$ with exactly his normalization.

For $n=6$, combining \eqref{eq:trfirst} with the proposition gives, for every
odd prime including nonordinary primes,
\[
 \boxed{\quad\sum_{j=0}^{p-1}
   \left(\frac{\binom{2j}{j}}{4^j}\right)^6
      \equiv b(p)\pmod{p^5}.\quad}
\]
Shvets~\cite{ShvetsM19} also reports this same prime-level
congruence for every odd prime, by a comparison of two character
sums. We make no priority claim for the displayed formula. The
argument here identifies the trace on an invariant plane and
keeps track of the two successive boundary errors at every
height and multiplier.
This is the conjecture of Mortenson recorded in the remark following
\cite[Theorem~1.4]{FOP}, which invokes their Theorem~1.3, after \cite[Theorem~1.1]{OSZ} and
in \cite[(4)]{Long}. Equation~\eqref{eq:threeheight} supplies
a higher-level relation without assuming ordinarity.
The ordinary congruences at $m=1$ give the exponents three and
five of the Hodge-gap prediction of Roberts and Rodriguez-Villegas
as formulated in \cite[Conjecture~1]{Long}
for these level-eight examples. Concretely, for $m=1$,
$T_0=1$ and $T_r\equiv f_p(1)T_{r-1}\bmod p$ give
$T_r\equiv f_p(1)^r\bmod p$ by induction. All denominators
$T_{r-1}$ are therefore units. Dividing the stronger congruence
by $T_{r-1}$ gives exactly the predicted form
$T_r/T_{r-1}\equiv f_p(1)\bmod p^{(n-1)r}$. This proves the
arithmetic statement in the indicated cases. We do not infer
a general motivic splitting criterion from Hodge numbers.

\subsection{The odd part and a linear weight}

The complementary spaces yield weighted congruences with the same
method. The fourth-power sum is related to the $(\mathrm C.3)$
family discussed after \cite[(3.37)]{GZ}. We give the argument
to exhibit the relation with the sixth-power sum.

\begin{corollary}\label{cor:weighted46}
Let $p\ge5$, $m\ge1$, and take $N_r=mp^r$, or
$N_r=(mp^r+1)/2$ if $m$ is odd. Put
\[
 W_r^{(n)}=\sum_{0\le j<N_r}(4j+1)w_j^n.
\]
Then for every $r\ge1$,
\[
 W_r^{(4)}\equiv pW_{r-1}^{(4)}\pmod{p^{4r}}.
\]
For every $r\ge0$,
\[
 W_{r+2}^{(6)}-p a(p) W_{r+1}^{(6)}+p^5 W_r^{(6)}
       \equiv0\pmod{p^{6r+8}} .
\]
If $p\nmid a(p)$, let $\lambda_4$ be the unit root of
$Z^2-a(p)Z+p^3$. Then
$W_r^{(6)}\equiv p\lambda_4 W_{r-1}^{(6)}\pmod{p^{4r}}$
for $r\ge1$.
\end{corollary}
\begin{proof}
Use $V=4X$. For $n=4$ the odd part is one-dimensional, with
$MV=pV$ by Proposition~\ref{prop:evenpositive}. For $n=6$
the odd part has basis $V,V^3$ and determinant $p^5$ by its
alternating tensor $X^3Y-XY^3$. Removing the two eigenvalues
of the even plane leaves $p\alpha,p\beta,\chi_{-1}(p)p^2$.
The last eigenvalue is excluded by absolute value, so the odd
trace is $p a(p)$.

For the tests $V$ at $n=4,6$ and $V^3$ at $n=6$ the image under
$S_1$ is a multiple of $V$ modulo $p^4$. Indeed the Taylor expansion
modulo $p^4$ has degree at most three. At $p\ge7$, compare the cubic
term with \eqref{eq:residue} for $m=4$, $l=0$, multiplying its
rational function by $(4t+1)^j$ with $j=1$ or $3$.
The degree at infinity is at most $(n-8)h-4+j\le-2$.
As in the quadratic argument, the coefficient after division by
$p^3$ needs only the common deformation modulo $p$, since the
translations by $p/4$ disappear. The residue sum kills the cubic.
At $p=5$ use $\mathscr F_1$ in place of $S_1$ modulo $625$.
At $x=0,1,2,3,4$ the three tests in the order $(4,1),(6,1),(6,3)$
give the rows
\[
 \begin{pmatrix}
 5&25&45&65&85\\615&575&535&495&455\\590&450&310&170&30
 \end{pmatrix}\pmod{625},
\]
by summing $(4(5x+d)+1)^j(w_{5x+d}/w_x)^n$ for $0\le d<5$.
Each row is a multiple of $4x+1$. Four values suffice by
the unit Vandermonde determinant.

Reduction preserves this bound and the quotient is divisible by
$p^4$. To check the loss in \eqref{eq:loss}, at degree three
for $n=4$ the divisor is two. For odd $i\ge5$ the same estimate
as in Lemma~\ref{lem:planebounds} gives $B_n(i)\ge4$.
For $i=5$ the minimum is at least four and the divisor is
$4$ or $3$. For $i\ge7$ use $5i/8-\log_5 i$ and integrality
from $i=9$ on, and at $i=7$ use
$\min_{k\ge7}(k-v_p(k!))\ge6$ with at most one lost power.
Thus the cubic row and both boundary corrections in the sixth
power have valuation at least four.

For the half-length option write $K=(mp^r-1)/2$.
The sum for $N_{r+1}$ omits from the $K$th block only digits
greater than $h$. Their common factor
$p^n(K+1/2)^n$ has valuation at least $n(r+1)$.
The boundary from $\Delta_1$ at $K+1$ contains
$((K+1)w_{K+1})^n=((K+1/2)w_K)^n$,
of valuation at least $nr$. The full-length and half-length
errors therefore both have valuation at least $nr+4$.
The one-dimensional formula follows at once. In dimension six
the elimination in \eqref{eq:threeheight} now gives $6r+8$.
For a unit $a(p)$ the roots of this last recursion are
$p\lambda_4$ and $p^4/\lambda_4$. At height one the difference
from multiplication by $p\lambda_4$ vanishes modulo $p^4$,
because the cubic row and $p a(p)-p\lambda_4$ do.
At each subsequent step the second root contributes four powers
and $6r+8\ge4(r+2)$. This proves the assertion.
\end{proof}

The half-length argument works also for the unweighted
Theorem~\ref{th:full} in dimensions four and six at $p\ge7$.
Indeed the omitted terms have valuation $n(r+1)$ or greater
and the two quotients in Lemma~\ref{lem:planebounds} are then
divisible by $p^n$. All boundary estimates and the induction
therefore remain valid. The same argument at the negative sign
in dimension three works at every odd prime, since the character
does not affect the boundary valuations.

\subsection{The positive sign in general and a separation of slopes}
\label{sec:posall}

Several predictions surrounding \cite[Conjectures~1.3--1.4 and
\S4]{BD} concern the Euler factors themselves. We give the positive
sign calculation, including the general even-degree factorization
suggested on p.~954 of that paper. We use the determinant convention
$\det(1-TF)$ for a geometric Frobenius $F$. A slope is the valuation
of an eigenvalue. In particular a unit root in this discussion is a
reciprocal zero of the determinant polynomial. At a singular parameter
one must also specify which boundary summand has been removed.

\smallskip\noindent\textbf{Two and three parameters.}
For $n=2$, $u=1$, substituting $x_2=1/x_1$ shows directly that
\[
 t_r=-\sum_{x\ne0,1}\phi_q(-(1-x)^2/x)
     =\phi_q(-1)=\chi_{-1}(p)^r .
\]
Thus Lemma~\ref{lem:unitgk} gives $f_p(1)=\chi_{-1}(p)$.
For odd $n\ge3$ at $u=1$ the additional exceptional divisor over
$(1,\ldots,1)$ in Lemma~\ref{lem:kummercmp} has odd order $n$.
Every boundary component before the auxiliary blowups therefore
has odd order. The same local acyclicity and affine vanishing
argument gives concentration in degree $n-1$. Inclusion-exclusion
now includes the intersection of all $n$ walls, hence
\[
 \chi_c(U)=n(-1)^{n-1}+(-1)^n=(-1)^{n-1}(n-1).
\]
For $n=3$ this yields a representation of dimension two. At the
twelve primes of Proposition~\ref{prop:modpieces}, its traces are
\[
 -6,\ 0,\ 0,\ 10,\ -30,\ 0,\ 0,\ 0,\ -110,\ 210,\ -510,\ -350 .
\]
Indeed in the ordinary cyclic convolution there, take the constant
coefficient because the product of the coordinates is now $1$.
Multiplication of the series $Q\prod_{j\ge1}(1-Q^{4j})^6$
through $Q^{337}$ gives the same coefficients at those primes.
The finite computations are in \texttt{positive\_factors.py}.
Padding both sides by one trivial character and using the same
Greni\'e criterion proves equality of semisimplifications with
$\rho_B$ for $B=\eta_4^6$ of Lemma~\ref{lem:twforms}.
Consequently the ordinary $f_p(1)$ is the unit root of
\[
 Z^2-b_pZ+\chi_{-1}(p)p^2 .
\]
Here $b_p$ denotes the weight-three coefficient, distinct from
the weight-six coefficient $b(p)$. At these ordinary primes
$p\equiv1\bmod4$ by Corollary~1.2\,\cite{P02}, so the constant term
is $p^2$. This proves the unnumbered predictions for $n=2,3$.
Proposition~\ref{prop:evenpositive} supplies the ones for $n=4,6$.

\begin{proposition}[Even degrees at the positive sign]\label{prop:possplit}
For every even $n\ge4$, $u=1$ and odd $p$ put
$\varepsilon=(-1)^{n/2}$ and
$\theta_p=\chi_{-1}(p)^{n/2}p^{n/2-1}$. Then
\begin{align*}
 \exp\left(-\sum_{r\ge1}t_r T^r/r\right)
    &=(1-\theta_pT)\,U_p(T)V_p(T),\\
 \deg U_p&=(n-3-\varepsilon)/2,\qquad
 \deg V_p=(n-1+\varepsilon)/2 .
\end{align*}
Both factors have integer coefficients and constant term one.
Write $\tau_U,\tau_V$ for their traces, i.e. the negatives of their
linear coefficients. Then
\[
 \tau_V\equiv\mathcal T_p(1)\pmod{p^2}.
\]
When $\mathcal T_p(1)$ is a
unit, $V_p$ carries the sole unit eigenvalue $f_p(1)$. In this
case a slope one occurs in $U_pV_p$ if and only if $v_p(\tau_U)=1$.
When it occurs, it belongs to $U_p$, has multiplicity one, and
all slopes other than zero and one are at least two.
\end{proposition}

\begin{proof}
\emph{Step 1. Filling in the exceptional divisor.}
In the compactification of Lemma~\ref{lem:kummercmp} retain the
open exceptional divisor $E^\circ$ above the point of simultaneous
equality. Omit all other boundary components. The resulting space
$Y$ is affine. To see this, set $t_0=t_n=1$, $y=t_1-1$ and
$d_i=(t_i-t_{i-1})/y$ on the complement of the exceptional locus.
The directions with $d_1=0$ in homogeneous coordinates are omitted
by the first difference wall. We thus have a single blowup chart,
\[
 d_1=1,\qquad\sum_{i=1}^n d_i=0,\qquad
 t_j=1+y\sum_{i=1}^j d_i .
\]
All $d_i$ and all $t_j$ must be nonzero. These are principal
open conditions on an affine space, and $y=0$ cuts out $E^\circ$.
The cover on $Y$ is given by
\[
 (v/y^{n/2})^2=\prod_i d_i/\prod_{j=0}^{n-1}t_j ,
\]
since $n$ is even. This extends the local system across $E^\circ$.
Every component still omitted has odd order. The local acyclicity
and affine argument of Lemma~\ref{lem:kummercmp} applies to $Y$.
On $E^\circ$ we have the complement of the $n$ coordinate walls
in $\{\sum d_i=0\}\subset\mathbb P^{n-1}$. These walls are in
general position and have odd order. Thus there is again concentration
in the middle degree. Its ordinary Euler characteristic with compact
supports is
\[
 \sum_{j=0}^{n-2}(-1)^j\binom nj(n-1-j)=(-1)^{n-2},
\]
by extending the sum through $n$ and then removing its last term.
Since $\chi_c(Y)=\chi_c(U)+\chi_c(E^\circ)$, the middle cohomologies
with the indicated local system have dimensions $n-2$ on $Y$
and $1$ on $E^\circ$. The localization sequence gives
\[
 0\longrightarrow H_c^{n-2}(E^\circ,\mathcal L)
 \longrightarrow H_c^{n-1}(U,\mathcal L)
 \longrightarrow H_c^{n-1}(Y,\mathcal L)\longrightarrow0,
\]
with vanishing in the other degrees for $U$. These constructions
commute with specialization at odd primes by the relative crossings
and double cover argument already given.

\emph{Step 2. The boundary eigenvalue.}
For a nontrivial additive character $\psi$ of $\mathbb F_q$ put
$g=\sum_z\phi_q(z)\psi(z)$. The projective sum on $E^\circ$ is
\[
 \frac{1}{q(q-1)}\sum_{a\in\mathbb F_q}
          \left(\sum_z\phi_q(z)\psi(az)\right)^n
       =\frac{g^n}{q}=\phi_q(-1)^{n/2}q^{n/2-1}.
\]
Indeed the constraint $\sum d_i=0$ accounts for $1/q$.
Each projective orbit has $q-1$ points with equal sign. The term
$a=0$ is zero and each $a\ne0$ contributes $g^n$, since the
factor $\phi_q(a)^n$ is one. Finally $g^2=\phi_q(-1)q$.
The degree $n-2$ is even, giving $\theta_p^r$ for the trace.

\emph{Step 3. Inversion and the degrees.}
On $U$ the involution $I$ again leaves $v$ unchanged. In the
chart of Step 1 it sends $t_j$ to $t_j^{-1}$, sends $y$ to
$-y/(1+y)$ and sends $d_i$ to $(1+y)d_i/(t_it_{i-1})$.
It fixes the exceptional base pointwise and acts on its local
system by $\varepsilon$. Its alternating trace on $U$ is one by
the fixed-point calculation with all $x_i=-1$. Since the middle
degree $n-1$ is odd, the ordinary trace of $I$ on the middle
cohomology of $Y$ is $-1-\varepsilon$ after removing the exceptional
line. Write $U_p,V_p$ for the polynomials of its positive and
negative eigenspaces, respectively. Their dimensions follow by
taking the half-sum and half-difference with the dimension $n-2$.

For each $r$, the trace $t'_r$ with inversion inserted is obtained
as in Proposition~\ref{prop:modpieces}, now with product constraint
one and the global sign $(-1)^{n-1}=-1$. The individual traces
of the two summands on $Y$ are
\[
 \frac{t_r+t'_r}{2}-\frac{1+\varepsilon}{2}\theta_p^r,\qquad
 \frac{t_r-t'_r}{2}-\frac{1-\varepsilon}{2}\theta_p^r .
\]
They are rational numbers. Newton's identities give rational
coefficients of the two polynomials. The eigenvalues are algebraic
integers, since all are eigenvalues on compactly supported
cohomology of the original open double cover by the exact sequence.
Here we use integrality for varieties over finite fields, equivalently
the usual integrality for the smooth proper strata of the compactification
and its alternating resolution. Hence both polynomials lie in
$\mathbb Z[T]$. This also checks the exceptional character in the
determinant convention used here.

\emph{Step 4. The two traces to second order.}
We calculate $(t_1-t'_1)/2$. Put $h=(p-1)/2$, $D=ph$ and
\[
 R_L(a)=\sum_{\substack{0\le j\le D\\j\equiv a\bmod L}}
                       (-1)^j\binom Dj .
\]
Lift the cyclic groups of orders $p-1$ and $p+1$ by roots of unity
in the unramified quadratic extension. In either group the product
$P=\prod(1-x_i)$ with $\prod x_i=1$ is fixed by Frobenius,
since inversion preserves it in even dimension. Its $D$th power
reduces modulo $p^2$ to the quadratic character of its reduction.
Indeed a unit is a Teichm\"uller unit times $1+pz$, and $D=ph$
kills the latter factor modulo $p^2$. The nonunits give zero.
Summing the character expansion and using orthogonality gives
\[
 t_1\equiv-(p-1)^{n-1}\sum_{a\bmod p-1}R_{p-1}(a)^n,\qquad
 t'_1\equiv-(p+1)^{n-1}\sum_{a\bmod p+1}R_{p+1}(a)^n
 \pmod{p^2}.
\]
In fact, after eliminating the last coordinate, all exponents
must agree modulo the group order.

Put $A_a=(-1)^a\binom ha$ and $c_i=(-1)^i\binom{h-1}i$.
At indices $j=pi$ one has $(-1)^j\binom Dj\equiv A_i\bmod p^2$.
This follows by cancelling the multiples of $p$ in the binomial
product and pairing the remaining denominators in complete blocks
modulo $p$. More explicitly, the quotient by $\binom hi$ is
$\prod_{1\le j\le pi,\ p\nmid j}(1+p(h-i)/j)$, whose linear
sum vanishes modulo $p^2$. At $j=pi+d$, $1\le d<p$, use
$\binom Dj=(D/j)\binom{D-1}{j-1}$ and Lucas' congruence to obtain
\[
 (-1)^j\binom Dj\equiv -ph\,c_i/d\pmod{p^2}.
\]
The only classes contributing to the two traces are therefore
$a$ and $-a$, respectively, with $0\le a\le h$.
Write the two residues as $A_a-ph B_a^-$ and $A_a-ph B_a^+$.
For the first sum the new digit satisfies $d\equiv a-i\bmod p-1$,
so its inverse modulo $p$ is $1/(a-i)$ if $i<a$ and
$-1/(i-a+1)$ if $i\ge a$. In the second it satisfies
$d\equiv i-a\bmod p+1$. This gives $1/(i-a)$ if $i>a$,
$-1/(a-i-1)$ if $i<a-1$, with no term for $i=a,a-1$.
Define $F(j)=\sum_{0\le i<j}c_i/(j-i)$, taking $c_i=0$ outside
$[0,h-1]$ and an empty sum to be zero. Reversing the index in
the two right-hand tails by $c_{h-1-i}=(-1)^{h-1}c_i$ gives
\begin{align*}
 B_a^-+B_a^+
 &\equiv F(a)-F(a-1)+(-1)^h(F(h-a)-F(h-a-1))\\
 &\equiv A_a(H_{h-a}+H_a-2H_h)\pmod p ,
 \qquad H_j=\sum_{i=1}^j1/i .
\end{align*}
For the last line, $F(j)-F(j-1)$ is the coefficient of $z^j$ in
$-(1-z)^h\log(1-z)$. Differentiating the coefficient of
$(1-z)^x$ at $x=h$ gives $A_j(H_{h-j}-H_h)$ with this minus sign.
Indeed summing the left portions of the two digit ranges
gives $F(a)$ and $-F(a-1)$, while the reversed right portions
give $(-1)^h F(h-a)$ and $-(-1)^hF(h-a-1)$.
The two outer powers $(1\mp p)^{n-1}$ have opposite linear terms,
which cancel in the average. We conclude
\[
 \frac{t_1-t'_1}{2}
 \equiv \sum_{a=0}^h A_a^n
  \left(1-\frac{nph}{2}(H_{h-a}+H_a-2H_h)\right)\pmod{p^2}.
\]
Since $h\equiv-1/2\bmod p$ and $A_{h-a}^n=A_a^n$, this equals
$\sum_a A_a^n(1-(np/2)(H_h-H_{h-a}))$. But
\[
 w_a=(-1)^a\binom{h-p/2}{a}
 \equiv A_a\left(1-\frac p2(H_h-H_{h-a})\right)\pmod{p^2}
\]
and indices above $h$ vanish after taking the $n$th power.
The exceptional subtraction for the negative summand is zero when
$n=4$ and divisible by $p^2$ for $n\ge6$. This proves the trace
congruence for $V_p$.

\emph{Step 5. The slope test.}
By Lemma~\ref{lem:unitgk} there is just one unit at an ordinary
prime. It belongs to $V_p$ by the trace congruence and is $f_p(1)$.
The sum of the other eigenvalues in $V_p$ is zero modulo $p^2$
by Theorem~\ref{th:signs}.

We record a lower bound on the sums of the smallest slopes.
Truncate the matrix of $\mathscr F_1$ to the first $D'$ monomials.
By \eqref{eq:divided} the first two rows have valuations at least
zero and one. Every higher row has valuation at least two,
since $j-v_p(j!)\ge2$ for $j\ge2$ and $p$ odd. The expansion of
$H(px+d)$ preserves these bounds. A principal minor of size $k\ge2$
therefore has valuation at least $2k-3$. For every fixed power the
traces of these finite matrices converge to the full trace by
the uniform row decay in Lemma~\ref{lem:unitgk}. Applying Newton's
identities one coefficient at a time, their determinant polynomials
converge to
\[
 U_p(T)V_p(T)(1-\theta_pT)
           \prod_{j\ge0}(1-p^{n+j}T)
\]
by Lemma~\ref{lem:gktrace}. The coefficient bound $2k-3$ persists
under division by the final product and the exceptional line.
For the final product each coefficient of degree $i$ in its
reciprocal is divisible by $p^{ni}$. For the line the same argument
works when $n\ge6$, with $p^{2i}$. At $n=4$ it is simpler to keep
the line and apply the slope bound before removing it.

The lower convex polygon with ordinates $0,0,1,3,5,\ldots$ is
therefore a lower bound for the Newton polygon, including the line
at $n=4$. With one slope zero, every other slope is at least one.
Two slopes equal to one would contradict the ordinate three at
abscissa three. If a slope one occurs, every remaining slope is
at least two by the same bound. The slope one cannot lie in $V_p$
because its contribution to the trace after subtracting $f_p(1)$
could not cancel modulo $p^2$. Thus in the reduced product it
occurs exactly when $v_p(\tau_U)=1$. If $n=4$ the extra line already
has slope one and $U_p$ has degree zero, in agreement with this test.
\end{proof}

The degree prediction in \cite[\S4, p.~954]{BD} follows without
ordinarity. A slope-one assertion requires a separate condition.
For example, at $n=6$, $p=11$ one has $a(11)=-44$ and $b(11)=124$.
The quadratics of Proposition~\ref{prop:evenpositive} have trace
valuations $2,0$ and both determinants have valuation five.
Their slopes are $2,3$ and $0,5$, respectively. The first sum is
a unit and there is no slope one. This observation respects the
explicit condition on $a(p)$ in the six-parameter example of
\cite{BD}. It rules out extending the slope-one assertion to every
prime where just the first sum is a unit. The criterion above
does not assert that the next slope of $V_p$ is always exactly two.

\section{The weighted sums in Swisher's first three families}
\label{sec:swabc}

For a fixed $m\ge1$ use either $N_r=mp^r$ or, for odd $m$,
$N_r=(mp^r+1)/2$. Define
\[
 A_r=\sum_{j=0}^{N_r-1}(-1)^j(4j+1)w_j^5,\quad
 B_r=\sum_{j=0}^{N_r-1}(-1)^j(4j+1)w_j^3,\quad
 C_r=\sum_{j=0}^{N_r-1}(4j+1)w_j^4.
\]
The half-length choice with $m=1$ has last index $(p^r-1)/2$.
It is the convention in \cite[\S7, (A.3)--(C.3)]{Swisher}.
Guo and Zudilin \cite[(3.10)--(3.11)]{GZ} prove the strengthened
(B.3) for the two lengths at $m=1$. We use only its first height
to specify the sign. Guo \cite{GuoC} and \cite[after (3.37)]{GZ}
give the $3r$ exponent for (C.3). For (A.3) see also
\cite[(4.1)]{GZ} on the split branch. Our argument concerns
the classical series.

\begin{proposition}\label{prop:swabc}
At every odd prime, for $r\ge1$,
\[
 B_r\equiv \chi_{-1}(p)p B_{r-1}\pmod{p^{3r}}.
\]
When $p\equiv1\bmod4$ one has
\[
 A_r\equiv -p\,\Gamma_p(1/4)^4 A_{r-1}\pmod{p^{5r}}
 \qquad(r\ge1).
\]
When $p\equiv3\bmod4$ one has
\[
 A_1\equiv0\pmod{p^3},\qquad
 A_r\equiv p^4 A_{r-2}\pmod{p^{5r-2}}\qquad(r\ge2).
\]
At $p\ge5$ one has $C_r\equiv p C_{r-1}\pmod{p^{4r}}$ for $r\ge1$.
\end{proposition}
\begin{proof}
The assertion about $C_r$ is Corollary~\ref{cor:weighted46}.
The lower bound on $p$ matters. At $p=3$, $m=1$ and half length,
$C_1-3C_0=1+5/16-3=-27/16$ has valuation three.

\smallskip\noindent\emph{Step 1. Linear and cubic tests.}
Take $z=-1$, $V=4x+1$ and, in dimension five, $P=V^3+V$.
The odd spaces have bases $V$ and $(V,P)$, respectively.
In fact $M$ preserves parity since the reflection sign is positive
in these odd dimensions at $z=-1$. In centred coordinates
$X=x+1/4$, $Y=y+1/4$, the odd-odd part of $K_{-1}$ in dimension
three is $-2XY$. In dimension five it is
\[
 -2X^3Y-2XY^3-XY/4=-(P\otimes V+V\otimes P)/128 .
\]
The first identity and \eqref{eq:polarfinite} yield $MV=\nu V$
with $\nu^2=p^2$ for three parameters. For five, write
\[
 MV=aV+bP,\qquad MP=cV+dP .
\]
The second tensor identity gives $ac=bd=0$ and $ad+bc=p^4$,
so again the alternatives are diagonal and antidiagonal.

We need column bounds before using the tensor. For the tests
$V$ at three parameters and $V,V^3$ at five, all coefficients
of $\mathscr F_{-1}H$ in degrees at least $n$ have valuation at
least $n$. The linear coefficient has valuation at least one
and the cubic coefficient at least three in dimension five.
For $p>n$ this follows from \eqref{eq:divided}, since
$j-v_p(j!)\ge n$ for $j\ge n$ and $p>n$.
Indeed at $j=n$ the factorial is a unit and for $j\ge n+1$
one has $j-v_p(j!)\ge j-(j-1)/(p-1)\ge n$.
For the smaller primes the coefficients of degrees zero through
$n-1$ in the variable $x$, reduced modulo $p^n$, are
\[
\begin{array}{ccc|rrrrr}
 n&p&H&0&1&2&3&4\\\hline
 3&3&V&24&15&0&&\\
 5&3&V&54&189&81&27&0\\
 5&3&V^3&111&228&162&216&0\\
 5&5&V&2595&1005&0&0&0\\
 5&5&V^3&1530&745&2125&750&0
\end{array}
\]
In each row, degrees $n$ through $2n-1$ vanish modulo $p^n$.
To reproduce these entries set
\[
 f(i)=\sum_{d=0}^{p-1}(-1)^d(w_{pi+d}/w_i)^n H(pi+d).
\]
Compute the polynomial
$\sum_{j=0}^{2n-1}\binom{x}{j}\sum_{i=0}^j(-1)^{j-i}\binom ji f(i)$
over the rationals before reducing. This is interpolation at the
first $2n$ nonnegative integers. The omitted tail is a multiple
of $p^n$ by \eqref{eq:divided}. Its interpolant is also a
multiple of $p^n$, since each monomial is replaced by its remainder
modulo the monic integer polynomial $\prod_{i=0}^{2n-1}(x-i)$.
This proves the coefficient check without dividing an unknown error
by a factorial. See \texttt{swisher.py}.

Division by $\Delta_{-1}$ uses only the unit $-2$ as a leading
coefficient. Thus $Q\mathscr F_{-1}H$ is divisible by $p^n$ and
the stated low-degree bounds persist in the remainder. In dimension
five the quartic coefficient is zero by oddness. Passing from $x$
to $V$ divides by powers of four, so $a,c\in p\Zp$ and
$b,d\in p^3\Zp$. In the diagonal case this forces $v_p(a)=1$,
$v_p(d)=3$. In the antidiagonal case it forces $v_p(c)=1$,
$v_p(b)=3$.

\smallskip\noindent\emph{Step 2. The eigenvalue of valuation one.}
For five parameters the power trace identity
\eqref{eq:trresidual} holds also at $z=-1$. Its proof is unchanged
except that $\rho$ now has degree cutoff $n$ and $Q$ has no
division loss. Indeed \eqref{eq:telint} has the same triangular
$G$, and its diagonal still contributes $q^n/(1-q)$.
Thus Newton's identities and Proposition~\ref{prop:modpieces}
give the full spectrum of $M$. In $W^+$ the eigenvalues are
$\chi_2(p)$ times $\alpha^2,\alpha\beta,\beta^2$, where
$\alpha,\beta$ are the roots attached to $G$ of \eqref{eq:twform}.
Their valuations are all even. To see this, $\delta_p^*$ belongs
to $\mathbb Z[\sqrt{-2}]$, unramified at odd $p$. Its valuation
is therefore either zero or at least one. Since $\alpha\beta$
has valuation two, their two valuations are $0,2$ or $1,1$.
In either case $W^+$ contributes no eigenvalue of valuation one.

The two remaining eigenvalues are $p$ times the roots for
$B=\eta_4^6$. For $p\equiv3\bmod4$ its coefficient is zero
because all exponents are $1\bmod4$. The two roots then have
valuation one, and after multiplication by $p$ both have
valuation two. A diagonal odd block would give an eigenvalue of
valuation one and is impossible. For $p\equiv1\bmod4$ write
$p=x^2+y^2$ with $x$ odd. The CM coefficient formula recalled in
\cite[discussion after Conjecture~1.3]{BD} gives $b_p=2(x^2-y^2)$,
a unit as $b_p\equiv4x^2\bmod p$.

To exclude the antidiagonal case at such a split prime, we use
the first weighted sum. With $m=1$ and half length, the first
level of (A.3) gives
$A_1\equiv-p\Gamma_p(1/4)^4\bmod p^2$ by
\cite[Theorem~1.5 and (44)]{Swisher} for $p>5$.
Only the valuation one is needed. At $p=5$ the same valuation
follows from $A_1=1-5/32+9(3/8)^5\equiv20\bmod25$.
In the antidiagonal case $MV=bP$ with $p^3\mid b$, which
would give $p^3\mid A_1$ by the error bound in Step 3 below.
Hence the odd block is diagonal and $a$ must be the unique
eigenvalue of valuation one of the full matrix.

For the exact normalization take the quartic character
$\psi=\omega^{-(p-1)/4}$ and $J=J(\psi,\psi)$.
Gross--Koblitz gives
\[
 J=-\Gamma_p(1/4)^2/\Gamma_p(1/2),\qquad
 J^2=-\Gamma_p(1/4)^4,
\]
since $\Gamma_p(1/2)^2=-1$ for $p\equiv1\bmod4$.
The Jacobi sum belongs to $\mathbb Z[i]$ and has norm $p$ by the
Gauss sum quotient. Its real part is odd and its imaginary part
even, since pairing $t$ with $1-t$ in the defining sum leaves
only $\psi(1/2)^2=\pm1$ unpaired. Unique factorization in
$\mathbb Z[i]$ gives $J^2+\overline J^2=2(x^2-y^2)=b_p$,
where the bar is complex conjugation. The product of these
two squares is $p^2$. Since $J$ is a $p$-adic unit by the gamma
formula, we obtain $a=pJ^2$.

\smallskip\noindent\emph{Step 3. Endpoints and induction.}
In dimension $n=3,5$ the quotient in Step 1 is a multiple of
$p^n$. For full length its contribution in \eqref{eq:telmom}
is divisible by $p^{n(r+1)}$ at the step $r$ to $r+1$.
For half length put $K=(mp^r-1)/2$. The omitted digits lie in
the last block and contain $p^n(K+1/2)^n$. The boundary
$(K+1)w_{K+1}=(K+1/2)w_K$ is divisible by $p^r$, so the same
precision follows for both errors. This argument uses only the
column estimates and is independent of the eigenvalue identification.

For three parameters we obtain $B_{r+1}\equiv\nu B_r\bmod p^{3r+3}$.
At $m=1$ and half length the first level of \cite[(3.10)]{GZ}
forces $\nu=\chi_{-1}(p)p$, since $p$ and $-p$ differ modulo
$p^2$. Applying the one-step relation twice gives the modulus
$p^{3r-2}$ for the jump from $r-2$ to $r$ in (B.3).
For five parameters at a split prime Step 2 gives the desired
one-step congruence. At an inert prime write $D_r=\mathcal D_{N_r}(P)$
at the negative sign and $n=5$. We have
\[
 A_{r+1}=bD_r+O(p^{5r+5}),\qquad
 D_{r+1}=cA_r+O(p^{5r+5}).
\]
The first relation gives $p^3\mid A_1$. Substitution at the next
height gives
\[
 A_{r+2}=bcA_r+O(p^{5r+5+3})+O(p^{5r+10})
        =p^4 A_r+O(p^{5r+8}).
\]
Replacing $r$ by $r-2$ gives the stated exponent.
\end{proof}

\subsection{The exact ternary exception to the fourth-power step}
\label{sec:ternC}

The apparent loss of one digit for (C.3) at three comes from the
first coefficient of a quotient, including at higher heights.
With $C_r$ as above we can compute the entire loss or gain as
a function of the multiplier.

\begin{proposition}\label{prop:ternC}
Let $p=3$ and $r\ge1$. For full length take $m\ge1$ and set $L=m$.
For half length take $m\ge1$ odd and set $L=(m-1)/2$. Then
\[
 \boxed{\quad v_3(C_r-3C_{r-1})=4r-1+4v_3(mw_L).\quad}
\]
In particular both lengths give $4r-1$ at $m=1$. For a given
multiplier the modulus $3^{4r}$ is attained for all $r$ if and
only if $3\mid m$ or there is a carry in adding $L$ to itself
in base three.
\end{proposition}
\begin{proof}
Use $n=4$, $z=1$ and $V=4x+1$. The odd line in the quotient has
eigenvalue three as in Corollary~\ref{cor:weighted46}. Indeed
Proposition~\ref{prop:evenpositive} applies also at three, and the
two other eigenvalues belong to the even plane. Write
\[
 \mathscr F_1 V=3V+\Delta_1 H,\qquad H=Q\mathscr F_1 V .
\]
We first prove the coefficientwise identity
\begin{equation}\label{eq:ternaryQ}
 H\equiv 27/2\pmod{81}.
\end{equation}
The centered operator $S_1$ sends $V$ to an odd series in
$X=x+1/4$. By \eqref{eq:telint}, its quotient differs from
$H$ by a multiple of $3^4$. It is important to reduce the odd
series when estimating division loss.

For $i\ge5$ odd, the valuation after division is at least
\[
 \min_{k\ge i}(k-v_3(k!))
       -\sum_{\substack{3\le j\le i\\j\ {\rm odd}}}v_3(j-1).
\]
To see this directly, write $F(x)=(\mathscr F_1V)(x)$. By
(3)\,\cite{P02}, $\mathscr F_1=JT_1J$ in this case. The average
defining $S_1$ therefore gives
\[
 (S_1V)(x)=\tfrac12(F(x)-F(-1/2-x)).
\]
This is exactly the odd part in $X$. Each digit of $F$ is a
product of $A_d$ with $V(3x+d)$, whose slope is divisible by
three. By \eqref{eq:divided} its coefficient in degree $k$ has
valuation at least $k-v_3(k!)$. Translating by $-1/4$ and
applying \eqref{eq:loss} gives the asserted bound.
For $5\le i\le31$ the lower bounds are
\[
 4,4,4,6,6,7,8,7,8,10,9,9,11,11,
\]
obtained by using $i\le k\le63$ since larger $k$ give at least
32. At $i\ge32$ the bound $i/4-\log_3 i$ exceeds four.

It remains to find the cubic coefficient before reduction.
Interpolate the first eight values
$\sum_{d=0}^2 (4(3x+d)+1)(w_{3x+d}/w_x)^4$ by the Newton
procedure in Proposition~\ref{prop:swabc}. The resulting
coefficients in ascending powers of $x$ are
\[
 (57,39,0,27,0,0,0,0)\pmod{81}.
\]
The tail from degree eight has valuation at least four before
division by \eqref{eq:divided}. Its interpolant has that same
bound by monic division. Thus the row gives the original series
modulo 81. It also gives $S_1V$ to this precision by
\eqref{eq:telint}. Translation to $X$ keeps the cubic coefficient
equal to 27 modulo 81, since all higher coefficients vanish at
this precision. The odd tail contributes zero to the quotient
modulo 81 by the stronger bounds above. Finally
$\Delta_1 1=(X+1/4)^4-(X-1/4)^4$ has leading term $2X^3$.
Division of the cubic gives \eqref{eq:ternaryQ}. In particular
$v_3(H(x))=3$ for every $x\in\mathbb Z_3$. The row and the
fourteen tail bounds are reproduced by \texttt{ternary\_c3.py}.

For full length let $M=m3^{r-1}$. Equation \eqref{eq:telmom}
now gives the equality
\[
 C_r-3C_{r-1}=(Mw_M)^4 H(M).
\]
Kummer's carry formula for $\binom{2M}{M}$ gives $v_3(w_M)=v_3(w_m)$,
since multiplying by $3^{r-1}$ appends zero digits. Taking
valuations gives $4(r-1)+4v_3(mw_m)+3$, as claimed.

For half length write $K=(m3^{r-1}-1)/2$ and $M=K+1$.
The upper length is $3K+2$, whereas the full block sum from $M$
terms has length $3K+3$. Exactly the last term must be removed,
so that
\[
 C_r-3C_{r-1}=(Mw_M)^4 H(M)-(4(3K+2)+1)w_{3K+2}^4 .
\]
We have $Mw_M=(K+1/2)w_K=(m3^{r-1}/2)w_K$. Also
$w_{3K+2}=3(K+1/2)L(3K+2)w_K$ by the digit decomposition,
where $L(\cdot)$ denotes the gamma quotient, a unit.
The removed term has valuation at least $4+4v_3(Mw_M)$,
strictly above the valuation $3+4v_3(Mw_M)$ of the first term.
Finally
\[
 K=3^{r-1}(m-1)/2+(3^{r-1}-1)/2 .
\]
The lower $r-1$ ternary digits are ones. Doubling them produces
no carry into the upper digits. Kummer's formula therefore gives
$v_3(w_K)=v_3(w_{(m-1)/2})$. This proves the second case and
the stated criterion for the additional digit.
\end{proof}

\appendix
\section{Arithmetic checks for the signed sums}\label{app:signed19}
\subsection{Direct truncations}

The supplemental file \texttt{verify\_extensions.py} computes
$\mathcal T_N(u)$ directly using integral central binomial coefficients. It
tests the predictions by comparing adjacent ratios through
cross multiplication, using a deeper reference truncation whenever
the extra precision requires it. It also checks the two modular
signs and finite residue identities.
\subsection{Polarization and modular comparisons}

The file \texttt{polarization.py} reproduces
the finite estimates of Lemma~\ref{lem:planebounds}, the complete
small-prime interpolation checks and the eta coefficients. It also
tests both height recurrences independently using central binomial
coefficients and their ratios. The file \texttt{modular\_trace.py}
contains the finite modular and Galois comparisons of
Section~\ref{sec:modulartrace}. The script \texttt{weighted.py}
checks the three rows at five in Corollary~\ref{cor:weighted46}
and tests its two length conventions.

The file \texttt{positive\_factors.py} reproduces the twelve traces
at three parameters and checks the harmonic identity and the trace
of $V_p$ through $p=101$ in every even dimension from four to
twenty. The program \texttt{swisher.py} computes the exact Newton
rows in Proposition~\ref{prop:swabc} and tests 415 full and partial
sums. The two finite tables enter the respective proofs. The
additional prime and truncation samples are consistency checks.

Two further computations test the modular identification.
The file \texttt{eta250.py} checks the first truncations at the
250 odd primes below 1600. The file \texttt{plane\_direct.py}
reconstructs the two reduced matrices for
$p=3,5,7,11,13,17,23,109$ independently of character sums.
For each input monomial it interpolates the complete block from
$x=0,\ldots,64$, keeping the extra $v_p(64!)$ digits required by
finite differences and the division loss of \eqref{eq:loss}.
Before reduction the omitted tail has valuation at least $65/2$.
Its interpolant has the same lower bound by monic division.
The loss through degree 64 is at most $16+\lfloor\log_3 64\rfloor=19$.
For direct reduction of a discarded term of degree $i\ge65$,
$i/4-\log_3 i>10$ gives the remaining precision. This tests the
plane, trace, determinant and characteristic polynomial modulo
$p^{10}$. Neither supplementary test is used to deduce a statement
for arbitrary primes.

The programs \texttt{quartic.py} and \texttt{tensor\_check.py}
check the local polynomials and finite-field counts. These tests
do not replace the monodromy or automorphy arguments.

\section*{Code and reproducibility}

The version-specific computational supplement, including all twelve
English manuscripts (PDF and LaTeX source), executable scripts, input
data and recorded outputs, is archived on Zenodo at
\doi{10.5281/zenodo.25705791}. The complete source-to-file correspondence for this
article is listed under \texttt{P03} in
\texttt{ScriptMap.csv}. Extract the earlier computational programs from
\path{Archive/Five_Papers_R14_Programs_EN.zip} and enter
\path{II_Excellent_Frobenius_EN}.
Selected files in that directory are
\path{new_checks/polarization.py},
\path{new_checks/modular_trace.py},
\path{new_checks/plane_direct.py}.
Additional entry points are \path{Verification/weighted.py},
\path{Verification/II_checks.py}.
Run with assertions enabled, following the corresponding README files.
The recorded computations have the ranges and roles specified in the
text. They do not certify every proof or settle unrestricted conjectures.

The computational supplement is stored under
\texttt{II\_Excellent\_Frobenius\_EN} in
\texttt{Five\_Papers\_R14\_Programs\_EN.zip}.
The archived scripts and their logs distinguish exact finite calculations
used in the proofs from numerical examples.

The file \path{Verification/II_checks.py} tests the two signed discrepancies
at eleven and the positive comparisons through $509$.

\section*{Provenance}
This manuscript is part of a series on periods, congruences and
arithmetic obstructions. OpenAI ChatGPT and Codex assisted with
mathematical drafting, literature comparisons, computational
checks and the reorganization of the proofs. The accompanying
review records which checks were performed. No formal verification
or independent review of every proof is claimed.

\end{document}